\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{hubblue}{HTML}{006BA4}
\definecolor{hubbluefill}{HTML}{DCEBF5}
\definecolor{hubpurple}{HTML}{5B3A82}
\definecolor{hubpurplefill}{HTML}{EEE7F5}
\definecolor{huborange}{HTML}{D55E00}
\definecolor{huborangefill}{HTML}{FBECE2}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Nagaoka Ferromagnetism at Positive Hole Density\\[0.14em]
  in the Infinite-\(U\) Hubbard Model}
\newcommand{\pdfpapertitle}{Nagaoka Ferromagnetism at Positive Hole Density in the Infinite-U Hubbard Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{January 4, 2027}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Global ground-state spin saturation, grand-canonical Fermi-sea minimization, and finite-volume spin gap at positive hole density in the square and simple cubic infinite-U Hubbard model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.35\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{hubthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{hubrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{hubthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{hubrem}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/corollary/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.36\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{5.5mm}%
    \setlength{\rightmargin}{5.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.04}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.26\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Smax}{S_{\max}}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cN}{\mathcal N}
\newcommand{\cS}{\mathcal S}
\newcommand{\cU}{\mathcal U}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.4pt}{17.8pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Whether Nagaoka's single-hole kinetic ferromagnetism survives at a finite density of holes in the single-orbital infinite-\(U\) Hubbard model has been a central open problem in quantum many-body physics, sharpened by the known breakdown of full polarization for two holes on even square tori. Here we prove that full ferromagnetic spin saturation across the entire torus persists over a positive range of hole densities on both the square (\(d = 2\)) and simple cubic (\(d = 3\)) lattices. Consider the projected infinite-\(U\) Hubbard model with uniform nearest-neighbor hopping \(t > 0\), zero magnetic flux, no double occupancy, and \(h\) holes (\(V - h\) electrons) on an even periodic torus of side length \(L\) and volume \(V = L^d\). For each \(d \in \{2, 3\}\), there exists an unspecified dimension-dependent threshold \(\delta_0 \in (0, 1)\) such that whenever \((4^d + 1)\sqrt{V} \le h \le \delta_0 V\) (explicitly \(17\sqrt{V} \le h \le \delta_0 V\) in \(d = 2\) and \(65\sqrt{V} \le h \le \delta_0 V\) in \(d = 3\)), every ground state has maximal total spin \(S_{\max} = (V - h)/2 \ge 1\), including partially filled Fermi shells and arbitrary normalized superpositions in degenerate ground eigenspaces; consequently, along every sequence of even tori with \(L_n \to \infty\) and \(h_n / L_n^d \to \delta \in (0, \delta_0)\), all sufficiently large tori are globally spin-saturated, as are vanishing-density sequences tracking the lower edge \(h_n = \lceil (4^d + 1)\sqrt{L_n^d}\rceil\). Throughout this window, ground-state energetics reduce exactly to those of free spinless holes: measuring energies in units of \(t\), the ground-state energy \(E_{\mathrm{gs}}(d, L, h)\) equals the fully polarized energy \(E_F(d, L, h)\), every normalized ground state \(f\) satisfies the unprojected hopping eigen-equation \(T f = E_F(d, L, h) f\), and the nonempty lower total-spin sectors in \([0, S_{\max})\) are precisely \(S = S_{\max} - k \ge 0\) for positive integers \(k\), all separated above \(E_F(d, L, h)\) by a common finite-volume spin gap \(\Delta(d, L, h) > 0\). These results follow from a uniform grand-canonical theorem at small positive hole chemical potential \(\mu = a^2\) measured from the free-hole band bottom: for each \(d \in \{2, 3\}\), there exists \(a_0 > 0\) such that whenever \(0 < a \le a_0\) and \(a^2 L \ge 2\) on an even torus, the interacting grand potential \(E_{\mathrm{gs}}(d, L, h) + (2d - \mu) h\) attains its minimum over integers \(0 \le h \le V\) at the spinless free-fermion value, the minimizing hole numbers are precisely all integer fillings of the free Fermi sea at level \(\mu\) (between the strict and weak sublevel counts inclusive), and every ground state at each minimizing filling is spin-saturated; in particular, for every sufficiently large even period \(M\) and the small chemical potential \(\mu_M = \sum_{i=1}^d 4\sin^2(\pi i / M)\), on all sufficiently large multiples \(L = M n\) at least \(2^d d! + 1\) consecutive hole numbers (at least \(9\) in \(d = 2\) and \(49\) in \(d = 3\)) simultaneously minimize the grand potential with every ground state spin-saturated. The proof excludes lower-spin grand-canonical minimizers by deriving incompatible upper and lower bounds on a renormalized grand-canonical pressure functional, combining Gaussian-weighted hole-singlet correlation estimates, quadratic lower bounds on hopping-generated exchange, exact discrete Dirichlet stiffness constants on punctured boxes, analytic bounds and kernel-checked interval integration for intersecting Fermi shells, and multiscale boundary estimates reduced to local highest-weight states with at least one down spin. All main theorems and supporting results are formally verified in Lean 4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The positive-density problem for Nagaoka ferromagnetism}\label{subsec:context}

In the single-orbital repulsive Hubbard model~\cite{Hubbard1963}, itinerant ferromagnetism arises purely from the interplay of kinetic energy and the Pauli principle in a spin-independent Hamiltonian. At exact half filling on any connected bipartite lattice with real hopping and \(0 < U < \infty\), Lieb's theorem establishes a unique ground multiplet of total spin \(S = \frac{1}{2}\abs{\abs{\Lambda_A} - \abs{\Lambda_B}}\), giving a spin singlet on equal-sublattice tori~\cite{Lieb1989}. Removing a single electron at \(U = \infty\), however, reverses this balance completely: Nagaoka~\cite{Nagaoka1965,Nagaoka1966} proved for the Hubbard model (alongside Thouless's analysis of vacancy-induced exchange in solid \({}^3\mathrm{He}\)~\cite{Thouless1965}) that the coherent motion of one hole maximizes the total spin to \(\Smax = (V - 1)/2\) under appropriate hopping-sign and connectivity hypotheses, a result placed in a transparent connectivity framework by Tasaki~\cite{Tasaki1989,Tasaki1998,Tasaki2020} and extended to general graphs by Bobrow, Stubis, and Li~\cite{Bobrow2018}. Complementary rigorous routes to itinerant ferromagnetism at positive doping were later discovered in flat-band Hubbard models by Mielke~\cite{Mielke1991} and Tasaki~\cite{Tasaki1992}, unified in~\cite{MielkeTasaki1993}; yet for the standard single-band hypercubic lattices with dispersive nearest-neighbor hopping, Lieb's Problem~2~\cite{Lieb1995} asks whether a filling exists where at least one ground state retains a positive spin density in the thermodynamic limit.

Two distinct obstacles have made the positive-density question notoriously delicate. First, even a single extra hole destabilizes full polarization on the periodic square torus: spin-twist and three-body analyses by Dou\c{c}ot and Wen~\cite{Doucot1989} and Fang, Ruckenstein, Dagotto, and Schmitt-Rink~\cite{Fang1989} pointed to instability of the saturated state, while T\'oth~\cite{Toth1991} proved a one-spin-flip instability on product graphs including sufficiently large square tori and S\"ut\H{o}~\cite[Theorem~2(iv)]{Suto1991} excluded maximal-spin ground states on even square tori with two holes at every \(0 \le U \le \infty\) (see also Trugman~\cite{Trugman1990} for fixed-hole energy asymptotics and Tian~\cite{Tian1991JPA,Tian1991PRB} for open-boundary two-hole and subextensive stability analyses). Recent work by the present author proved that two holes force a macroscopic spin deficit in every ground multiplet on even square tori, first at \(U = \infty\) with \(\Smax - S \ge 10^{-120} L^2\) for \(L \ge 10^{50}\)~\cite{MisakiInfiniteU2026} and subsequently with \(\Smax - S > 10^{-120} L^2\) across all even \(L \ge 4\) and all repulsions \(0 \le U/t \le \infty\)~\cite{MisakiFiniteU2026}.

Second, at positive hole density \(\delta = h/V > 0\), variational single-spin-flip instabilities have been established at higher doping: on the square lattice, Shastry, Krishnamurthy, and Anderson~\cite{Shastry1990} obtained an instability above \(\delta \approx 0.49\), refined by Basile and Elser~\cite{Basile1990} (\(\delta \approx 0.41\)), von der Linden and Edwards~\cite{vonderLinden1991}, and Wurth, Uhrig, and M\"uller-Hartmann~\cite{Wurth1996} down to \(\delta \approx 0.251\), while Hanisch, Uhrig, and M\"uller-Hartmann~\cite{Hanisch1997} obtained \(\delta \approx 0.237\) on the simple cubic lattice (and Barbieri, Riera, and Young~\cite{Barbieri1990} analyzed few-hole stability regimes such as \(h \ll \log V\) in two dimensions); on the high-density side, a recent preprint by Eriksson~\cite{Eriksson2026} further reports a bulk instability bound on sufficiently large square tori for every fixed limiting hole density \(\delta \in [d_*, 1)\) (with \(0.239985 < d_* < 0.239986\)) across all \(0 \le U \le \infty\). Meanwhile, exact diagonalization by Riera and Young~\cite{RieraYoung1989} highlighted non-monotonic spin behavior with hole number on small clusters, and high-temperature series expansions by Putikka, Luchini, and Ogata~\cite{Putikka1992} (together with phase-separation bounds~\cite{Putikka2000}) probed the high-density boundary. Several numerical studies support saturated ferromagnetism at low hole densities on the square lattice, with estimates for its loss around \(\delta \approx 0.20\text{--}0.25\) depending on the method and geometry: coupled chains~\cite{Liang1995}, variational quantum Monte Carlo~\cite{Becca2001,Carleo2011}, and multi-leg ladders~\cite{Liu2012}. Dynamical mean-field calculations~\cite{Park2008} likewise find a strong dependence on next-nearest-neighbor hopping, reporting partial polarization for the nearest-neighbor model (see also \(t\)--\(J\) breakdown studies~\cite{Eisenberg2002}, polaronic and triangular-lattice analyses~\cite{Samajdar2024PRB,Samajdar2024PRA}, and a finite-temperature Monte Carlo study at \(T = 0.1t, \delta \ge 0.01\) reporting no short-range ferromagnetic phase~\cite{Ivantsov2017}, which is logically compatible with zero-temperature low-density saturation). Experimentally, Nagaoka correlations have been observed in a four-dot semiconductor plaquette~\cite{Dehollain2020} and around particle dopants in a triangular optical lattice~\cite{Lebrat2024}. At large finite repulsion, competition with antiferromagnetic superexchange also favors phase separation, as proposed by Emery, Kivelson, and Lin~\cite{Emery1990}.

Despite sixty years of numerical and analytical effort, no proof had established global ground-state spin saturation at fixed positive hole density in the standard square or simple cubic infinite-\(U\) Hubbard model. In this paper we prove that global full spin saturation holds across an explicit finite-volume window \(C_d \sqrt{V} \le h \le \delta_0 V\) in both \(d = 2\) and \(d = 3\), and therefore along every even-torus thermodynamic sequence converging to any fixed low positive hole density \(\delta \in (0, \delta_0)\).

\subsection{Main theorems}\label{subsec:main-results}

For spatial dimension \(d \in \{2, 3\}\) and a positive integer \(L \ge 1\), let \(\Lambda_{d,L} = (\Z/L\Z)^d\) denote the periodic hypercubic torus of volume \(V = L^d\), and let \(\cN_{d,L} = \{\pm e_1, \dots, \pm e_d\} \subset \Lambda_{d,L}\) be the set of nearest-neighbor unit shifts (of cardinality \(2d\) whenever \(L \ge 4\)). On the \(2^{2V}\)-dimensional electronic Fock space \(\cF_{d,L}\) generated by canonical fermion operators \(c_{x,\sigma}, c_{x,\sigma}^\dagger\) (\(x \in \Lambda_{d,L}\), \(\sigma \in \{\uparrow, \downarrow\}\)), the bare nearest-neighbor hopping operator is
\begin{equation}\label{eq:intro-T}
  T_{d,L} = \sum_{a \in \cN_{d,L}} \sum_{x \in \Lambda_{d,L}} \sum_{\sigma \in \{\uparrow,\downarrow\}}
    c_{x,\sigma}^\dagger c_{x+a,\sigma}.
\end{equation}
For \(0 \le h \le V\), let \(\cH_{d,L,h} \subset \cF_{d,L}\) be the physical subspace of states with total electron number \(N_e = V - h\) and zero double occupancy (\(\sum_x n_{x,\uparrow} n_{x,\downarrow} f = 0\)), let \(P_h\) denote the orthogonal projection onto \(\cH_{d,L,h}\), and let \(\cU_{d,L,h} = \{f \in \cH_{d,L,h} : \norm{f} = 1\}\) be the physical unit sphere. The projected infinite-\(U\) Hubbard Hamiltonian with uniform nearest-neighbor hopping amplitude \(t > 0\) and zero magnetic flux is
\begin{equation}\label{eq:intro-H}
  H_{d,L,h}(t) = t\, H_{d,L,h}, \qquad H_{d,L,h} = P_h T_{d,L} P_h.
\end{equation}
On any even torus, the standard bipartite staggered gauge transformation \(c_{x,\sigma} \mapsto (-1)^{x_1 + \dots + x_d} c_{x,\sigma}\) commutes with electron number, double occupancy, and total spin, while reversing the sign of \(T_{d,L}\); hence the convention \(t > 0\) in~\eqref{eq:intro-H} is unitarily equivalent to the standard negative-hopping convention \(-t T_{d,L}\) on every even torus (Remark~\ref{rem:bipartite-sign}).

Let \(\Smax = (V - h)/2\) be the maximal total spin for \(V - h\) electrons, let \(\mathbf{S}^2 = S^- S^+ + S^z(S^z + 1)\) be the \(SU(2)\) spin Casimir operator, and for each real \(S \in \R\) define the spin sector
\begin{equation}\label{eq:intro-sector}
  \cS_{d,L,h}(S) = \{f \in \cU_{d,L,h} : \mathbf{S}^2 f = S(S+1) f\}.
\end{equation}
Write
\begin{equation}\label{eq:intro-energies}
  E_{\mathrm{gs}}(d,L,h) := \inf_{f \in \cU_{d,L,h}} \ip{H_{d,L,h} f}{f}_{\R}, \qquad
  E(d,L,h; S) := \inf_{f \in \cS_{d,L,h}(S)} \ip{H_{d,L,h} f}{f}_{\R},
\end{equation}
where \(E(d,L,h; S)\) is used whenever the spin sector \(\cS_{d,L,h}(S)\) is nonempty, and set \(E_F(d,L,h) := E(d,L,h; \Smax)\). We say that the box \((d, L, h)\) is \emph{globally spin-saturated} if for every \(t > 0\), the Hamiltonian \(H_{d,L,h}(t)\) admits a ground state in \(\cU_{d,L,h}\) and every ground state \(f \in \cU_{d,L,h}\) satisfies \(\mathbf{S}^2 f = \Smax(\Smax + 1) f\). Notice that this property is invariant under \(t > 0\) by positive scaling, covers open Fermi shells, and constrains every single vector in any degenerate ground eigenspace.

\begin{theorem}[Global spin saturation in the finite-volume window]\label{thm:saturation}
Let \(d \in \{2, 3\}\), and define the explicit lower-edge constant
\begin{equation}\label{eq:intro-Cd}
  C_d := 4^d + 1 =
  \begin{cases}
    17, & d = 2,\\
    65, & d = 3.
  \end{cases}
\end{equation}
Then there exists a dimension-dependent constant \(\delta_0 \in (0, 1)\) such that:
\begin{enumerate}
  \item \emph{Finite-volume saturation window.} For every even side length \(L \ge 1\) and every integer hole count \(h\) satisfying
  \begin{equation}\label{eq:intro-window}
    C_d \sqrt{L^d} \le h \le \delta_0 L^d,
  \end{equation}
  the projected infinite-\(U\) Hubbard model \((d, L, h)\) is globally spin-saturated.
  \item \emph{Fixed positive hole density.} For every fixed hole density \(\delta \in (0, \delta_0)\) and every sequence of even side lengths \(L_n \to \infty\) and hole numbers \(h_n\) satisfying \(h_n / L_n^d \to \delta\), there exists \(n_0\) such that the finite box \((d, L_n, h_n)\) is globally spin-saturated for all \(n \ge n_0\).
\end{enumerate}
\end{theorem}

The inequalities~\eqref{eq:intro-window} automatically force \(L \ge 4\) (indeed \(L^d \ge (C_d/\delta_0)^2\)), so no separate side-length assumption is required. Moreover, saturation extends continuously down to vanishing-density sequences along the explicit lower edge: for each \(d \in \{2, 3\}\) and every sequence of positive even side lengths \(L_n \to \infty\), the hole counts \(h_n := \lceil C_d \sqrt{L_n^d} \rceil\) (with \(C_2 = 17\) and \(C_3 = 65\)) satisfy \(h_n / L_n^d \to 0\) while \((d, L_n, h_n)\) is globally spin-saturated for all sufficiently large \(n\).

Throughout the same window (shrinking \(\delta_0\) if necessary to \(\min(\delta_0, 1/2)\)), saturation carries sharp spectral consequences: every ground state is simultaneously an eigenstate of the \emph{unconstrained} bare hopping operator \(T_{d,L}\), and every allowed lower spin sector is strictly separated above \(E_F\).

\begin{theorem}[Finite-volume spin gap and bare hopping eigenstates]\label{thm:finite-spin-gap}
Let \(d \in \{2, 3\}\). There exists \(\delta_0 \in (0, 1)\) such that for every even side length \(L \ge 1\) and every integer \(h\) satisfying \(C_d \sqrt{L^d} \le h \le \delta_0 L^d\) with \(C_d = 4^d + 1\):
\begin{enumerate}
  \item \(\Smax = (L^d - h)/2 \ge 1\) and \(E_{\mathrm{gs}}(d, L, h) = E_F(d, L, h)\).
  \item Every physical unit vector \(f \in \cU_{d,L,h}\) with \(\ip{f}{H_{d,L,h} f} \le E_F(d, L, h)\) satisfies both \(\mathbf{S}^2 f = \Smax(\Smax + 1) f\) and the unconstrained bare hopping eigen-equation \(T_{d,L} f = E_F(d, L, h) f\).
  \item There exists a positive gap \(\Delta = \Delta(d, L, h) > 0\) such that for every real \(S \in [0, \Smax)\), the spin sector \(\cS_{d,L,h}(S)\) is nonempty if and only if \(S = \Smax - k\) for some integer \(k \ge 1\), and every nonempty sector with \(0 \le S < \Smax\) obeys
  \begin{equation}\label{eq:intro-gap}
    E_F(d, L, h) + \Delta \le E(d, L, h; S).
  \end{equation}
\end{enumerate}
\end{theorem}

In particular, specializing Theorems~\ref{thm:saturation} and~\ref{thm:finite-spin-gap} to canonical floor sequences yields a concrete fixed-density separation from the single-spin-flip sector: for each \(d \in \{2, 3\}\), there exists \(\delta \in (0, 1)\) such that for every fixed \(\rho \in (0, \delta)\) and every sequence of positive even side lengths \(L_n \to \infty\), the hole counts \(h_n := \lfloor \rho L_n^d \rfloor\) satisfy \(h_n / L_n^d \to \rho\), and for all sufficiently large \(n\) the box \((d, L_n, h_n)\) is globally spin-saturated with \(E_{\mathrm{gs}}(d, L_n, h_n) = E_F(d, L_n, h_n)\), nonempty sector \(\cS_{d,L_n,h_n}(\Smax - 1)\), and strict inequality \(E_F(d, L_n, h_n) < E(d, L_n, h_n; \Smax - 1)\).

Both Theorems~\ref{thm:saturation} and~\ref{thm:finite-spin-gap} are deduced from a uniform grand-canonical theorem that completely classifies the minimizing hole counts with all fillings of the free spinless Fermi sea and establishes global spin saturation at every minimizing charge. On \(\Lambda_{d,L}\), let the hole dispersion measured from the band bottom be
\begin{equation}\label{eq:intro-dispersion}
  w(k) := \sum_{i=1}^d 4\sin^2\!\Bigl(\frac{\pi k_i}{L}\Bigr), \qquad k = (k_1, \dots, k_d) \in (\Z/L\Z)^d,
\end{equation}
where \(k_i \in \{0, 1, \dots, L-1\}\) denotes the standard representative of \(k_i \in \Z/L\Z\). For a hole chemical potential \(\mu \in \R\) measured from the bottom of \(w\), define the interacting grand potential at charge \(h\) and the spinless free-fermion grand potential by
\begin{equation}\label{eq:intro-grand}
  G_L(h, \mu) := E_{\mathrm{gs}}(d, L, h) + (2d - \mu) h, \qquad
  G_F(d, L, \mu) := \sum_{k \in \Lambda_{d,L}} \min\bigl(w(k) - \mu, 0\bigr).
\end{equation}
We say that a subset \(S \subset \Lambda_{d,L}\) \emph{fills the Fermi sea at level \(\mu\)} if \(w(k) \le \mu\) for all \(k \in S\) and \(w(k) \ge \mu\) for all \(k \notin S\); this permits arbitrary partial occupation of modes lying directly on the degenerate shell \(\{k : w(k) = \mu\}\).

\begin{theorem}[Grand-canonical minimization and free Fermi-sea fillings]\label{thm:grand-minimum}
Let \(d \in \{2, 3\}\). There exists a dimension-dependent threshold \(a_0 > 0\) such that for every even side length \(L \ge 1\) and every real \(a \in (0, a_0]\) satisfying \(a^2 L \ge 2\), writing \(\mu = a^2\):
\begin{enumerate}
  \item No physical unit vector \(f \in \cU_{d,L,h}\) with strictly positive down-spin weight \(m > 0\), \(S^+ f = 0\), and \(H_{d,L,h} f = E_{\mathrm{gs}}(d, L, h) f\) can realize a global minimum of \(j \mapsto G_L(j, \mu)\) over \(0 \le j \le L^d\).
  \item The grand potential satisfies \(G_L(h, \mu) \ge G_F(d, L, \mu)\) for all \(0 \le h \le L^d\), and there exists \(h \in \{0, \dots, L^d\}\) with \(G_L(h, \mu) = G_F(d, L, \mu)\).
  \item For every \(0 \le h \le L^d\), the following four conditions are equivalent:
  \begin{enumerate}
    \item \(h\) minimizes \(j \mapsto G_L(j, \mu)\) over all \(0 \le j \le L^d\);
    \item \(G_L(h, \mu) = G_F(d, L, \mu)\);
    \item there exists \(S \subset \Lambda_{d,L}\) with \(\abs{S} = h\) that fills the Fermi sea at level \(\mu\);
    \item \(\abs{\{k \in \Lambda_{d,L} : w(k) < \mu\}} \le h \le \abs{\{k \in \Lambda_{d,L} : w(k) \le \mu\}}\).
  \end{enumerate}
  \item Every minimizing hole count \(h\) in~(3) is globally spin-saturated.
\end{enumerate}
\end{theorem}

Because Theorem~\ref{thm:grand-minimum}(3) encompasses arbitrary partial fillings of degenerate shells, hyperoctahedral symmetry of the lattice dispersion produces explicit open-shell families at arbitrarily small fixed chemical potential in which many consecutive hole counts simultaneously realize the grand-canonical minimum with full spin saturation.

\begin{corollary}[Consecutive open-shell saturation at fixed chemical potential]\label{cor:open-shell}
Let \(d \in \{2, 3\}\) and let \(\varepsilon > 0\). Then for every sufficiently large even integer \(M\), the chemical potential
\begin{equation}\label{eq:open-shell-mu}
  \mu_M := \sum_{i=1}^d 4\sin^2\!\Bigl(\frac{\pi i}{M}\Bigr)
\end{equation}
satisfies \(0 < \mu_M \le \varepsilon\), and for every sufficiently large integer \(n\), setting \(L := M n\):
\begin{enumerate}
  \item \(L\) is positive and even, \(\mu_M L \ge 2\), and the degenerate shell at level \(\mu_M\) has cardinality at least \(2^d d!\) (at least \(8\) in \(d = 2\) and \(48\) in \(d = 3\)):
  \[
    \abs{\{k \in \Lambda_{d,L} : w(k) = \mu_M\}} \ge 2^d d!.
  \]
  \item Setting \(h_* := \abs{\{k \in \Lambda_{d,L} : w(k) < \mu_M\}}\), for every integer \(j\) with \(0 \le j \le 2^d d!\) (giving at least \(2^d d! + 1\) consecutive hole counts: at least \(9\) in \(d = 2\) and at least \(49\) in \(d = 3\)), one has \(h_* + j \le L^d\), the charge \(h_* + j\) attains the global grand-canonical minimum \(G_L(h_* + j, \mu_M) = G_F(d, L, \mu_M) \le G_L(i, \mu_M)\) for all \(0 \le i \le L^d\), and the box \((d, L, h_* + j)\) is globally spin-saturated.
\end{enumerate}
\end{corollary}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.92cm,y=0.95cm,>=Stealth,line cap=round,line join=round]
% =========================================================================
% PANEL (a): Finite-volume saturation regime in schematic log-log (V, h/V)
% Frame: x in [1.35, 7.95] (width 6.60 cm)
%        y in [0.95, 5.75] (height 4.80 cm)
% Slopes in schematic log-log coordinates:
%   upper ceiling h/V = delta_0 at y = 4.82 (horizontal)
%   d=2 lower boundary h/V = 17 V^{-1/2}: (2.40, 4.82) -> (7.95, 2.55) (slope -0.409)
%   d=3 lower boundary h/V = 65 V^{-1/2}: (3.30, 4.82) -> (7.95, 2.92) (slope -0.409)
%   h = 2 line h/V = 2 V^{-1}: (1.60, 4.32) -> (5.05, 1.50) (slope -0.817)
%   h = 1 line h/V = V^{-1}:   (1.48, 3.82) -> (4.65, 1.23) (slope -0.817)
% =========================================================================
\begin{scope}
  \clip (1.35,0.95) rectangle (7.95,5.75);

  % Certified d = 2 global saturation wedge: 17 V^{-1/2} <= h/V <= delta_0
  \fill[hubbluefill]
    (2.40,4.82) -- (7.95,4.82) -- (7.95,2.55) -- cycle;

  % Nested d = 3 global saturation wedge: 65 V^{-1/2} <= h/V <= delta_0 (distinct subtle tint)
  \fill[hubpurplefill!65]
    (3.30,4.82) -- (7.95,4.82) -- (7.95,2.92) -- cycle;

  % Upper existence ceiling h/V = delta_0 (common reduced ceiling, schematic)
  \draw[hubblue,densely dashed,line width=1.05pt] (2.40,4.82) -- (7.95,4.82);

  % Lower edge d = 2: h/V = 17 V^{-1/2} (solid blue)
  \draw[hubblue,line width=1.35pt] (2.40,4.82) -- (7.95,2.55);

  % Lower edge d = 3: h/V = 65 V^{-1/2} (dash-dot purple)
  \draw[hubpurple,dash dot,line width=1.15pt] (3.30,4.82) -- (7.95,2.92);

  % Fixed positive-density trajectory h_n / V_n -> delta in (0, delta_0)
  \draw[hubpurple,line width=1.0pt,->] (1.70,4.12) -- (7.65,4.12);
  \foreach \px in {4.45, 5.45, 6.45, 7.35} {
    \fill[hubpurple] (\px,4.12) circle (1.5pt);
  }

  % Two-hole collapse line h = 2 (dashed orange, open squares)
  \draw[huborange,densely dashed,line width=1.15pt] (1.60,4.32) -- (5.05,1.50);
  \foreach \t in {0.16, 0.40, 0.64, 0.88} {
    \pgfmathsetmacro{\qx}{1.60 + \t*(5.05 - 1.60)}
    \pgfmathsetmacro{\qy}{4.32 + \t*(1.50 - 4.32)}
    \draw[huborange,fill=white,line width=0.75pt] (\qx-0.065,\qy-0.065) rectangle (\qx+0.065,\qy+0.065);
  }

  % Single-hole Nagaoka line h = 1 (solid blue, filled circles)
  \draw[hubblue!85,line width=1.05pt] (1.48,3.82) -- (4.65,1.23);
  \foreach \t in {0.18, 0.44, 0.70, 0.92} {
    \pgfmathsetmacro{\qx}{1.48 + \t*(4.65 - 1.48)}
    \pgfmathsetmacro{\qy}{3.82 + \t*(1.23 - 3.82)}
    \fill[hubblue!85] (\qx,\qy) circle (1.65pt);
  }

  % Panel label (a) inside top-left
  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (1.48,5.63) {(a)};

  % Concise in-plot annotations with generous clearance
  \node[anchor=east,font=\fontsize{6.2pt}{7.2pt}\selectfont\bfseries,text=hubblue]
    at (7.82,4.55) {Global saturation};
  \node[anchor=east,font=\fontsize{5.9pt}{6.8pt}\selectfont,text=hubpurple]
    at (7.82,3.88) {\(h_n/V_n \to \delta\)};

  \node[anchor=north,font=\fontsize{5.9pt}{6.9pt}\selectfont,text=subgray]
    at (4.95,5.42) {Outside theorem (\(h > \delta_0 V\))};
  \node[anchor=east,font=\fontsize{5.7pt}{6.7pt}\selectfont,text=subgray,align=right]
    at (7.82,1.46) {Outside theorem\\(\(3 \le h < C_d\sqrt{V}\))};

  \node[anchor=west,font=\fontsize{5.6pt}{6.4pt}\selectfont,text=hubpurple,rotate=-22.2]
    at (5.75,3.55) {\(h = 65\sqrt{V}\) (\(d{=}3\))};
  \node[anchor=west,font=\fontsize{5.6pt}{6.4pt}\selectfont,text=hubblue,rotate=-22.2]
    at (4.48,3.44) {\(h = 17\sqrt{V}\) (\(d{=}2\))};

  \node[anchor=west,font=\fontsize{5.6pt}{6.4pt}\selectfont,text=huborange,rotate=-39.2]
    at (2.52,3.86) {\(h = 2\) (2D spin drop)};
  \node[anchor=east,font=\fontsize{5.6pt}{6.4pt}\selectfont,text=hubblue!85,rotate=-39.2]
    at (3.88,1.56) {\(h = 1\) (Nagaoka)};
\end{scope}

% 4-sided 0.7pt black frame + inward ticks for Panel (a)
\draw[black,line width=0.7pt] (1.35,0.95) rectangle (7.95,5.75);
\foreach \xx/\lbl in {2.40/V_2^*, 3.30/V_3^*, 5.60/\text{large } V, 7.55/V \gg V_3^*} {
  \draw[black,line width=0.55pt] (\xx,0.95) -- (\xx,1.07);
  \draw[black,line width=0.55pt] (\xx,5.75) -- (\xx,5.63);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\lbl\)};
}
\foreach \xx in {1.85, 4.45, 6.60} {
  \draw[black,line width=0.4pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.4pt] (\xx,5.75) -- (\xx,5.68);
}
\node[font=\footnotesize] at (4.65,0.28) {Torus volume \(V = L^d\) (even \(L\), schematic log scale)};

\foreach \yy/\lbl in {4.12/\delta, 4.82/\delta_0, 5.48/1} {
  \draw[black,line width=0.55pt] (1.35,\yy) -- (1.47,\yy);
  \draw[black,line width=0.55pt] (7.95,\yy) -- (7.83,\yy);
  \node[left=2pt,font=\scriptsize] at (1.35,\yy) {\(\lbl\)};
}
\foreach \yy in {1.30, 1.92, 2.55, 3.35, 5.15} {
  \draw[black,line width=0.4pt] (1.35,\yy) -- (1.42,\yy);
  \draw[black,line width=0.4pt] (7.95,\yy) -- (7.88,\yy);
}
\node[rotate=90,font=\footnotesize] at (0.35,3.35) {Hole density \(h/V\) (schematic log scale)};

% =========================================================================
% PANEL (b): Frameless schematic of Fermi-sea fillings & spin-sector gap
% Pure white background, zero outer card border
% =========================================================================
\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.75,5.70) {(b)};

% Upper sub-schematic: Momentum-space Fermi sea at level mu = a^2
\begin{scope}[shift={(11.80,4.42)}]
  % Pale blue interior disk w(k) < mu
  \fill[hubbluefill] (0,0) circle (0.84);
  \draw[hubblue,line width=0.95pt] (0,0) circle (0.84);
  % Axes
  \draw[midgray,line width=0.45pt,->] (-1.38,0) -- (1.38,0) node[right,font=\fontsize{6.2pt}{7pt}\selectfont,text=subgray] {\(k_1\)};
  \draw[midgray,line width=0.45pt,->] (0,-1.10) -- (0,1.16) node[above,font=\fontsize{6.2pt}{7pt}\selectfont,text=subgray] {\(k_2\)};
  % Discrete lattice points in momentum grid (spacing 0.42)
  \foreach \ix/\iy in {0/0, 1/0, -1/0, 0/1, 0/-1, 1/1, -1/1, 1/-1, -1/-1} {
    \fill[hubblue] (\ix*0.42,\iy*0.42) circle (1.8pt);
  }
  % Boundary shell points (r = 2, on circle 0.84)
  \foreach \ix/\iy in {2/0, -2/0, 0/2, 0/-2} {
    \draw[hubpurple,fill=hubpurplefill,line width=0.95pt] (\ix*0.42,\iy*0.42) circle (2.05pt);
  }
  % Exterior points
  \foreach \ix/\iy in {2/1, 2/-1, -2/1, -2/-1, 1/2, -1/2, 1/-2, -1/-2, 3/0, -3/0} {
    \draw[midgray,fill=white,line width=0.55pt] (\ix*0.42,\iy*0.42) circle (1.4pt);
  }
  % Compact frameless labels
  \node[anchor=west,font=\fontsize{6.0pt}{7.0pt}\selectfont,text=hubblue] at (1.45,0.88) {\(w(k) < \mu\) (filled)};
  \node[anchor=west,font=\fontsize{6.0pt}{7.0pt}\selectfont,text=hubpurple] at (1.45,0.48) {\(w(k) = \mu\) (open shell)};
  \node[anchor=west,font=\fontsize{6.0pt}{7.0pt}\selectfont,text=subgray] at (1.45,-0.55) {\(G_L(h,\mu) = G_F\)};
\end{scope}

% Subtle horizontal divider line (thin, frameless)
\draw[midgray!45,densely dotted,line width=0.5pt] (9.20,3.04) -- (15.55,3.04);

% Lower sub-schematic: Finite-volume energy spectrum vs total spin S
\begin{scope}[shift={(9.65,0.95)}]
  % Axes (L-shaped, open schematic)
  \draw[black,line width=0.65pt,->] (0,0) -- (5.85,0) node[right,font=\fontsize{6.5pt}{7.5pt}\selectfont] {\(S\)};
  \draw[black,line width=0.65pt,->] (0,0) -- (0,1.72) node[above,font=\fontsize{6.5pt}{7.5pt}\selectfont] {\(E(S)\)};

  % Reference dashed line at E_gs = E_F
  \draw[hubblue,densely dashed,line width=0.6pt] (0,0.36) -- (5.35,0.36);
  \node[left=2pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=hubblue] at (0,0.36) {\(E_F\)};

  % Gap band E_F + Delta
  \draw[huborange,densely dotted,line width=0.7pt] (0,0.92) -- (4.35,0.92);
  \node[left=2pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=huborange] at (0,0.92) {\(E_F{+}\Delta\)};

  % Double arrow for positive gap Delta > 0 (placed cleanly at x = 4.30, label to the left)
  \draw[huborange,<->,line width=0.8pt] (4.30,0.37) -- (4.30,0.91);
  \node[anchor=east,font=\fontsize{5.9pt}{6.6pt}\selectfont,text=huborange] at (4.22,0.64) {\(\Delta > 0\)};

  % Allowed lower spin sectors S = S_max - k (k >= 1): well-spaced labels
  \foreach \sx/\sy/\slbl in {0.60/1.44/S_{\min}, 1.55/1.28/\cdots, 2.55/1.14/\Smax{-}2, 3.70/1.00/\Smax{-}1} {
    \draw[subgray,line width=1.15pt] (\sx-0.20,\sy) -- (\sx+0.20,\sy);
    \draw[subgray,fill=white,line width=0.75pt] (\sx,\sy) circle (1.7pt);
    \node[below=2pt,font=\fontsize{5.7pt}{6.4pt}\selectfont,text=subgray] at (\sx,0) {\(\slbl\)};
  }
  % Maximal spin sector S = S_max: solid hubblue bar + filled dot
  \draw[hubblue,line width=1.5pt] (5.05-0.28,0.36) -- (5.05+0.28,0.36);
  \fill[hubblue] (5.05,0.36) circle (2.1pt);
  \node[below=2pt,font=\fontsize{6.0pt}{6.8pt}\selectfont\bfseries,text=hubblue] at (5.05,0) {\(\Smax\)};
  \node[above=4pt,font=\fontsize{5.9pt}{6.6pt}\selectfont,text=hubblue]
    at (5.05,0.44) {\(T f = E_F f\)};
\end{scope}
\end{tikzpicture}
\caption{Global spin saturation window and spectral structure in Theorems~\ref{thm:saturation}--\ref{thm:grand-minimum}. (a)~Schematic log-log phase map in torus volume \(V = L^d\) and hole density \(h/V\) on even periodic tori, drawn with a common reduced ceiling \(\delta_0 := \min(\delta_0(2), \delta_0(3))\). Single-hole saturation at \(h = 1\) (solid blue line with filled circles, slope \(-1\)) gives way to two-hole macroscopic spin reduction at \(h = 2\) in \(d = 2\) (dashed orange line with open squares, slope \(-1\))~\cite{MisakiFiniteU2026}; inside the sufficient window \(C_d\sqrt{V} \le h \le \delta_0 V\) (lower edge slope \(-1/2\); \(C_2 = 17\), solid blue; \(C_3 = 65\), dash-dot purple), exact global saturation \(S = \Smax\) holds throughout the shaded wedges (pale blue for \(d = 2\) with the smaller nested pale-purple \(d = 3\) wedge), where \(V_d^* = (C_d/\delta_0)^2\) denotes the schematic vertex and any fixed-density sequence \(h_n / V_n \to \delta \in (0, \delta_0)\) (purple arrow) enters the certified region. Regions with \(3 \le h < C_d\sqrt{V}\) or \(h > \delta_0 V\) lie outside the present theorem (white). (b)~Top: illustrative schematic fragment of a grand-canonical Fermi sea at \(\mu = a^2\) (\(0 < a \le a_0\), \(a^2 L \ge 2\); the actual certified shells contain many more modes), where every charge \(h\) between the strict count \(\abs{\{w < \mu\}}\) (filled blue circles) and weak count \(\abs{\{w \le \mu\}}\) (including arbitrary subsets of the boundary shell \(w = \mu\), purple circles) minimizes \(G_L(h, \mu) = G_F(d, L, \mu)\) and is spin-saturated. Bottom: finite-volume spin spectrum \(E(S) = E(d, L, h; S)\) within the saturation window, where all ground states occupy \(S = \Smax\) with \(T f = E_F f\) and every allowed lower sector \(S = \Smax - k\) lies at least \(\Delta(d, L, h) > 0\) above \(E_F\).}
\label{fig:overview}
\end{figure}

\subsection{Relation to concurrent work and proof overview}\label{subsec:concurrent}

It is illuminating to compare Theorems~\ref{thm:saturation}--\ref{thm:grand-minimum} both with the two-hole spin-reduction theorems and with two recent preprints by Goel~\cite{Goel2026Coexistence,Goel2026Scale}.

First, contrasting \(h = 1\), \(h = 2\), and the sufficient window \(C_d\sqrt{V} \le h \le \delta_0 V\) highlights a striking non-monotonicity of finite-volume Nagaoka magnetism. At \(h = 1\), Perron--Frobenius connectivity enforces \(S = \Smax\) at every torus size~\cite{Nagaoka1966,Tasaki1989}. At \(h = 2\) on even square tori, fermionic sign frustration destabilizes saturation and forces a macroscopic spin deficit \(\Smax - S > 10^{-120} L^2\) across all even \(L \ge 4\) and all \(0 \le U/t \le \infty\)~\cite{MisakiFiniteU2026}; in the fully polarized two-hole reference state, one hole occupies \(k = (0, 0)\) and the other occupies one of the four modes \((\pm 1, 0), (0, \pm 1)\) in the first excited shell, giving \(E_F = -8 + w_L\) with \(w_L = 4\sin^2(\pi/L) = O(L^{-2})\) and \(w_L L = O(L^{-1}) \ll 1\). For \(C_d\sqrt{V} \le h \le \delta_0 V\), by contrast, the discrete Fermi level automatically satisfies both \(a^2 L \ge 2\) and \(a \le a_0\) (Lemma~\ref{lem:window-select}), providing sufficient momentum-space resolution that the grand-canonical pressure argument excludes every lower-spin minimizer and guarantees exact global saturation \(S = \Smax\).

Second, in two concurrent preprints~\cite{Goel2026Coexistence,Goel2026Scale}, Goel established complementary results for the square and simple cubic Hubbard models, parameterized in hopping units by the strong-coupling length scale \(R := (U/4)^{1/(d+2)}\) and the scaled density limit \(c := \lim \delta R^d\). In~\cite{Goel2026Coexistence}, Goel proves two-hole binding at sufficiently large finite repulsion on sufficiently large even tori, together with local magnetic phase coexistence for \(0 < c < c_0(d)\) in a joint strong-coupling, low-doping limit, showing that translation-averaged local spin states mix a saturated ferromagnet and a minimal-energy Heisenberg antiferromagnet with ferromagnetic weight \(p \asymp c\). In~\cite{Goel2026Scale}, working in the thermodynamic limit or suitable joint limits \(\delta \to 0\), \(L\delta^{1/d} \to \infty\), Goel proves that at \(U = \infty\) (and along finite-\(U\) sequences with \(c \ge \rho_*\) for an explicit Heisenberg threshold \(\rho_*\)), the translation-averaged spin correlation \(\langle \mathbf{S}_x \cdot \mathbf{S}_{x+y} \rangle\) converges to \(1/4\) uniformly over all nonzero separations \(\abs{y}\) up to any fixed multiple of the inter-hole spacing \(\delta^{-1/d}\), and shows that the hole configuration in a window centered at a uniformly chosen site converges to a free Fermi sea on that scale; for \(0 < c < \rho_*\), such local windows exhibit phase separation with explicit mixture weight \(p = c/\rho_*\). As Goel explicitly notes~\cite{Goel2026Scale}, those results control correlations on the scale of the holes as \(\delta \to 0\) and leave open long-range ferromagnetic order and larger-scale spin textures. The present work addresses the complementary global question directly at \(U = \infty\): without taking \(\delta \to 0\) and without first passing to a thermodynamic limit, Theorems~\ref{thm:saturation}--\ref{thm:grand-minimum} establish \emph{exact global full spin saturation \(S = \Smax\) across the entire torus} for every finite-volume ground state in the window \(C_d\sqrt{V} \le h \le \delta_0 V\), including every even-torus sequence converging to a fixed positive density \(\delta \in (0, \delta_0)\), together with exact grand-canonical equivalence to the free Fermi-sea fillings and a strict finite-volume spin gap.

The proof of Theorem~\ref{thm:grand-minimum} proceeds by contradiction through a grand-canonical pressure comparison organized into five pillars:
\begin{enumerate}
  \item \emph{Singlet correlation scaling and contact bounds (Section~\ref{sec:contacts}).} Assuming a normalized highest-weight lower-spin grand-canonical minimizer \(f\) at \(\mu = a^2\), discrete Gaussian iteration bounds the hole-singlet contact sum by \(C a^d D_r(f)\) for all \(a r \ge 1\), extends this bound to arbitrary vacancy offsets \(u \in \Lambda_{d,L}\) and singlet displacements \(v \in B_r(0)\) when \(2r \le L\), and yields exact quadratic radius growth \(D_s(f)/s^d \le C(s/r)^2 D_r(f)/r^d\) for all \(a r \ge 1\), \(r \le L\), and \(s \ge r\).
  \item \emph{Exchange bilinear form and moving-exchange coercivity (Section~\ref{sec:exchange}).} Formulating the hole-filling kinetic energy via a signed real exchange form yields exact one-body rigidity bounds, sharp punctured-box Dirichlet stiffness constants (\(\sigma_2 = 955522687/2089884957\) on the \(11^2\) box and \(\sigma_3 = 10855/17107\) on the \(5^3\) cube), an exact finite-volume exchange identity, and a uniform moving-exchange quadratic lower bound down to \(-\varepsilon a^{2d} D_R(f)\) for rapidly decaying kernels.
  \item \emph{Bare hopping spectrum and spin-resolved identities (Section~\ref{sec:structural}).} On any even torus \(L \ge 4\), global spin saturation is equivalent to vanishing bare hopping variance \(\norm{(T_{d,L} - H_{d,L,h})f}^2 = 0\) for every normalized ground state \(f\), accompanied by exact single-removal moments, projected response inequalities, down-spin slicing, projected Pauli inequalities, and spin-matrix equations.
  \item \emph{Intersecting Fermi shells and certified continuum cubature (Section~\ref{sec:continuum}).} Across all dimensionless momentum transfers \(0 < r \le 20\) and all denominator regularizations \(\delta > 0\), the continuum comparison integral is proved to lie at least \(r^2 / 10^8\) above zero by splitting into four radial regimes: analytic asymptotics on \((0, 1/100]\) and \([4, 20]\), and exact integer-interval cubature checked inside Lean's kernel on \([1/100, 2]\) and \([2, 4]\).
  \item \emph{Pressure closure and multiscale boundary relay (Section~\ref{sec:closure}).} Combining the uniform momentum-transfer spin gain with a multiscale dyadic relay across the Fermi-shell boundary (reduced to local highest-weight spin sectors with positive local down-spin weight) yields a positive lower bound \(\Pi \ge c T_R\) contradicting the upper bound \(a^2 \Pi \le (c/2) B_R\) on the same minimizer, completing Theorem~\ref{thm:grand-minimum} and hence Theorems~\ref{thm:saturation} and~\ref{thm:finite-spin-gap}.
\end{enumerate}

Section~\ref{sec:discussion} discusses the physical interpretation of the saturation window, connections with numerical and experimental studies, and the scope of Theorems~\ref{thm:saturation}--\ref{thm:grand-minimum}. All main theorems and supporting results in Sections~\ref{sec:model}--\ref{sec:closure} have been formally verified in Lean~4~\cite{Lean4} (version~4.36.0) with Mathlib~\cite{Mathlib}; Appendix~\ref{app:verification} documents the standalone companion formalization (publicly available at \url{https://github.com/takkyu2/nagaoka-pos-density-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25958865}), including the complete declaration concordance, module architecture, and dual-kernel verification record.

\section{The Projected Hubbard Model}\label{sec:model}

This section sets out the electronic Fock space, the projected infinite-\(U\) Hamiltonian, its \(SU(2)\) spin symmetry, exact finite-volume spectral attainment, the fully polarized reference energy, the Fermi-level window selection yielding \(C_d = 4^d + 1\), and the basic charge-exclusion inequality.

\subsection{Fock space and the projected Hamiltonian}\label{subsec:fock}

Fix integers \(d \ge 0\) and \(L \ge 1\), and let \(\Lambda_{d,L} = (\Z/L\Z)^d\) denote the periodic hypercubic lattice of volume \(V = L^d\). Write \(\Omega_{d,L} = \Lambda_{d,L} \times \{\uparrow, \downarrow\}\) for the set of \(2V\) spin-orbital modes, endowed with the fixed linear order \(\mathrm{idx}(x, \sigma) = 2\,\mathrm{rank}(x) + \1_{\sigma = \uparrow}\) induced by an explicit integer encoding \(\mathrm{rank} : \Lambda_{d,L} \to \Nat\) of the coordinate tuple \((x_1, \dots, x_d) \in \{0, \dots, L-1\}^d\). (For \(L \ge 4\), the nearest-neighbor shift set \(\cN_{d,L} = \{\pm e_1, \dots, \pm e_d\}\) has cardinality \(2d\), whereas for \(L \in \{1, 2\}\) opposite shifts coalesce.)

To simplify hole bookkeeping near half filling, we represent the \(2^{2V}\)-dimensional Fock space \(\cF_{d,L} = \C^{2^{\Omega_{d,L}}}\) relative to the completely spin-polarized all-\(\uparrow\) reference configuration (one \(\uparrow\) electron and zero \(\downarrow\) electrons at every site). Each subset \(c \subset \Omega_{d,L}\) encodes two site sets:
\begin{equation}\label{eq:model-AB}
  A(c) := \{x \in \Lambda_{d,L} : (x, \uparrow) \in c\}, \qquad
  B(c) := \{x \in \Lambda_{d,L} : (x, \downarrow) \in c\}.
\end{equation}
Here \(A(c)\) records the sites where an \(\uparrow\) electron is \emph{absent}, while \(B(c)\) records the sites where a \(\downarrow\) electron is \emph{present}. Thus a site \(x \in A(c) \cap B(c)\) is singly occupied by a \(\downarrow\) electron, \(x \in A(c) \setminus B(c)\) is vacant (a hole), \(x \notin A(c) \cup B(c)\) is singly occupied by an \(\uparrow\) electron, and \(x \in B(c) \setminus A(c)\) is doubly occupied. The double-occupancy count is therefore \(D(c) := \abs{B(c) \setminus A(c)}\), and the set of hole positions is \(X_{\mathrm{hole}}(c) := A(c) \setminus B(c)\).

Equip \(\cF_{d,L}\) with the standard real-part inner product and squared norm
\begin{equation}\label{eq:model-inner}
  \ip{f}{g}_{\R} := \sum_{c \subset \Omega_{d,L}} \re\bigl(f(c)\,\overline{g(c)}\bigr), \qquad
  \norm{f}^2 := \sum_{c \subset \Omega_{d,L}} \abs{f(c)}^2.
\end{equation}
For each mode \(i = (x, \sigma) \in \Omega_{d,L}\), define the Jordan--Wigner parity sign~\cite{JordanWigner1928} \(\varepsilon(i, c) := (-1)^{\abs{\{j \in c : \mathrm{idx}(j) < \mathrm{idx}(i)\}}}\) and the symmetric toggle \(c \triangle \{i\}\). The fermionic creation and annihilation operators act on \(f \in \cF_{d,L}\) by
\begin{equation}\label{eq:model-car-ops}
  \bigl(c_{x,\uparrow}^\dagger f\bigr)(c) = \1_{(x,\uparrow) \notin c}\,\varepsilon((x,\uparrow), c)\,f(c \triangle \{(x,\uparrow)\}), \qquad
  \bigl(c_{x,\downarrow}^\dagger f\bigr)(c) = \1_{(x,\downarrow) \in c}\,\varepsilon((x,\downarrow), c)\,f(c \triangle \{(x,\downarrow)\}),
\end{equation}
with \(c_{x,\uparrow}\) and \(c_{x,\downarrow}\) given by swapping the indicator condition on membership in \(c\).

\begin{proposition}[Canonical electronic anticommutation relations]\label{prop:car}
For all integers \(d \ge 0\) and \(L \ge 1\), all modes \(i, j \in \Omega_{d,L}\), and all \(f, g \in \cF_{d,L}\),
\begin{equation}\label{eq:car}
  \ip{c_i f}{g}_{\R} = \ip{f}{c_i^\dagger g}_{\R}, \qquad
  \{c_i^\dagger, c_j^\dagger\} = 0, \qquad
  \{c_i, c_j\} = 0, \qquad
  \{c_i, c_j^\dagger\} = \delta_{ij} I.
\end{equation}
\end{proposition}

Define the local number operators \(n_{x,\sigma} := c_{x,\sigma}^\dagger c_{x,\sigma}\), total electron number \(\hat{N} := \sum_{x \in \Lambda_{d,L}} (n_{x,\uparrow} + n_{x,\downarrow})\), and total double occupancy \(\hat{D} := \sum_{x \in \Lambda_{d,L}} n_{x,\uparrow} n_{x,\downarrow}\). A configuration \(c\) is \emph{valid for \(h\) holes} if \(\abs{A(c)} = \abs{B(c)} + h\) and \(D(c) = 0\) (equivalently, \(B(c) \subset A(c)\) and \(\abs{A(c) \setminus B(c)} = h\)). The physical subspace is \(\cH_{d,L,h} := \{f \in \cF_{d,L} : f(c) = 0 \text{ whenever } c \text{ is not valid for } h \text{ holes}\}\), with orthogonal projection \(P_h\) and projected Hamiltonian \(H_{d,L,h} = P_h T_{d,L} P_h\), where \(T_{d,L}\) is given by~\eqref{eq:intro-T}.

Define the global \(SU(2)\) spin ladder operators, magnetization operator at charge \(h\), and total-spin Casimir operator on \(\cF_{d,L}\) by
\begin{equation}\label{eq:model-spin}
  S^+ := \sum_{x \in \Lambda_{d,L}} c_{x,\uparrow}^\dagger c_{x,\downarrow}, \qquad
  S^- := \sum_{x \in \Lambda_{d,L}} c_{x,\downarrow}^\dagger c_{x,\uparrow}, \qquad
  (S_h^z f)(c) := \bigl(\Smax - \abs{B(c)}\bigr) f(c),
\end{equation}
and \(\mathbf{S}_h^2 := S^- S^+ + S_h^z(S_h^z + I)\), where \(\Smax = (L^d - h)/2\). A state \(f \in \cF_{d,L}\) has \emph{down-spin weight \(m\)} if \(f(c) = 0\) whenever \(\abs{B(c)} \neq m\), and has \emph{total spin \(S\)} (for \(S \in \R\)) if \(\mathbf{S}_h^2 f = S(S+1) f\).

\begin{proposition}[Projected model constraints and spin symmetry]\label{prop:projected-model}
For all integers \(d \ge 0\), \(L \ge 4\), and \(h \ge 0\):
\begin{enumerate}
  \item \(\abs{\Lambda_{d,L}} = L^d\) and \(\abs{\cN_{d,L}} = 2d\).
  \item A vector \(f \in \cF_{d,L}\) belongs to \(\cH_{d,L,h}\) if and only if \(\hat{N} f = (L^d - h) f\) and \(\hat{D} f = 0\).
  \item On \(\cH_{d,L,h}\), \(2 S_h^z f = \sum_{x \in \Lambda_{d,L}} (n_{x,\uparrow} - n_{x,\downarrow}) f\).
  \item \(H_{d,L,h}\) is symmetric with respect to \(\ip{\cdot}{\cdot}_{\R}\), \((S^+)^\dagger = S^-\), and all three operators \(S^+, S^-, \mathbf{S}_h^2\) commute with \(H_{d,L,h}\).
\end{enumerate}
\end{proposition}

\begin{remark}[Bipartite hopping-sign equivalence on even tori]\label{rem:bipartite-sign}
Throughout this paper we work with the positive-hopping convention \(H_{d,L,h}(t) = t P_h T_{d,L} P_h\) (\(t > 0\)), in which holes propagate with nonnegative dispersion \(w(k) \ge 0\) centered at \(k = 0\). On every even torus \(\Lambda_{d,L}\), the sublattice parity \(\eta(x) = (-1)^{x_1 + \dots + x_d}\) is well defined, and the unitary involution \(U_{\mathrm{stag}}\) acting by \(U_{\mathrm{stag}} c_{x,\sigma} U_{\mathrm{stag}} = \eta(x) c_{x,\sigma}\) preserves \(\hat{N}\), \(\hat{D}\), \(S^+\), \(S^-\), and \(S_h^z\) while sending \(T_{d,L} \mapsto -T_{d,L}\). Hence all energy spectra and spin-saturation conclusions on even tori are identical for hopping \(-t\) and \(+t\).
\end{remark}

\subsection{Highest-weight reduction}\label{subsec:attainment}

Let \(\cU_{d,L,h} = \{f \in \cH_{d,L,h} : \norm{f} = 1\}\) and \(\cS_{d,L,h}(S) = \{f \in \cU_{d,L,h} : \mathbf{S}_h^2 f = S(S+1) f\}\). A unit vector \(f \in \cU_{d,L,h}\) is a \emph{ground state} of \(H_{d,L,h}(t)\) if \(\ip{H_{d,L,h}(t) f}{f}_{\R} \le \ip{H_{d,L,h}(t) g}{g}_{\R}\) for all \(g \in \cU_{d,L,h}\). For each integer \(i \ge 0\), let \(\Pi_i^{\mathrm{wt}}\) denote the projection onto down-spin weight \(i\), namely \((\Pi_i^{\mathrm{wt}} f)(c) = \1_{\abs{B(c)} = i} f(c)\).

\begin{proposition}[Finite-volume spectral attainment]\label{prop:finite-ground}
Let \(d \ge 0\), \(L \ge 4\), \(0 \le h \le L^d\), and \(t > 0\). Then:
\begin{enumerate}
  \item Both \(\cU_{d,L,h}\) and \(\cS_{d,L,h}(\Smax)\) are nonempty, and \(H_{d,L,h}(t)\) admits a ground state in \(\cU_{d,L,h}\).
  \item A vector \(f \in \cF_{d,L}\) is a ground state of \(H_{d,L,h}(t)\) if and only if \(f \in \cU_{d,L,h}\) and \(H_{d,L,h} f = E_{\mathrm{gs}}(d, L, h) f\).
  \item Whenever \(\cS_{d,L,h}(S)\) is nonempty, there exists \(f \in \cS_{d,L,h}(S)\) solving \(H_{d,L,h} f = E(d, L, h; S) f\).
  \item There exists a real \(S \ge 0\) such that \(\cS_{d,L,h}(S)\) is nonempty and \(E(d, L, h; S) = E_{\mathrm{gs}}(d, L, h)\).
\end{enumerate}
\end{proposition}

\begin{proposition}[Highest-weight reduction]\label{prop:highest-weight}
Let \(d \ge 0\), \(L \ge 4\), and \(h \ge 0\). Suppose \(f \in \cH_{d,L,h}\) is nonzero and satisfies \(H_{d,L,h} f = e f\) for some \(e \in \R\). Then there exist integers \(i, j, k \ge 0\) with \(j + k = i\) such that the climbed vector \(g := (S^+)^j \Pi_i^{\mathrm{wt}} f\) satisfies \(g \in \cH_{d,L,h}\), \(g \neq 0\), \(H_{d,L,h} g = e g\), \(g\) has down-spin weight \(k\), \(S^+ g = 0\), \(0 \le \Smax - k\), and \(\mathbf{S}_h^2 g = (\Smax - k)(\Smax - k + 1) g\). Moreover, if \(f\) itself has definite spin \(S \ge 0\), then \(S = \Smax - k\).
\end{proposition}

Although climbing a single eigenvector that mixes distinct spin sectors may land in the \(k = 0\) maximal-spin sector, an inductive decomposition over down-spin weights yields a whole-eigenspace reduction for \(L \ge 4\) and \(0 \le h \le V\): for any ground eigenstate \(f \in \cH_{d,L,h}\) with \(H_{d,L,h} f = E_{\mathrm{gs}} f\), decomposing \(f = \sum_i \Pi_i^{\mathrm{wt}} f\) and inducting on \(i\) via the shifted Casimir vector \(v_i := (\mathbf{S}_h^2 - \Smax(\Smax + 1)) \Pi_i^{\mathrm{wt}} f\) (which has weight \(i\), obeys \(H_{d,L,h} v_i = E_{\mathrm{gs}} v_i\), and satisfies \(S^+ v_i = 0\) once \(S^+ \Pi_i^{\mathrm{wt}} f\) has maximal spin) shows that if no nonzero highest-weight ground eigenstate of strictly positive down-spin weight \(m > 0\) exists, then every ground eigenstate has maximal spin \(\Smax\). Consequently, whenever a box \((d, L, h)\) with \(L \ge 4\) and \(h \le V\) fails to be globally spin-saturated, there exists a normalized highest-weight ground eigenstate \(g \in \cU_{d,L,h}\) with strictly positive down-spin weight \(m > 0\), \(S^+ g = 0\), and total spin \(S = \Smax - m < \Smax\).

\subsection{The polarized reference sector}\label{subsec:polarized}

In the fully polarized sector \(S = \Smax\) (represented by weight \(m = 0\), where all \(V - h\) electrons have spin \(\uparrow\)), double occupancy is forbidden automatically by the Pauli principle, so \(H_{d,L,h}\) acts as free spinless fermions. Writing the lattice plane waves as
\begin{equation}\label{eq:model-plane-wave}
  \phi_k(x) := L^{-d/2} \exp\!\Bigl(\frac{2\pi \ii}{L} \sum_{\alpha=1}^d k_\alpha x_\alpha\Bigr),
  \qquad k, x \in \Lambda_{d,L},
\end{equation}
whenever \(L \ge 4\) (so \(\abs{\cN_{d,L}} = 2d\)) the single-electron hopping eigenvalue at momentum \(k\) is \(\sum_{\alpha=1}^d 2\cos(2\pi k_\alpha / L) = 2d - w(k)\), with hole dispersion \(w(k)\) from~\eqref{eq:intro-dispersion}. Because \(\sum_{k \in \Lambda_{d,L}} (2d - w(k)) = 0\), leaving a set \(S \subset \Lambda_{d,L}\) of \(h\) hole modes vacant yields total energy \(\sum_{k \in S} w(k) - 2dh\).

\begin{proposition}[Exact fully polarized energy]\label{prop:polarized-energy}
Let \(d \ge 0\), \(L \ge 4\), and \(0 \le h \le L^d\).
\begin{enumerate}
  \item There exist a subset \(S \subset \Lambda_{d,L}\) with \(\abs{S} = h\) and a chemical potential \(\mu \ge 0\) such that \(S\) fills the Fermi sea at level \(\mu\).
  \item For every subset \(S \subset \Lambda_{d,L}\) of size \(\abs{S} = h\) filling the Fermi sea at level \(\mu \in \R\),
  \begin{equation}\label{eq:polarized-grand}
    E_F(d, L, h) + (2d - \mu) h = G_F(d, L, \mu), \qquad
    G_L(h, \mu) \le G_F(d, L, \mu).
  \end{equation}
\end{enumerate}
\end{proposition}

A key elementary link between fixed hole number \(h\) and the grand-canonical regime \(\mu = a^2\) (\(a \le a_0\), \(a^2 L \ge 2\)) explains the explicit square-root-of-volume constant \(C_d = 4^d + 1\) in Theorem~\ref{thm:saturation}.

\begin{lemma}[Fermi-level selection in the finite-volume window]\label{lem:window-select}
Let \(d \ge 1\) and \(a_0 > 0\). There exists \(\delta_0 \in (0, 1)\) such that for every \(L \ge 1\) and every integer \(h\) satisfying \((4^d + 1)\sqrt{L^d} \le h \le \delta_0 L^d\), there exist a subset \(S \subset \Lambda_{d,L}\) with \(\abs{S} = h\) and a scale \(a > 0\) such that \(S\) fills the Fermi sea at level \(\mu = a^2\) and simultaneously
\begin{equation}\label{eq:window-select}
  0 < a \le a_0, \qquad \lceil 1/a \rceil \le a L, \qquad a^2 L \ge 2.
\end{equation}
\end{lemma}

\begin{proof}
Set \(b := \min(a_0, 1)\) and \(r := b/(8(d+1)) \in (0, 1]\), so that \(d(8r)^2 \le b^2\), and take \(\delta_0 := r^d/2 \in (0, 1)\). For any \((L, h)\) in the window, \(h < r^d L^d \le L^d\). By sorting the finite set \(\Lambda_{d,L}\) in nondecreasing order of \(w(k)\) (valid for every \(L \ge 1\) without requiring \(L \ge 4\)), there exist \(S \subset \Lambda_{d,L}\) of size \(h\) and \(\mu \ge 0\) such that \(S\) fills the Fermi sea at level \(\mu\).

To bound \(\mu\) from below, let \(\rho_L(u) := \min(u, L - u)\) be the periodic distance to \(0\) on \(\Z/L\Z\). Using \(\sin\theta \ge (2/\pi)\theta\) on \([0, \pi/2]\), we have \(16\,\rho_L(k_\alpha)^2 \le 4\sin^2(\pi k_\alpha / L)\,L^2 \le w(k) L^2\) for every coordinate \(\alpha\). Thus any momentum \(k\) with \(w(k) L < 2\) satisfies \(\rho_L(k_\alpha) < \lceil \sqrt{L} \rceil\) for all \(\alpha\). Since each integer distance in \([0, n-1]\) corresponds to at most two values \(\pm j \bmod L\), at most \((2\lceil \sqrt{L} \rceil)^d \le (4\sqrt{L})^d = 4^d \sqrt{L^d}\) momenta satisfy \(w(k) L < 2\) (using \(\lceil \sqrt{L} \rceil < \sqrt{L} + 1 \le 2\sqrt{L}\)). Because \(h \ge (4^d + 1)\sqrt{L^d} > 4^d \sqrt{L^d}\), the level \(\mu\) must satisfy \(\mu L \ge 2\), hence \(\mu > 0\).

To bound \(\mu\) from above, consider the inner momentum cube \(\{0, 1, \dots, \lceil r L \rceil - 1\}^d \subset \Lambda_{d,L}\). Since \(\sin(\pi j / L) \le \pi j / L \le 4r\) for \(j < \lceil r L \rceil\), every \(k\) in this cube has \(w(k) \le d(8r)^2\). If \(\mu > d(8r)^2\), then every mode in this cube would belong to \(S\), giving \(h = \abs{S} \ge \lceil r L \rceil^d \ge r^d L^d\), contradicting \(h < r^d L^d\). Hence \(\mu \le d(8r)^2 \le b^2\). Setting \(a := \sqrt{\mu}\) gives \(0 < a \le \min(a_0, 1)\), \(a^2 L \ge 2\), and \(\lceil 1/a \rceil < 1/a + 1 \le a L\) since \(a^2 L \ge 2 \ge 1 + a\).
\end{proof}

Finally, define the shifted kinetic energy of any vector \(f \in \cF_{d,L}\) at hole count \(h\) by
\begin{equation}\label{eq:model-kinetic}
  K_h(f) := \ip{H_{d,L,h} f}{f}_{\R} + 2d h \norm{f}^2.
\end{equation}
On the physical subspace \(\cH_{d,L,h}\) with \(L \ge 4\), \(K_h(f)\) equals one-half of the nonnegative sum over all directed nearest-neighbor bonds of the squared hole-hopping differences, yielding a universal finite-volume charge-exclusion inequality valid for arbitrary physical states.

\begin{proposition}[Charge-exclusion inequality]\label{prop:charge-exclusion}
Let \(d \ge 2\), \(L \ge 4\), \(h \ge 0\), and \(f \in \cH_{d,L,h}\). Then for every integer radius \(1 \le r \le L\),
\begin{equation}\label{eq:charge-exclusion}
  0 \le K_h(f) \qquad \text{and} \qquad
  r^d \Bigl(h \norm{f}^2 - \bigl(11 \cdot 10^d r\bigr)^2 K_h(f)\Bigr) \le L^d \norm{f}^2.
\end{equation}
\end{proposition}

\section{Hole--Singlet Correlations}\label{sec:contacts}

We now turn to the microscopic consequences of assuming a non-maximal-spin grand-canonical minimizer at chemical potential \(\mu = a^2\). The central objective of this section is to control the conditional density of holes adjacent to spin-singlet electron pairs and to derive uniform doubling, quadratic radius scaling, and localized defect bounds across all intermediate scales.

\subsection{Singlet projections}\label{subsec:singlet-defs}

On \(\Lambda_{d,L}\), define the periodic \(\ell^\infty\) distance \(\mathrm{dist}_\infty(x, z) := \max_{1 \le \alpha \le d} \rho_L(x_\alpha - z_\alpha)\) and the closed \(\ell^\infty\) ball \(B_r(z) := \{x \in \Lambda_{d,L} : \mathrm{dist}_\infty(x, z) \le r\}\) of integer radius \(r \ge 0\). For each site \(x \in \Lambda_{d,L}\), let \(Q_x^{\mathrm{vac}}\) be the diagonal projection onto configurations having a hole at \(x\) (\(x \in A(c) \setminus B(c)\)), and let \(Q_x^{\mathrm{occ}}\) be the diagonal projection onto configurations with even spin-bit parity at \(x\) (on valid configurations without double occupancy, \(Q_x^{\mathrm{occ}}\) projects onto single occupancy at \(x\)).

For any permutation \(\pi\) of \(\Lambda_{d,L}\), let \(\tau_\pi\) be the unitary pullback operator \((\tau_\pi f)(c) := f(\pi^* c)\) on \(\cF_{d,L}\), where \(\pi^* c\) is uniquely specified by
\begin{equation}\label{eq:pullback-def}
  B(\pi^* c) := \pi^{-1}\bigl(B(c)\bigr), \qquad
  A(\pi^* c) := \bigl(A(c) \triangle B(c)\bigr) \triangle B(\pi^* c).
\end{equation}
Thus \(\tau_\pi\) preserves the odd-parity site set \(A(c) \triangle B(c)\) for every configuration \(c\); on valid configurations (\(D(c) = 0\)), \(\tau_\pi\) keeps all holes fixed and permutes only the electron spins whenever \(\pi\) preserves the occupied-site set. In particular, writing \(\tau_{xy} := \tau_{(x\;y)}\) for the transposition of sites \(x\) and \(y\), the two-site spin-singlet projection
\begin{equation}\label{eq:singlet-proj}
  P_{xy}^- := \frac{1}{2}\bigl(I - \tau_{xy}\bigr)\, Q_x^{\mathrm{occ}} Q_y^{\mathrm{occ}}
\end{equation}
preserves validity on \(\cH_{d,L,h}\) and projects onto the spin-singlet state on occupied sites \(x, y\). For any state \(f \in \cF_{d,L}\), integer radius \(r \ge 0\), and site subset \(S \subset \Lambda_{d,L}\), define the pair singlet density \(\rho_{\mathrm{s}}(f; x, y) := \norm{P_{xy}^- f}^2\), the local singlet count on \(S\), the ordered short-range singlet sum, and the conditioned nearest-neighbor hole-singlet contact sum by
\begin{align}
  \mathcal{P}_S(f) &:= \sum_{x \in S}\sum_{y \in S} \norm{P_{xy}^- f}^2,
  &
  D_r(f) &:= \sum_{i \in \Lambda_{d,L}} \sum_{k \in B_r(i)} \norm{P_{ik}^- f}^2, \label{eq:short-pairs}\\
  \eta_f(u; i, k) &:= \norm{Q_{i+u}^{\mathrm{vac}} P_{ik}^- f}^2,
  &
  \mathcal{C}_r(f) &:= \sum_{u \in \cN_{d,L}} \sum_{i \in \Lambda_{d,L}} \sum_{k \in B_r(i)} \eta_f(u; i, k). \label{eq:contacts-def}
\end{align}

\begin{definition}[Lower-spin grand-canonical minimizer]\label{def:lower-grand}
Given \(h, m \in \Nat\) and \(a \in \R\), a state \(f \in \cF_{d,L}\) is a \emph{lower-spin grand-canonical minimizer} at parameters \((h, m, a)\) if:
\begin{enumerate}
  \item \(f \in \cU_{d,L,h}\) (physical and normalized), \(m > 0\), \(f\) has down-spin weight \(m\), and \(S^+ f = 0\);
  \item \(H_{d,L,h} f = E_{\mathrm{gs}}(d, L, h) f\); and
  \item \(G_L(h, a^2) \le G_L(j, a^2)\) for every integer \(0 \le j \le L^d\).
\end{enumerate}
\end{definition}

By the whole-eigenspace highest-weight reduction of Section~\ref{subsec:attainment} and Proposition~\ref{prop:polarized-energy}, if a box \((d, L, h)\) with \(L \ge 4\) fails to be globally spin-saturated and \(S \subset \Lambda_{d,L}\) of size \(h\) fills the Fermi sea at \(\mu = a^2\), then letting \(j \in \{0, \dots, L^d\}\) minimize \(j' \mapsto G_L(j', a^2)\) produces a lower-spin grand-canonical minimizer: if \((d, L, j)\) is unsaturated, the reduction supplies a lower-spin grand-canonical minimizer at charge \(j\); if \((d, L, j)\) is already saturated, then \(G_L(h, a^2) \le G_F(d, L, a^2) \le G_L(j, a^2)\) implies that the originally unsaturated charge \(h\) itself minimizes \(G_L(\cdot, a^2)\), yielding a lower-spin grand-canonical minimizer at charge \(h\).

\subsection{Discrete Gaussian contact iteration}\label{subsec:contact-bounds}

Because the average hole density is \(O(a^d)\), one expects the conditional probability that a hole sits immediately adjacent to a spin singlet to scale at most as \(O(a^d)\) relative to the singlet weight itself, without assuming statistical independence of holes and singlets. The next theorem establishes this bound uniformly across all scales \(r \ge a^{-1}\) by a purely finite-volume discrete Gaussian iteration.

\begin{theorem}[Conditioned hole-singlet contact bound]\label{thm:contact-bound}
Let \(d \in \{2, 3\}\). There exist constants \(a_0 > 0\) and \(C > 0\) depending only on \(d\) such that for every \(L \ge 4\), every \(a \in (0, a_0]\) satisfying \(\lceil 1/a \rceil \le a L\) and \(a^2 L \ge 2\), every lower-spin grand-canonical minimizer \((h, m, a, f)\), and every integer \(r\) with \(a r \ge 1\),
\begin{equation}\label{eq:contact-bound}
  \mathcal{C}_r(f) \le C a^d D_r(f).
\end{equation}
\end{theorem}

\begin{proof}[Outline of the proof]
Fix an ordered pair \(t = (i, j) \in \Lambda_{d,L}^2\), set \(q(t, x) := \norm{Q_x^{\mathrm{vac}} P_{ij}^- f}^2\) (which vanishes at \(x \in \{i, j\}\)), and introduce the exponential pair weight \(w_t := \exp(-2 A\,\mathrm{dist}_\infty(i, j)/r)\), where \(A > 0\) is the doubling exponent for short-range singlet sums. Define the weighted singlet mass and weighted boundary contact sum
\[
  B := \sum_t w_t^2 \norm{P_t^- f}^2, \qquad
  W_{\mathrm{c}} := \sum_t w_t^2 \sum_{x \sim y} \bigl(\1_{\{i,j\}}(x) + \1_{\{i,j\}}(y)\bigr)\, q(t, x),
\]
summed over directed nearest-neighbor edges \(x \sim y\). Attenuation estimates give \(B \le 2 D_r(f)\) and \(\mathcal{C}_r(f) \le \ee^{4A} W_{\mathrm{c}}\).

To pass from nearest-neighbor contacts to the inter-hole spacing \(a^{-1}\), define the discrete Gaussian kernel \(G_k(z) := \exp(-\sum_{\alpha=1}^d \rho_L(z_\alpha)^2 / k^2)\) and the weighted Gaussian moments \(M_k := \sum_t w_t^2 \sum_z G_k(z - i)\, q(t, z)\). Elementary finite-volume profile bounds yield \(M_k \le K_d B\) whenever \(a k \le 1\) (for a dimension-dependent constant \(K_d > 0\)), together with \(W_{\mathrm{c}} \le 4d\,\ee^2 M_k\) for all \(k \ge 1\). For \(k \ge 2\) and \(4k^2 \le L\), the discrete kernel obeys the one-step heat inequality
\begin{equation}\label{eq:discrete-heat}
  \sum_{u \in \cN_{d,L}} G_k(x + u)
  \le 2d\bigl(1 - k^{-2} + k^{-4}\bigr) G_k(x) + \frac{2(k+2)}{k^2}\bigl(G_{k+1}(x) - G_k(x)\bigr).
\end{equation}
Inserting an \(\uparrow\) electron into the vacancy of \(Q_z^{\mathrm{vac}} P_t^- f\) and exploiting grand-canonical minimality at charge \(h - 1\) gives a marked-pair row equation expressing the energy difference in terms of \(q(t, z)\) and hops originating at \(z\); transporting the pair labels \((i, j)\) across a single nearest-neighbor exchange changes the weight pointwise by at most \(K'_d a w_t\), which contributes at most \(K''_d a W_{\mathrm{c}}\) after weighted summation. Controlling the second-hole localization error via a two-vacancy pocket trace at inverse length \(k^{-1}\) and then restoring inverse length \(a\) yields, for \(U_k := M_k / k^d\) (subject to \(2 a k \le 1\), \(4(2k)^2 \le L\), and dimension-dependent smallness thresholds on \(a\) and \(k^{-1}\)), the recurrence
\begin{equation}\label{eq:gaussian-recurrence}
  U_k \le U_{k+1} + F_d\bigl((a + k^{-2}) U_{4k} + a W_{\mathrm{c}}\bigr).
\end{equation}
Choosing an integer \(K \ge 4\) sufficiently large that \(1/K\) lies below the marked-pair threshold and \(2 F_d / K \le 1/4\), then \(\varepsilon \in (0, 1/4]\) with \(F_d \varepsilon(1 + 4d\,\ee^2 K^d) \le 1/4\), and restricting \(a \le a_0\) below both \(\varepsilon/(2K)\) and the weight-attenuation threshold with \(N = \lfloor \varepsilon / a \rfloor\), every \(k \in [K, N)\) satisfies \(a k \le 1/4\) and hence \(4(2k)^2 \le 1/a^2 \le L\) from \(a^2 L \ge 2\). Telescoping~\eqref{eq:gaussian-recurrence} from \(k = K\) to \(N\) absorbs the error into \(\frac{1}{2} \max_{K \le k \le 4N} U_k\). Since \(U_k \le K_d (2/\varepsilon)^d a^d B\) for \(N \le k \le 4N\), this closes \(W_{\mathrm{c}} \le K'''_d a^d B \le 2 K'''_d a^d D_r(f)\) and gives~\eqref{eq:contact-bound}.
\end{proof}

Extending Theorem~\ref{thm:contact-bound} from the radius-summed contact \(\mathcal{C}_r(f)\) to individual pair displacements \(v \in B_r(0)\) and unrestricted vacancy offsets \(u \in \Lambda_{d,L}\) combines shifted Gaussian bounds at the two offsets \(u\) and \(u - v\) with occupied-site midpoint averaging across local cells and a rare-event estimate controlling crowded-vacancy regions via local charge exclusion.

\begin{theorem}[Fixed-displacement three-point contact bound]\label{thm:fixed-contact}
Let \(d \in \{2, 3\}\). There exist constants \(a_0 > 0\) and \(C > 0\) depending only on \(d\) such that for every \(L \ge 384\), every \(a \in (0, a_0]\) with \(\lceil 1/a \rceil \le a L\) and \(a^2 L \ge 2\), every lower-spin grand-canonical minimizer \((h, m, a, f)\), every integer \(r\) with \(a r \ge 1\) and \(2r \le L\), and all displacements \(u \in \Lambda_{d,L}\) and \(v \in B_r(0)\),
\begin{equation}\label{eq:fixed-contact}
  r^d \sum_{x \in \Lambda_{d,L}} \norm{Q_{x+u}^{\mathrm{vac}} P_{x, x+v}^- f}^2 \le C a^d D_r(f).
\end{equation}
\end{theorem}

\subsection{Quadratic singlet scaling}\label{subsec:defect-obstruction}

To obtain sharp long-range singlet scaling \(D_s(f)/s^d \le C(s/r)^2 D_r(f)/r^d\) for \(a r \ge 1\), \(r \le L\), and \(s \ge r\) (using an occupied-site search valid for any \(0 < r \le L\)) without any logarithmic loss, we decompose \(f\) onto fixed vacancy sheets \(X = X_{\mathrm{hole}}(c)\). On a fixed sheet \(X\), the singlet weight \(e_X(i, j) := \norm{P_{ij}^- f_X}^2\) obeys the triangle inequality \(e_X(i, j) \le 2(e_X(i, y) + e_X(y, j))\) whenever \(y \notin X\), which fails when \(y\) is vacant. Instead, for each site \(y\) we select the smallest dyadic radius \(t_k = 16^k r\) such that \(B_{t_k}(y)\) contains at least \(t_k^d / (2 \cdot 16^d)\) occupied sites (guaranteed to terminate at or before the first \(k\) with \(L \le 16^k r \le 16 L\) once \(h \le L^d/2\)), and define a \emph{single} uniform probability distribution \(p_y\) over the occupied sites in \(B_{t_k}(y)\) independent of the pair displacement. Averaging \(b(i, j) := \sum_{u,v} p_i(u) p_j(v) e_X(u, v)\) yields a midpoint inequality \(b(i, j) \le 2(b(i, y) + b(y, j))\) valid for every \(y \in \Lambda_{d,L}\), paying the search cost only once at the endpoints; rare high-vacancy events (\(k \ge 1\)) are controlled by local charge exclusion and a preliminary exponent-\(5/2\) bound, producing a convergent geometric series \(\sum_{k \ge 1} (k+1) 4^{1-k}\).

Putting together the contact bound, reverse doubling, exact quadratic growth, and a localized variational projection onto a ball of radius \(r\) establishes all finite-volume constraints forced by any failure of the saturation window.

\begin{theorem}[All-radius defect obstruction]\label{thm:defect-obstruction}
Let \(d \in \{2, 3\}\). Suppose there do not exist constants \(C > 0\) and \(\delta_0 \in (0, 1)\) such that every even box \((d, L, h)\) with \(C\sqrt{L^d} \le h \le \delta_0 L^d\) is globally spin-saturated. Then there exists a constant \(C > 0\) depending only on \(d\) such that for every \(\delta > 0\), there exist an even \(L \ge 4\), a scale \(a \in (0, \delta]\) satisfying \(\lceil 1/a \rceil \le a L\) and \(a^2 L \ge 2\), integers \(h \le L^d\) and \(m > 0\), and a lower-spin grand-canonical minimizer \(f \in \cU_{d,L,h}\) at \((h, m, a)\) such that:
\begin{enumerate}
  \item \(\frac{1}{2}(a L / (16(d+1)))^d \le h \le C(a L)^d\), \(0 \le \Smax - m\), \(\mathbf{S}_h^2 f = (\Smax - m)(\Smax - m + 1) f\), and \(G_L(h, a^2) \le G_F(d, L, a^2)\).
  \item For every integer radius \(r\) satisfying \(a r \ge 1\) and \(r \le L\):
  \begin{enumerate}
    \item \(D_r(f) > 0\) and \(\mathcal{C}_r(f) \le C a^d D_r(f)\);
    \item for every integer \(1 \le b \le 6r\), \(r^d D_b(f) \le C b^d D_r(f)\);
    \item for every integer \(s \ge r\),
    \begin{equation}\label{eq:quadratic-growth}
      r^{d+2} D_s(f) \le C s^{d+2} D_r(f), \qquad
      r^{d+2} \sum_{x \in \Lambda_{d,L}} \norm{P_{x, x+v}^- f}^2 \le C s^2 D_r(f)
      \quad (\forall v \in B_s(0));
    \end{equation}
    \item there exist a center \(z \in \Lambda_{d,L}\) and a unit state \(u \in \cU_{d,L,h}\) orthogonal to every \(v \in \cF_{d,L}\) with \(\mathcal{P}_{B_r(z)}(v) = 0\), such that
    \begin{equation}\label{eq:local-defect}
      \mathcal{P}_{B_r(z)}(u) \ge \frac{r^d}{8}, \qquad
      \ip{H_{d,L,h} u}{u}_{\R} \le E_{\mathrm{gs}}(d, L, h) + \frac{C a^d}{r}.
    \end{equation}
  \end{enumerate}
\end{enumerate}
\end{theorem}

\section{Exchange Coercivity}\label{sec:exchange}

To convert the singlet-correlation bounds of Section~\ref{sec:contacts} into a sharp lower bound on the grand-canonical excess kinetic energy, we express hole motion through a signed real bilinear exchange form on site-indexed Fock fields, derive exact one-body and punctured-box stiffness inequalities, and establish the moving-exchange quadratic floor needed for the pressure comparison.

\subsection{One-body and punctured-box rigidity}\label{subsec:rigidity}

We begin with two one-body rigidity bounds that quantify the kinetic energy cost of spatial spin modulation in the one-body setting when \(a^2 L \ge 2\). The first treats physical states whose electron annihilation operator is rank-one in spin at every lattice site (allowing arbitrary charge correlations among the holes).

\begin{theorem}[Spin-line rigidity]\label{thm:spin-line-rigidity}
Let \(d \ge 2\). There exists \(\delta_0 \in (0, 1)\) depending only on \(d\) such that for every \(L \ge 1\) and every integer \(h\) satisfying \((4^d + 1)\sqrt{L^d} \le h \le \delta_0 L^d\), if \(u : \Lambda_{d,L} \times \{\uparrow, \downarrow\} \to \C\) satisfies \(\sum_{\sigma} \abs{u_x(\sigma)}^2 = 1\) for all \(x \in \Lambda_{d,L}\), and if \(f \in \cU_{d,L,h}\) obeys \(\ip{H_{d,L,h} f}{f}_{\R} \le E_F(d, L, h)\) together with the sitewise rank-one factorization
\[
  \forall x \in \Lambda_{d,L},\ \exists g_x \in \cF_{d,L}\ \text{such that}\ c_{x,\sigma} f = u_x(\sigma)\, g_x
  \quad (\sigma \in \{\uparrow, \downarrow\}),
\]
then \(\ip{H_{d,L,h} f}{f}_{\R} = E_F(d, L, h)\), \(\mathbf{S}_h^2 f = \Smax(\Smax + 1) f\), and the spin projector \(u_x(\sigma)\,\overline{u_x(\tau)}\) is independent of \(x \in \Lambda_{d,L}\) for all \(\sigma, \tau \in \{\uparrow, \downarrow\}\).
\end{theorem}

At the level of single-particle density matrices \(G\) commuting with a Hermitian spin involution \(N\), the same Brillouin-zone crossing geometry yields a quantitative uniform band-rigidity inequality.

\begin{theorem}[Uniform band rigidity]\label{thm:band-rigidity}
Let \(d \in \{2, 3\}\), \(L \ge 1\), and \(a \in (0, 1/8192]\) with \(a^2 L \ge 2\). Let \(M : \Lambda_{d,L} \to M_2(\C)\) define the block-Toeplitz operator \(N_{(k,\sigma),(l,\tau)} := M(l - k)_{\sigma\tau}\) on \(\Omega_{d,L}\), and let \(G\) be a matrix on \(\Omega_{d,L}\). Suppose \(N^\dagger = N\), \(N^2 = I\), \(0 \le G \le I\) in the positive semidefinite order, and \(G N = N G\). Then
\begin{equation}\label{eq:band-rigidity}
\begin{split}
  (a L)^d \sum_{q \in \Lambda_{d,L}} \min\!\Bigl(\frac{w(q)}{a^2}, 1\Bigr)\, \norm{M(q)}_{\mathrm{HS}}^2
  &\le 8192^d \cdot 24576^2 \sum_{i = (k,\sigma) \in \Omega_{d,L}}
    \Bigl(\max\!\Bigl(\frac{w(k)}{a^2} - 1, 0\Bigr)\re G_{ii} \\
  &\qquad\qquad\qquad\qquad\qquad
      + \max\!\Bigl(1 - \frac{w(k)}{a^2}, 0\Bigr)(1 - \re G_{ii})\Bigr),
\end{split}
\end{equation}
where \(\norm{M(q)}_{\mathrm{HS}}^2 = \sum_{\sigma,\tau} \abs{M(q)_{\sigma\tau}}^2\).
\end{theorem}

A crucial ingredient in bounding the kinetic loss incurred when a hole hops around a spin defect is the exact discrete Dirichlet energy of a vector field on a finite hypercubic box with its center vertex removed. Let \(Q_r^d := \{0, 1, \dots, 2r\}^d\) denote the discrete box of side \(2r + 1\) with center \(o = (r, \dots, r)\). For any \(v \in \C^d\) and any potential \(g : Q_r^d \to \C\), consider the punctured Dirichlet energy
\begin{equation}\label{eq:punctured-dirichlet}
  \mathcal{E}_{d,r}(g, v) := \sum_{\substack{x \in Q_r^d,\ 1 \le j \le d \\ x_j < 2r,\ x \neq o,\ x + e_j \neq o}} \abs{g(x) - g(x + e_j)}^2
    + \sum_{i=1}^d \abs{g(o + e_i) - g(o - e_i) + v_i}^2.
\end{equation}
Exact integer potential equations solved and verified symbolically in Lean's kernel yield sharp rational coercivity constants on \(Q_2^d\) (\(5^d\) boxes) and on the wider square \(Q_5^2\) (\(11^2\) box).

\begin{theorem}[Punctured-box Dirichlet stiffness]\label{thm:punctured-box}
For every \(v \in \C^d\) and every \(g : Q_r^d \to \C\):
\begin{enumerate}
  \item \emph{Five-by-five boxes (\(r = 2\), \(d \in \{2, 3\}\)).} Setting \(\sigma_2^{(5)} := 13/31\) and \(\sigma_3^{(5)} := 10855/17107\), one has \(\sigma_2^{(5)} > \sqrt{2} - 1\), \(\sigma_3^{(5)} > 5/8\), and
  \begin{equation}\label{eq:punctured-5}
    \sigma_d^{(5)} \sum_{i=1}^d \abs{v_i}^2 \le \mathcal{E}_{d,2}(g, v).
  \end{equation}
  \item \emph{Eleven-by-eleven square (\(r = 5\), \(d = 2\)).} Setting \(\sigma_2^{(11)} := 955522687/2089884957\), one has \((1 - \sigma_2^{(11)})/(1 - 1/80) < 11/20\) and
  \begin{equation}\label{eq:punctured-11}
    \sigma_2^{(11)} \sum_{i=1}^2 \abs{v_i}^2 \le \mathcal{E}_{2,5}(g, v).
  \end{equation}
\end{enumerate}
\end{theorem}

The effective stiffness and magnetic loss parameters used in the continuum comparison integral (Section~\ref{sec:continuum}) and pressure closure (Section~\ref{sec:closure}) are defined directly from Theorem~\ref{thm:punctured-box}:
\begin{equation}\label{eq:effective-loss}
  \sigma_d :=
  \begin{cases}
    955522687 / 2089884957, & d = 2,\\
    10855 / 17107, & d = 3,
  \end{cases}
  \qquad
  \ell_d := 1 - \sigma_d.
\end{equation}
In both dimensions, \((1 - \sigma_d)/(1 - 1/80)\) lies strictly below \(11/20\) (in fact below \(3/8\) in \(d = 3\)), providing the margin needed for the continuum integral lower bound in Section~\ref{sec:continuum}.

\subsection{Finite-volume exchange decomposition}\label{subsec:exchange-identity}

For a state \(f \in \cF_{d,L}\), define the hole-filling row vectors \(R_x f := c_{x,\uparrow}^\dagger Q_x^{\mathrm{vac}} f\) and the localized slot field \(F_x : \Lambda_{d,L} \to \cF_{d,L}\) by \(F_x(y) := \delta_{xy} R_x f\). On fields \(U, V : \Lambda_{d,L} \to \cF_{d,L}\), define the real symmetric bilinear exchange form
\begin{equation}\label{eq:exchange-form}
  \mathcal{D}(U, V) := \sum_{x \in \Lambda_{d,L}} \sum_{y \in \Lambda_{d,L}} \ip{U(x)}{\tau_{xy} V(y)}_{\R}.
\end{equation}
Let \(J_x\) denote the simultaneous spin-bit toggle \((J_x v)(c) := v(c \triangle \{(x, \uparrow), (x, \downarrow)\})\) at site \(x\). Whenever every component \(U(x)\) vanishes on configurations with \(x \in B(c)\) (in particular, for every real linear combination of \(F_x\) and its slot projections below), the exchange form satisfies the exact norm identity
\begin{equation}\label{eq:slot-gram}
  \mathcal{D}(U, U) = \Bigl\lVert \sum_x U(x) \Bigr\rVert^2
    + \Bigl\lVert \sum_x J_x U(x) \Bigr\rVert^2
    - \sum_x \norm{U(x)}^2,
\end{equation}
whose negative diagonal term reflects the indefiniteness of \(\mathcal{D}\) on general spin-entangled fields. For each site \(z \in \Lambda_{d,L}\), define the slot-gathering projection \(\Pi_z\) acting on a field \(U\) by
\[
  (\Pi_z U)(x)(c) :=
  \begin{cases}
    U(x)(c), & z \in A(c) \triangle B(c)\ \text{(i.e., } z \text{ has odd parity)},\\
    \sum_{y \in \Lambda_{d,L}} (\tau_{zy} U(y))(c), & z \notin A(c) \triangle B(c)\ \text{and } x = z,\\
    0, & \text{otherwise},
  \end{cases}
\]
so that \(N_z := 2 \Pi_z - I\) is a \(\mathcal{D}\)-self-adjoint involution with \(N_x F_x = F_x\). Writing \(H_1(x, y, z) := \norm{Q_x^{\mathrm{vac}} P_{yz}^- f}^2\) and \(H_2(x, y, z) := \ip{R_x f}{\tau_{xy} R_y(P_{xz}^- f)}_{\R}\), we obtain an exact finite-volume identity that isolates a positive short-range singlet sum from the normalized grand-canonical excess energy without any assumption on the sign of spin structure factors.

\begin{theorem}[Exact finite-volume exchange identity]\label{thm:exchange-identity}
Let \(d \in \{2, 3\}\). There exists a constant \(c > 0\) depending only on \(d\) (explicitly \(c = 4 / (18 \cdot 4^d \cdot 8192^d \cdot 24576^2)\)) such that for every \(L \ge 4\), every \(a \in (0, 1/8192]\) with \(a^2 L \ge 2\), and every integer \(r \ge 1\) with \(a r \le 2\), there exist real coefficient arrays \(t : \Omega_{d,L} \times \Lambda_{d,L} \to \R\) and \(u : \Omega_{d,L} \times \Lambda_{d,L} \times \Lambda_{d,L} \to \R\) such that for every \(h \ge 0\) and every physical vector \(f \in \cH_{d,L,h}\), setting
\[
  V_i := \sum_{x} t_i(x) F_x - \sum_{x, z} u_i(x, z) (2\Pi_z - I) F_x, \qquad
  g_i(x) := \sum_{z} u_i(x, z) (I - 4 P_{xz}^-) f,
\]
and defining the three-point exchange error
\begin{align*}
  \mathrm{err}_i &:= \sum_x \Bigl(\norm{g_i(x)}^2 - \Bigl(\sum_y u_i(x, y)\Bigr)^2 \norm{f}^2
    + 4 \sum_{y, z} u_i(x, y) u_i(x, z) \rho_{\mathrm{s}}(f; y, z)\Bigr) \\
  &\quad - 8 \sum_{x, y, z} u_i(x, y) u_i(x, z) H_1(x, y, z) \\
  &\quad - 8 \sum_{x, y, z} \bigl(u_i(x, z) u_i(y, z) - u_i(x, y) u_i(y, z) - u_i(x, z) u_i(y, x)\bigr) H_2(x, y, z),
\end{align*}
one has the exact identity
\begin{equation}\label{eq:exchange-identity}
\begin{split}
  \frac{K_h(f) - a^2 h \norm{f}^2 - G_F(d, L, a^2) \norm{f}^2}{a^2}
  &= c\, a^d \frac{D_r(f)}{r^d}
    + \sum_{i = (k,\sigma) \in \Omega_{d,L}} \Bigl\lvert \frac{w(k)}{a^2} - 1 \Bigr\rvert
      \biggl(\mathcal{D}(V_i, V_i) \\
  &\qquad\qquad\qquad\qquad
      + \sum_{\tau \in \{\uparrow,\downarrow\}} \Bigl\lVert \sum_x c_{x,\tau} g_i(x) \Bigr\rVert^2 - \mathrm{err}_i\biggr).
\end{split}
\end{equation}
\end{theorem}

\subsection{Moving-exchange coercivity}\label{subsec:coercivity}

Because \(\mathcal{D}(U, U)\) contains a negative diagonal term in~\eqref{eq:slot-gram}, controlling the residual fields in~\eqref{eq:exchange-identity} and in the pressure comparison of Section~\ref{sec:closure} requires coercivity bounds showing that \(\mathcal{D}\) is bounded below up to errors controlled by the singlet scale \(a^{2d} D_R(f)\).

For a site \(x \in \Lambda_{d,L}\) and field \(U\), define the even-parity gathered state \(J_x^{\mathrm{ev}}(U) := Q_x^{\mathrm{occ}} \sum_z \tau_{xz} U(z)\) and the odd-parity component \((O_x U)(z) := (I - Q_x^{\mathrm{occ}}) U(z)\). Applying the slot projection twice along each nearest-neighbor bond \((y, y + v)\) yields the following finite-range kinetic remainder bound.

\begin{theorem}[Kinetic remainder coercivity]\label{thm:kinetic-remainder}
Let \(d \in \{2, 3\}\). There exist constants \(a_0 > 0\) and \(C > 0\) depending only on \(d\) such that for every \(L \ge 384\), every \(a \in (0, a_0]\) with \(\lceil 1/a \rceil \le a L\) and \(a^2 L \ge 2\), every lower-spin grand-canonical minimizer \((h, m, a, f)\), every pair of integers \(k, r\) satisfying \(a 2^k \ge 1\), \(2^k \le r\), and \(16r \le L\), and every real kernel family \(b : \Lambda_{d,L} \times \Lambda_{d,L} \to \R\) and weight \(W \ge a\) obeying, for all \(v \in \cN_{d,L}\),
\[
  \operatorname{supp} b_v \subset B_r(0), \quad
  \sum_z \abs{b_v(z)} \le W, \quad
  \sup_z \abs{b_v(z)} \le \frac{W}{r^d}, \quad
  \sum_z \abs{b_v(z + v) - b_v(z)} \le a W,
\]
the residual field \(Z_{v,y} := F_y - F_{y+v} - \sum_z b_v(z - y) F_z\) satisfies
\begin{equation}\label{eq:kinetic-remainder}
\begin{split}
  \frac{1}{2} \sum_{v \in \cN_{d,L}} \sum_{y \in \Lambda_{d,L}}
    \Bigl(\norm{J_{y+v}^{\mathrm{ev}}(Z_{v,y})}^2 + \norm{J_y^{\mathrm{ev}}(O_{y+v} Z_{v,y})}^2\Bigr)
  &\le \sum_{v \in \cN_{d,L}} \sum_{y \in \Lambda_{d,L}} \mathcal{D}(Z_{v,y}, Z_{v,y}) \\
  &\quad + C (k + 1)^2 W^2 a^d \frac{D_r(f)}{r^d}.
\end{split}
\end{equation}
\end{theorem}

The decisive real-space coercivity estimate entering the final pressure contradiction replaces finite support by rapid polynomial decay of exponent \(1212\) around each center \(z \in \Lambda_{d,L}\) and drives the negative lower floor down to an arbitrarily small fraction \(\varepsilon > 0\) of \(a^{2d} D_R(f)\).

\begin{theorem}[Uniform moving-exchange lower bound]\label{thm:moving-exchange}
Let \(d \in \{2, 3\}\) and let \(K > 0\) and \(\varepsilon > 0\) be arbitrary. There exists a threshold \(u > 0\) depending only on \((d, K, \varepsilon)\) such that for every \(L \ge 3072\), every \(a \in (0, u]\) with \(\lceil 1/a \rceil \le a L\) and \(a^2 L \ge 2\), every lower-spin grand-canonical minimizer \((h, m, a, f)\), every integer \(R\) with \(1 \le a R \le 2\) and \(2R \le L\), and every pair of real kernels \(t : \Lambda_{d,L}^2 \to \R\) and \(U : \Lambda_{d,L}^3 \to \R\) satisfying the rapid decay bounds
\begin{align}
  \abs{t(z, x)} &\le K a^d, &
  \abs{t(z, x)} &\le \frac{K a^d}{n^{1212}} \quad (n \ge 1,\ x \notin B_{n R}(z)), \label{eq:move-decay-t}\\
  \abs{U(z, x, y)} &\le K a^{2d}, &
  \abs{U(z, x, y)} &\le \frac{K a^{2d}}{n^{1212}} \quad (n \ge 1,\ x \notin B_{n R}(z)\ \text{or}\ y \notin B_{n R}(z)), \label{eq:move-decay-U}
\end{align}
writing \(H(x, y; g) := \ip{R_x f}{\tau_{xy} R_y g}_{\R}\), one has the uniform quadratic lower bound
\begin{equation}\label{eq:moving-exchange}
\begin{split}
  -\varepsilon\, a^{2d} D_R(f)
  \le \sum_{z \in \Lambda_{d,L}} \biggl[
    &\sum_{x, y} t(z, x) t(z, y) H(x, y; f)
    + \sum_x \Bigl(\sum_y U(z, x, y)\Bigr)^2 \norm{f}^2 \\
    &- 4 \sum_{x, y, k} U(z, x, y) U(z, x, k) \rho_{\mathrm{s}}(f; y, k) \\
    &- 2 \sum_{x, y, k} U(z, x, k) t(z, y) \bigl(H(x, y; f) - 4 H(x, y; P_{xk}^- f)\bigr)
  \biggr].
\end{split}
\end{equation}
\end{theorem}

The same underlying moving-exchange estimate behind Theorem~\ref{thm:moving-exchange}, combined with dedicated noise and Fourier-price reductions, yields the analytical lower floors used in Section~\ref{sec:closure} to bound both the screened row-integral remainder and the three residual squares of the non-reference spin terms down to \(-u_* T_R\) each.

\section{Spin-Resolved Spectral Identities}\label{sec:structural}

Alongside the pressure comparison, the formalization establishes a complete suite of exact finite-volume spectral characterizations, momentum-frame constraints, single-particle response identities, and spin-resolved matrix equations. In particular, the bare hopping variance criterion below is directly invoked in Theorem~\ref{thm:finite-spin-gap} to prove that every ground state in the saturation window is an eigenstate of the unconstrained hopping operator \(T_{d,L}\).

\subsection{Bare hopping variance criterion}\label{subsec:bare-spectrum}

For any physical vector \(f \in \cH_{d,L,h}\), orthogonal projection onto \(\cH_{d,L,h}\) gives the general leakage identity \(\norm{(T_{d,L} - H_{d,L,h}) f}^2 = \norm{T_{d,L} f}^2 - \norm{H_{d,L,h} f}^2\). For a normalized ground eigenstate \(f \in \cU_{d,L,h}\) with \(H_{d,L,h} f = E_{\mathrm{gs}} f\), this specializes to \(\norm{T_{d,L} f}^2 - E_{\mathrm{gs}}(d, L, h)^2\), measuring the variance of the unconstrained hopping operator \(T_{d,L}\). On any even torus \(L \ge 4\), the unique maximum of the dispersion \(w(k)\) is attained at the corner momentum \(k_* = (L/2, \dots, L/2)\) where \(w(k_*) = 4d\). Decomposing a bare hopping eigenstate according to the commuting operator \(\sum_k w(k)^2 n_k\) and chaining adjacent energy shells through the unique top level \(w(k_*) = 4d\) yields an exact spectral characterization of global spin saturation.

\begin{theorem}[Bare hopping spectrum and variance criterion]\label{thm:bare-variance}
Let \(d \ge 1\), let \(L \ge 4\) be even, and let \(0 \le h \le L^d\).
\begin{enumerate}
  \item \emph{Bare eigenstates.} If \(f \in \cU_{d,L,h}\) satisfies \(T_{d,L} f = e f\) for some \(e \in \R\), then \(E_F(d, L, h) \le e\), and the reverse inequality \(e \le E_F(d, L, h)\) (hence equality) implies \(\mathbf{S}_h^2 f = \Smax(\Smax + 1) f\).
  \item \emph{Zero-variance equivalence.} Global spin saturation holds for \((d, L, h)\) if and only if every ground state \(f\) of \(H_{d,L,h}(1)\) satisfies \(\norm{T_{d,L} f}^2 \le E_{\mathrm{gs}}(d, L, h)^2\). Moreover, for every \(t > 0\) and every ground state \(f\) of \(H_{d,L,h}(t)\),
  \begin{equation}\label{eq:variance-criterion}
    \norm{T_{d,L} f}^2 - E_{\mathrm{gs}}(d, L, h)^2 = \norm{T_{d,L} f - H_{d,L,h} f}^2,
  \end{equation}
  and \(\mathbf{S}_h^2 f = \Smax(\Smax + 1) f\) holds if and only if \(H_{d,L,h} f = T_{d,L} f\).
\end{enumerate}
\end{theorem}

\subsection{Momentum-frame responses}\label{subsec:frame-responses}

Define the momentum-space electron annihilation operators \(c_{k,\sigma} := \sum_{x \in \Lambda_{d,L}} \overline{\phi_k(x)}\, c_{x,\sigma}\) using the plane waves~\eqref{eq:model-plane-wave}, and set the total electron occupation of mode \(k\) to \(n_k(f) := \norm{c_{k,\uparrow} f}^2 + \norm{c_{k,\downarrow} f}^2\).

\begin{theorem}[Momentum-frame rigidity and unweighted obstruction]\label{thm:frame}
\begin{enumerate}
  \item \emph{Frame rigidity.} Let \(d \ge 2\). There exists \(\delta_0 \in (0, 1)\) depending only on \(d\) such that for every \(L \ge 1\), every \(h\) with \((4^d + 1)\sqrt{L^d} \le h \le \delta_0 L^d\), every subset \(S \subset \Lambda_{d,L}\) of size \(\abs{S} = h\) filling the Fermi sea at some level \(\mu \in \R\), and every physical state \(f \in \cH_{d,L,h}\), if \(n_k(f) = 0\) for all \(k \in S\), then \(\mathbf{S}_h^2 f = \Smax(\Smax + 1) f\).
  \item \emph{Unweighted occupation obstruction.} Let \(d \in \{2, 3\}\). There exist constants \(a_0, C > 0\) depending only on \(d\) such that for every \(L \ge 4\), every \(a \in (0, a_0]\) with \(\lceil 1/a \rceil \le a L\), every lower-spin grand-canonical minimizer \((h, m, a, f)\), and every subset \(S \subset \Lambda_{d,L}\) filling the Fermi sea at level \(a^2\), writing \(\nu := 1 - \abs{S}/L^d\) and \(z := a^{2d} D_{\lceil 1/a \rceil}(f)\),
  \begin{equation}\label{eq:unweighted-obstruction}
    0 < z \le C\Bigl(\nu\bigl(h - \abs{S}\bigr)\norm{f}^2 + (2\nu + 1) \sum_{k \in S} n_k(f)\Bigr).
  \end{equation}
\end{enumerate}
\end{theorem}

Analyzing three neighboring charge sectors relative to a state \(f\) at hole count \(h\) (single-electron removal \(c_{k,\sigma} f\) in the \((h+1)\)-hole sector acted on by \(H_{d,L,h+1}\), two-electron singlet wedge removal \(W_{xy} f := (c_{x,\uparrow} c_{y,\downarrow} - c_{x,\downarrow} c_{y,\uparrow}) f\) in the \((h+2)\)-hole sector, and hole-filling insertion \(R_{x,\sigma} f := c_{x,\sigma}^\dagger Q_x^{\mathrm{vac}} f\) in the \((h-1)\)-hole sector, shifted by one hole in Part~(3) so that \(A_+\) acts on \(h+2\) holes and \(A_-\) on \(h\) holes) yields three exact families of response identities.

\begin{theorem}[Single-removal moments and projected responses]\label{thm:responses}
Let \(d \ge 0\), \(L \ge 4\), \(a \in \R\), and write \(\mathcal{R}_h(g) := H_{d,L,h+1} g + (2d - a^2 - E_{\mathrm{gs}}(d, L, h)) g\).
\begin{enumerate}
  \item \emph{Removal moments.} Suppose \(L\) is even, \(a^2 < 4d\), and \((h, m, a, f)\) is a lower-spin grand-canonical minimizer. Then there exists a momentum shift function \(\sigma : \Lambda_{d,L} \to \R\) with \(\sum_k \sigma(k) = 0\) such that for all \(k \in \Lambda_{d,L}\),
  \begin{align}
    \sum_{\tau \in \{\uparrow,\downarrow\}} \ip{\mathcal{R}_h(c_{k,\tau} f)}{c_{k,\tau} f}_{\R}
      &= (w(k) - a^2)\, n_k(f) + \sigma(k),
    \qquad (a^2 - w(k))\, n_k(f) \le \sigma(k), \label{eq:removal-first}\\
    \sum_{k, \tau} \norm{\mathcal{R}_h(c_{k,\tau} f)}^2
      &= \sum_k (w(k) - a^2)^2 n_k(f), \label{eq:removal-second}\\
    \sum_k (w(k) - a^2)\,\sigma(k) &= -\norm{T_{d,L} f - H_{d,L,h} f}^2 < 0. \label{eq:removal-third}
  \end{align}
  Moreover, for every subset \(S \subset \Lambda_{d,L}\) filling the Fermi sea at level \(a^2\), \(\sum_k \max(a^2 - w(k), 0)\, n_k(f) \le \sum_{k \in S} \sigma(k)\).
  \item \emph{Two-electron pair constraints.} For any lower-spin grand-canonical minimizer \((h, m, a, f)\) (no parity or \(a^2 < 4d\) assumption needed), for all \(x, y, z \in \Lambda_{d,L}\),
  \begin{equation}\label{eq:wedge-exchange}
    \ip{W_{xy} f}{W_{xz} f}_{\R} = 2\,\delta_{yz}\,\rho_{\mathrm{s}}(f; x, y) - 2 \ip{R_y f}{\tau_{yz} R_z (P_{yx}^- f)}_{\R}.
  \end{equation}
  Setting \(p(k) := \sum_{x, y} \re(\phi_k(x)\overline{\phi_k(y)})\,\ip{R_x f}{\tau_{xy} R_y f}_{\R}\), there exists a symmetric matrix \(G(i, j) = G(j, i)\) with zero row sums \(\sum_j G(i, j) = 0\) such that for every real function \(u : \Lambda_{d,L} \to \R\),
  \begin{equation}\label{eq:pair-gram}
    0 \le \sum_{i, j} u(i) u(j) G(i, j) \le 2 \sum_i u(i)^2\bigl(\norm{f}^2 - p(i)\bigr),
  \end{equation}
  and whenever \(u(-k) = u(k)\) for all \(k\),
  \begin{equation}\label{eq:pair-shift}
    \sum_{i, j} (w(i) - a^2) u(j) G(i, j)
    = -\sum_k u(k)\biggl(\sum_\tau \ip{\mathcal{R}_h(c_{k,\tau} f)}{c_{k,\tau} f}_{\R} - (w(k) - a^2) n_k(f)\biggr).
  \end{equation}
  \item \emph{Particle-removal and hole-filling responses.} Suppose \((h + 1, m, a, f)\) is a lower-spin grand-canonical minimizer with \(e = E_{\mathrm{gs}}(d, L, h+1)\). Define \(A_+(g) := H_{d,L,h+2} g + (2d - a^2 - e) g\), \(A_-(g) := H_{d,L,h} g + (a^2 - 2d - e) g\), and the real response kernels
  \[
    P(x, z) := \sum_{\tau} \ip{A_+(c_{x,\tau} f)}{c_{z,\tau} f}_{\R}, \qquad
    Q(x, z) := \sum_{\tau} \ip{A_-(R_{x,\tau} f)}{R_{z,\tau} f}_{\R}.
  \]
  Then both \(P\) and \(Q\) are positive semidefinite, \(\sum_x Q(x, x) = -2 G_L(h+1, a^2)\), and for all \(x, z \in \Lambda_{d,L}\), writing \(w_1(x, y) := \norm{f}^2 - 2\rho_{\mathrm{s}}(f; x, y) + \norm{Q_x^{\mathrm{vac}} Q_y^{\mathrm{vac}} f}^2\),
  \begin{equation}\label{eq:projected-responses}
    P(x, z) - Q(x, z) = \delta_{xz}\Bigl((2d - a^2)\norm{f}^2 - \frac{Q(x, x)}{2}\Bigr)
      - \sum_{v \in \cN_{d,L}} \delta_{x+v, z}\, w_1(x, x+v).
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Polarized slices}\label{subsec:polar-slices}

For arbitrary subsets \(Y, R \subset \Lambda_{d,L}\), define the configuration \(C(Y, R) \subset \Omega_{d,L}\) uniquely by
\begin{equation}\label{eq:paint-cfg}
  A\bigl(C(Y, R)\bigr) := Y \triangle R, \qquad B\bigl(C(Y, R)\bigr) := R.
\end{equation}
On valid configurations with \(D(c) = 0\), the odd-parity site set \(Y = A(c) \triangle B(c) = X_{\mathrm{hole}}(c)\) is disjoint from \(R = B(c)\) and has cardinality \(h\), so \((Y, R) \mapsto C(Y, R)\) restricts to a bijection on valid \(h\)-hole configurations, while physical support automatically annihilates invalid pairs. Accordingly, each physical state \(f \in \cH_{d,L,h}\) decomposes into weight-zero polarized slices \(F_R \in \cH_{d,L,h}\) supported on \(B(c) = \emptyset\) via
\begin{equation}\label{eq:polar-slice-def}
  F_R(c) := \1_{B(c) = \emptyset}\, f\bigl(C(A(c) \triangle B(c), R)\bigr), \qquad R \subset \Lambda_{d,L}.
\end{equation}
For sites \(x, y\), write \(R_{x \leftrightarrow y}\) for the image of \(R\) under the transposition \((x\;y)\), and set \(q_R(x) := c_{x,\uparrow}^\dagger Q_x^{\mathrm{vac}} F_R\).

\begin{theorem}[Polar slicing and projected Pauli bounds]\label{thm:polar-pauli}
Let \(d \ge 0\), \(L \ge 1\), \(h \ge 0\), and \(f \in \cH_{d,L,h}\).
\begin{enumerate}
  \item \emph{Slice energy decomposition.} If \(L \ge 4\), then every \(F_R\) lies in \(\cH_{d,L,h}\) with down-spin weight \(0\), \(\norm{f}^2 = \sum_R \norm{F_R}^2\), and
  \begin{equation}\label{eq:polar-slices}
    \ip{H_{d,L,h} f}{f}_{\R} = \sum_R \biggl(\ip{H_{d,L,h} F_R}{F_R}_{\R}
      - \sum_{v \in \cN_{d,L}} \sum_{\substack{x \in R \\ x+v \notin R}} \ip{q_R(x+v)}{q_{R_{x \leftrightarrow x+v}}(x)}_{\R}\biggr).
  \end{equation}
  \item \emph{Unique low-momentum lift.} For any subsets \(R, S \subset \Lambda_{d,L}\) with \(\abs{R}(\abs{S}/L^d) < 1\), defining the high-momentum hole-filling operator \(U_x := \sum_{k \notin S} \overline{\phi_k(x)} \sum_y \phi_k(y) c_{y,\uparrow}^\dagger\), there exists a unique weight-zero physical state \(g \in \cH_{d,L,h}\) whose projection onto configurations with \(A(c) \cap R = \emptyset\) equals \(F_R\) and which obeys \(U_x g = 0\) for all \(x \in R\); moreover, \(\norm{g - F_R}^2 \le \abs{R}(\abs{S}/L^d)\norm{g}^2\).
  \item \emph{Projected Pauli bound at arbitrary weight.} For any subsets \(R, S \subset \Lambda_{d,L}\) (with no restriction on \(\abs{R}\)), there exist site-indexed fields \(v, r : \Lambda_{d,L} \to \cF_{d,L}\) such that with \(b(x) := \1_{x \notin R} \sum_{k \in S} \phi_k(x) v(k)\), one has \(q_R(x) = b(x) + r(x)\) for all \(x\), \(r(x) = 0\) on \(R\), \(\sum_x \overline{\phi_k(x)} r(x) = 0\) for all \(k \in S\), and for every complex test wave \(p : \Lambda_{d,L} \to \C\), writing \(\mathcal{A}_p(u) := \sum_x \overline{p(x)} u(x)\),
  \begin{equation}\label{eq:projected-pauli}
    \norm{\mathcal{A}_p(b)}^2 + \norm{\mathcal{A}_p(r)}^2
    \le \Bigl(\sum_{x \notin R} \abs{p(x)}^2\Bigr) \norm{F_R}^2.
  \end{equation}
\end{enumerate}
\end{theorem}

Working directly on the full spin-coupled field \(q(x) = R_x f\) without slicing by \(R\) yields a simultaneous two-component orthogonal projection with a quantitative high-frequency kinetic gap and an interpolation bound for fixed low-frequency data.

\begin{theorem}[Two-spin high-frequency gap and row interpolation]\label{thm:two-spin}
Let \(d \ge 2\), \(L \ge 4\), and \(a, B > 0\) satisfy \(B a \le 1 \le B a L\). Let \(S := \{k \in \Lambda_{d,L} : w(k) \le 16d (B a)^2\}\). For any field \(u : \Lambda_{d,L} \to \cF_{d,L}\), set \((J u)(x)(c) := u(x)(J_x c)\),
\[
  \widehat{u}(k) := \sum_{x \in \Lambda_{d,L}} \overline{\phi_k(x)}\, u(x), \qquad
  (P_S u)(x) := \sum_{k \in S} \phi_k(x)\, u(k),
\]
\(D(u) := \sum_x \norm{u(x)}^2\), \(K(u) := \frac{1}{2} \sum_{z \in \cN_{d,L}} \sum_x \norm{u(x) - \tau_{x, x+z} u(x+z)}^2\), the spin-current cross term \(C(u, v) := \sum_{z \in \cN_{d,L}} \sum_x \ip{(\tau_{x, x+z} - I) u(x+z)}{v(x)}_{\R}\), and the low-frequency vanishing condition \(\mathcal{H}_S(u) : \widehat{u}(k) = 0\) for all \(k \in S\) (where \(P_S\) is the Fourier synthesis map on \(S\)).
\begin{enumerate}
  \item \emph{Two-spin orthogonal splitting.} For every field \(q\) satisfying \(q(x)(c) = 0\) whenever \(x \in B(c)\), there exist fields \(g, h, r\) such that with \(b(x)(c) := \1_{x \notin B(c)}\bigl((P_S g)(x)(c) + (P_S h)(x)(J_x c)\bigr)\), one has \(q = b + r\), \(D(q) = D(b) + D(r)\), \(\mathcal{H}_S(r)\) and \(\mathcal{H}_S(J r)\) both hold,
  \begin{equation}\label{eq:two-spin-gap}
    (B a)^2 D(r) \le 8\bigl(11 \cdot 10^d\bigr)^2 K(r), \qquad
    K(q) = K(b) + K(r) - 2\bigl(C(P_S g, r) + C(P_S h, J r)\bigr).
  \end{equation}
  \item \emph{Row interpolation.} Suppose \((h + 1, m, a, f)\) is a lower-spin grand-canonical minimizer with \(a^2 \le 2d\) and \(B \ge 4(11 \cdot 10^d)\). Let \(v\) be any field with \(v(x)(c) = 0\) whenever \(x \in B(c)\) whose low-frequency modes match those of \(q(x) = R_x f\) in the sense that
  \[
    \widehat{v}(k) = \widehat{q}(k) \quad \text{and} \quad \widehat{J v}(k) = \widehat{J q}(k)
    \qquad (\forall k \in S).
  \]
  Writing \(A_-(g) := H_{d,L,h} g + (a^2 - 2d - E_{\mathrm{gs}}(d, L, h+1)) g\) and \(M(v) := \sum_x \ip{A_-(v(x))}{v(x)}_{\R} + (2d - a^2) D(v) - \sum_{z \in \cN_{d,L}} \sum_x \ip{v(x)}{\tau_{x, x+z} v(x+z)}_{\R}\),
  \begin{equation}\label{eq:row-interpolation}
    (B a)^2 \sum_{x \in \Lambda_{d,L}} \norm{R_x f - v(x)}^2 \le 16\bigl(11 \cdot 10^d\bigr)^2 M(v).
  \end{equation}
\end{enumerate}
\end{theorem}

Finally, the polarized slices \(F_R\) of a lower-spin grand-canonical minimizer satisfy exact spin-resolved matrix equations, a multivariate generating-polynomial copying law, and forbidden-site occupancy caps.

\begin{theorem}[Spin-matrix and copying equations]\label{thm:spin-matrix}
Let \(d \ge 0\), \(L \ge 4\), and let \((h + 1, m, a, f)\) be a lower-spin grand-canonical minimizer with polarized slices \(F_R\) from~\eqref{eq:polar-slice-def}. Write \(e := E_{\mathrm{gs}}(d, L, h+1)\) and \(\tilde{q}_x(R) := c_{x,\uparrow}^\dagger F_R\).
\begin{enumerate}
  \item \emph{Spin-matrix equations.} For all subsets \(R, U \subset \Lambda_{d,L}\),
  \begin{align}
    e\, F_R &= -\sum_{t \in \cN_{d,L}} \sum_{x \in \Lambda_{d,L}} c_{x,\uparrow} \tilde{q}_{x+t}(R_{x \leftrightarrow x+t}), \label{eq:spin-matrix-eq}\\
    \sum_{x \in \Lambda_{d,L}} \sum_{t \in \cN_{d,L}} \ip{\tilde{q}_{x+t}(R_{x \leftrightarrow x+t})}{\tilde{q}_x(U)}_{\R} &= -e\,\ip{F_R}{F_U}_{\R}. \label{eq:spin-matrix-trace}
  \end{align}
  \item \emph{Copying equation.} For \(z : \Lambda_{d,L} \to \C\), define \(G(z) := \sum_R (\prod_{x \in R} z_x) F_R\), its partial derivative \(D_x(z) := \sum_{R \ni x} (\prod_{y \in R \setminus \{x\}} z_y) F_R\), and \(C_{xy}(z) := \ip{c_{y,\uparrow}^\dagger G(z)}{c_{x,\uparrow}^\dagger G(z)}_{\R}\). Then \(G(z) \not\equiv 0\), and for every \(z : \Lambda_{d,L} \to \C\),
  \begin{align}
    \sum_x D_x(z) &= 0, \qquad
    \sum_x z_x D_x(z) = m\, G(z), \label{eq:copy-hw}\\
    \sum_{t \in \cN_{d,L}} \sum_x C_{x, x+t}\bigl(z^{x \leftarrow x+t}\bigr) &= -e\,\norm{G(z)}^2, \label{eq:copy-law}\\
    \ip{H_{d,L,h+1} G(z)}{G(z)}_{\R} + (2d - a^2)(h+1)\norm{G(z)}^2 &\ge G_F(d, L, a^2)\norm{G(z)}^2, \label{eq:copy-floor}
  \end{align}
  where \(z^{x \leftarrow x+t}\) replaces only the \(x\)-entry of \(z\) by \(z_{x+t}\).
  \item \emph{Forbidden-site occupancy cap.} Setting \(\hat{q}_R(k) := \sum_x \overline{\phi_k(x)}\, c_{x,\uparrow}^\dagger F_R\), for all \(R \subset \Lambda_{d,L}\) and \(k \in \Lambda_{d,L}\),
  \begin{equation}\label{eq:forbidden-sites}
    \norm{\hat{q}_R(k)}^2 \le \Bigl(1 - \frac{\abs{R}}{L^d}\Bigr)\norm{F_R}^2,
  \end{equation}
  and
  \begin{equation}\label{eq:forbidden-cost}
  \begin{split}
    &\sum_{l \in \Lambda_{d,L}} \max(w(l) - a^2, 0)\norm{\hat{q}_R(l)}^2 - G_F(d, L, a^2)\frac{\abs{R}}{L^d}\norm{F_R}^2 \\
    &\qquad \le K_{h+1}(F_R) - a^2(h+1)\norm{F_R}^2 - G_F(d, L, a^2)\norm{F_R}^2.
  \end{split}
  \end{equation}
\end{enumerate}
\end{theorem}

\section{Continuum Comparison Integrals}\label{sec:continuum}

To obtain a strictly positive spin-flip cost uniformly across all intermediate dimensionless momentum transfers \(0 < r \le 20\) (comparing the lattice transfer \(r(q) := \sqrt{w(q)}/a\) against the continuum transfer \(r = \abs{q}/a\) in units of the Fermi wavevector \(a\)), the lattice momentum sums in the pressure comparison are approximated by a continuum integral over \(\R^d\) capturing two intersecting Fermi shells. This section formulates that continuum integral, states its uniform quadratic lower bound across both dimensions \(d \in \{2, 3\}\) and all denominator regularizations \(\delta > 0\), and details the four-regime analytic and kernel-certified cubature proof.

\subsection{Cylindrical integral reduction}\label{subsec:continuum-setup}

Recall the effective punctured-box stiffness \(\sigma_d\) and loss parameter \(\ell_d = 1 - \sigma_d\) from~\eqref{eq:effective-loss} (Theorem~\ref{thm:punctured-box}), namely \(\ell_2 = 1 - 955522687/2089884957 \approx 0.542787\) and \(\ell_3 = 1 - 10855/17107 = 6252/17107 \approx 0.365464\). Let \(\chi : \R \to [0, 1]\) denote the standard \(C^\infty\) smooth transition function with \(\chi(u) = 0\) for \(u \le 0\) and \(\chi(u) = 1\) for \(u \ge 1\). Define the radial cutoff profile \(p(x)\) and its complement \(t(x) := 1 - p(x)\) by
\begin{equation}\label{eq:continuum-profile}
  p(x) :=
  \begin{cases}
    1, & x \le 1,\\[4pt]
    \Bigl(\dfrac{4 - \sqrt{x}}{3}\Bigr)^4 \cos\!\Bigl(\dfrac{\pi}{2}\,\chi(x - 16)\Bigr), & x > 1,
  \end{cases}
\end{equation}
so that \(p(x) = 1\) on the unit ball \(x \le 1\) and \(p(x) = 0\) identically for all \(x \ge 17\). Define the regularized kinetic weight, hole mass, and exchange correlation functions for \(x, y \ge 0\) and \(Q = r^2 > 0\) by
\begin{align}
  W_d(x) &:= \abs{x - 1} - \ell_d\, t(x)^2 x, \qquad
  A(x, y) := \max(1 - x, 0) + \max(1 - y, 0), \label{eq:cont-WA}\\
  C_d(x, y, Q) &:= \frac{\ell_d}{4}\Bigl(Q - t(x) t(y) Q - \bigl(t(x) - t(y)\bigr)\bigl(t(x) x - t(y) y\bigr)\Bigr). \label{eq:cont-C}
\end{align}
For any regularization parameter \(\delta > 0\), the continuum comparison integrand is
\begin{equation}\label{eq:cont-F}
  F_d(x, y, Q; \delta) := A(x, y) - \frac{\bigl(A(x, y) + C_d(x, y, Q)\bigr)^2}{W_d(x) + W_d(y) + \delta}.
\end{equation}
Notice that \(F_d(x, y, Q; \delta) = 0\) whenever \(x \ge 17\) and \(y \ge 17\) simultaneously, and \(F_d\) is symmetric in \((x, y)\). Letting \(e_1 = (1, 0, \dots, 0) \in \R^d\) and changing to cylindrical coordinates centered at \(-(r/2) e_1\) with axial coordinate \(s \ge 0\) and transverse radius \(z \ge 0\), write
\begin{equation}\label{eq:cont-xy}
  x(r, s, z) := \Bigl(s - \frac{r}{2}\Bigr)^2 + z^2, \qquad
  y(r, s, z) := \Bigl(s + \frac{r}{2}\Bigr)^2 + z^2.
\end{equation}
For every \(0 \le r \le 20\), whenever \(s \ge 16\) or \(z \ge 5\) one has \(x, y \ge 17\) (since \(s - r/2 \ge 6 \implies x \ge 36\), and \(z \ge 5 \implies x, y \ge 25\)), so the full \(\R^d\) integral reduces identically to a bounded rectangular integral:
\begin{equation}\label{eq:cont-cylinder}
\begin{split}
  \mathcal{I}_d(r, \delta)
  &:= \frac{1}{(2\pi)^d} \int_{\R^d} F_d\bigl(\norm{p}^2, \norm{p + r e_1}^2, r^2; \delta\bigr)\, \mathrm{d}p \\
  &= \frac{c_d}{(2\pi)^d} \int_0^{16} \int_0^5 F_d\bigl(x(r, s, z), y(r, s, z), r^2; \delta\bigr)\, z^{d-2}\,\mathrm{d}z\,\mathrm{d}s,
\end{split}
\end{equation}
where \((c_2, c_3) = (4, 4\pi)\). In both dimensions, the geometric prefactor obeys \(c_d / (2\pi)^d \ge 1/32\) (specifically \(1/\pi^2 \approx 0.1013\) for \(d = 2\) and \(1/(2\pi^2) \approx 0.0507\) for \(d = 3\)).

\begin{proposition}[Uniform continuum comparison lower bound]\label{prop:continuum-lower}
Let \(d \in \{2, 3\}\). For every denominator regularization \(\delta > 0\) and every dimensionless momentum transfer \(r \in (0, 20]\),
\begin{equation}\label{eq:continuum-uniform}
  \mathcal{I}_d(r, \delta) \ge \frac{r^2}{10^8}.
\end{equation}
\end{proposition}

\subsection{Four-regime lower bounds}\label{subsec:four-regimes}

Proposition~\ref{prop:continuum-lower} is proved uniformly in \(\delta > 0\) by partitioning \((0, 20]\) into four radial intervals, summarized in Table~\ref{tab:cubature-regimes} and plotted in Figure~\ref{fig:continuum}(a).

\begin{table}[htbp]
\centering\footnotesize
\caption{Four-regime decomposition of the continuum comparison integral \(\mathcal{I}_d(r, \delta)\) over \(r \in (0, 20]\), listing the pre-normalization rectangular integral lower bound, the resulting normalized lower bound via \(c_d/(2\pi)^d \ge 1/32\), and the exact radial slab and rectangular leaf counts in the kernel-certified cubature intervals.}
\label{tab:cubature-regimes}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.0cm}ll>{\raggedright\arraybackslash}X@{}}
\toprule
Radial regime & Method & Rectangular floor & Normalized floor & Certified subdivision (\(d = 2\) / \(d = 3\)) \\
\midrule
\(0 < r \le 1/100\) & Analytic asymptotic & \(r^2 / 4000\) & \(r^2 / 10^6\) & Analytic (no grid) \\
\(1/100 \le r \le 2\) & Singular subtraction + cubature & \(r^2 / 10^5\) & \(r^2 / 10^8\) & 69 slabs, 281,176 leaves / 25 slabs, 15,491 leaves \\
\(2 \le r \le 4\) & Direct mass minus residual + cubature & \(1 / 10^4\) & \(r^2 / 10^8\) & 61 slabs, 151,023 leaves / 23 slabs, 7,965 leaves \\
\(4 \le r \le 20\) & Analytic wide separation & \(1 / 10^3\) & \(r^2 / 10^8\) & Analytic (no grid) \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Small transfer (\(0 < r \le 1/100\)).}
For small \(r\), the two spheres \(x = 1\) and \(y = 1\) overlap closely and an explicit analytic expansion near the shell yields a rectangular integral of at least \(r^2 / 4000\), hence \(\mathcal{I}_d(r, \delta) \ge r^2 / (4000 \cdot 32) \ge r^2 / 10^6 > r^2 / 10^8\).

\paragraph{Intersecting-shell regime (\(1/100 \le r \le 2\)).}
Here the two Fermi spheres intersect along the locus \(s = 0, z = \sqrt{1 - r^2/4}\) (becoming tangent at \(r = 2\)), where \(M := \abs{x - 1} + \abs{y - 1} \ge y - x = 2 r s\) vanishes at the intersection seam. Omitting the measure-zero boundary \(s = 0\) from the half-open integration domain, set \(\alpha_d := \ell_d / 4\) and separate the baseline linear term \(L_0\) and singular inverse-denominator kernel \(I\):
\begin{equation}\label{eq:singular-split}
  L_0 := A - \frac{A^2 + 2\alpha_d Q A}{M}, \qquad
  I := \frac{\1_{s^2 + z^2 \le 4}}{M}, \qquad
  D_d(r, s, z; \delta) := \frac{L_0 - F_d - (\alpha_d Q)^2 I}{Q}.
\end{equation}
Both \(L_0\) and \(I\) are evaluated or bounded analytically:
\begin{itemize}
  \item The rectangular integral of \(L_0\) is at least \(\frac{\pi}{4} Q\bigl[(1/3 - \ell_2/2) + Q(\ell_2/12 - 1/30)\bigr]\) in \(d = 2\) and at least \(11 Q / 300\) in \(d = 3\).
  \item The rectangular integral of \(I\) is at most \(\frac{\pi}{8}\bigl[2 + \log(1 + 12/Q)\bigr]\) in \(d = 2\) and (weighted by \(z\)) at most \(2/r + \frac{1}{2}\sqrt{1 - Q/4}\) in \(d = 3\), uniformly up to the tangency \(r = 2\).
\end{itemize}
For the residual \(D_d\) on \(s > 0\), the three regions of the \((s, z)\) half-plane behave cleanly (Figure~\ref{fig:continuum}(b)): in the double interior \(y \le 1\), \(D_d \le 0\) identically; in the shell-crossing strip \(x \le 1 \le y\) (with \(s > 0\)), setting \(p = (y - 1)/(2rs) \in [0, 1]\) and writing \(t(y) = (y - 1)\,\zeta(y)\) with \(b := \ell_d\, y\, \zeta(y)^2\) (so that \(\ell_d\, y\, t(y)^2 = b(y - 1)^2\)) gives the completed-square upper bound
\begin{equation}\label{eq:cross-bound}
  D_d \le b p^2 \biggl(\frac{((3/2 - 2p) s + \alpha_d r)^2}{1 - b p (y - 1)} - \frac{s^2}{4}\biggr),
\end{equation}
whose denominator \(1 - b p(y - 1)\) is proved uniformly bounded below by \(1/100\); and in the exterior \(1 \le x\), monotonicity of \(W_d\) yields explicit interval bounds (falling back to a denominator-free uniform upper bound whenever rounded lower endpoints vanish). Because the signed upper bound on \(D_d\) is strictly smaller than the analytic lower bound on \(L_0/Q - \alpha_d^2 Q I\) by at least \(10^{-5}\) across every radial slab, the rectangular integral of \(F_d\) is at least \(r^2 / 10^5\), hence \(\mathcal{I}_d(r, \delta) \ge r^2 / (32 \cdot 10^5) \ge r^2 / 10^8\).

\paragraph{Direct intermediate regime (\(2 \le r \le 4\)).}
For \(r \ge 2\), the two Fermi balls are disjoint except at the point of tangency \(r = 2\). The raw mass term \(A\) integrates exactly to \(\pi/4\) in \(d = 2\) and \(4/15\) in \(d = 3\). Excising a thin sliver \(0 \le s \le 10000 / G\) (with integer grid scale \(G\) below) costs at most \(12/10^5\) in \(A - F_d\), while certified cubature bounds the remaining integral of \(A - F_d\) above by \(785/1000\) in \(d = 2\) and \(266/1000\) in \(d = 3\). Since \(\pi/4 - 785/1000 - 12/10^5 > 10^{-4}\) and \(4/15 - 266/1000 - 12/10^5 > 10^{-4}\), the rectangular integral is at least \(10^{-4}\), giving \(\mathcal{I}_d(r, \delta) \ge 1 / (32 \cdot 10^4) > 16 / 10^8 \ge r^2 / 10^8\).

\paragraph{Wide-separation regime (\(4 \le r \le 20\)).}
When \(r \ge 4\), the two shifted spheres are well separated, so the single-sphere mean term dominates the cross-shell coupling analytically: the mean term supplies at least \(9/50\) in \(d = 2\) and \(3/25\) in \(d = 3\), leaving a net rectangular integral of at least \(10^{-3}\) after subtracting the side interaction, hence \(\mathcal{I}_d(r, \delta) \ge 1 / 32000 > 400 / 10^8 \ge r^2 / 10^8\).

\subsection{Kernel-checked integer cubature}\label{subsec:cubature-kernel}

No floating-point arithmetic or external numerical quadrature is trusted in the proof of Proposition~\ref{prop:continuum-lower}. Instead, all interval bounds on \([1/100, 2]\) and \([2, 4]\) are carried out in exact natural-number fixed-point arithmetic with denominator
\begin{equation}\label{eq:grid-scale}
  G := 2^{40} \cdot 10^{12} = 1{,}099{,}511{,}627{,}776{,}000{,}000{,}000{,}000,
\end{equation}
which represents decimal slab endpoints exactly on the integer grid; every binary subdivision of an integer interval \([l, u]\) splits at the integer midpoint \(m = \lfloor (l + u) / 2 \rfloor\) into \([l, m]\) and \([m, u]\), preserving exact gap-free coverage even when \(l + u\) is odd. Every interval product and quotient is rounded outward by integer division to preserve rigorous real inclusion. Square roots are enclosed without convergence heuristics using arithmetic-geometric-mean upper bounds and their reciprocals, and logarithms are bounded by eightfold square-root reduction followed by \(\log u \le u - 1\) (using monotonicity of \(Q(2 + \log(1 + 12/Q))\) to evaluate at the upper endpoint of each radial slab).

Each radial slab is assembled from one or more rectangular blocks combined via horizontal and vertical composition constructors; each block carries a base-4 natural number read least-significant digit first up to an explicit recursion-depth limit to specify its binary subdivision tree (digit \(0\) evaluates a leaf; digit \(1\) bisects \(s\); digits \(2, 3\) bisect \(z\); exhausting the depth evaluates the remaining rectangle as a leaf). In the residual cubature on \([1/100, 2]\), across every rectangle whose interior crosses the spheres \(x = 1\) or \(y = 1\), the certificate takes the maximum over all applicable regional upper bounds, whereas the direct cubature on \([2, 4]\) evaluates direct box and denominator-floor bounds for \(A - F_d\). The final signed comparison for every block and every radial slab (1,521 block checks and 178 slab checks, totaling 1,699 cubature kernel checks) is verified directly inside the Lean kernel by pure kernel reduction, and adjacent radial slabs are chained end-to-end with verified endpoint overlap, yielding a completely self-contained proof of Proposition~\ref{prop:continuum-lower} independent of how the subdivision trees were generated.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.92cm,y=0.95cm,>=Stealth,line cap=round,line join=round]
% =========================================================================
% PANEL (a): Exact four-regime continuum integral lower bounds vs log10(r)
% Frame: x in [1.10, 7.80] (log10(r) in [-2.6, 1.45], scale 1.6543 cm/dec)
%        y in [0.95, 5.75] (log10(bound) in [-13.5, -3.5], scale 0.48 cm/dec)
% Mapping:
%   x(logr) = 1.10 + 1.6543 * (logr + 2.6)
%   y(logy) = 0.95 + 0.48 * (logy + 13.5)
% Key x positions:
%   r = 0.01  (logr = -2.0000): x = 2.0926
%   r = 2     (logr =  0.3010): x = 5.8992
%   r = 4     (logr =  0.6021): x = 6.39717
%   r = 20    (logr =  1.3010): x = 7.5535
% =========================================================================
\begin{scope}
  \clip (1.10,0.95) rectangle (7.80,5.75);

  % Pale shading for the two kernel-certified cubature bands [0.01, 2] and [2, 4]
  \fill[hubbluefill] (2.0926,0.95) rectangle (5.8992,5.75);
  \fill[hubpurplefill] (5.8992,0.95) rectangle (6.39717,5.75);

  % Vertical regime separators
  \draw[midgray!70,densely dotted,line width=0.55pt] (2.0926,0.95) -- (2.0926,5.75);
  \draw[midgray!70,densely dotted,line width=0.55pt] (5.8992,0.95) -- (5.8992,5.75);
  \draw[midgray!70,densely dotted,line width=0.55pt] (6.39717,0.95) -- (6.39717,5.75);
  \draw[huborange,densely dashed,line width=0.9pt] (7.5535,0.95) -- (7.5535,5.75);

  % Regime-specific normalized lower bounds
  \draw[huborange,line width=1.15pt] (1.10,2.0540) -- (2.0926,2.6300);
  \draw[hubpurple,densely dashed,line width=1.15pt] (2.0926,2.3875) -- (5.8992,4.5965);
  \draw[hubpurple,densely dashed,line width=1.25pt] (5.8992,4.7875) -- (6.39717,4.7875);
  \draw[huborange,line width=1.25pt] (6.39717,5.2675) -- (7.5535,5.2675);

  % Endpoint markers
  \fill[huborange] (2.0926,2.6300) circle (1.5pt);
  \fill[hubpurple] (2.0926,2.3875) circle (1.5pt);
  \fill[hubpurple] (5.8992,4.5965) circle (1.5pt);
  \fill[hubpurple] (5.8992,4.7875) circle (1.5pt);
  \fill[hubpurple] (6.39717,4.7875) circle (1.5pt);
  \fill[huborange] (6.39717,5.2675) circle (1.5pt);
  \fill[huborange] (7.5535,5.2675) circle (1.5pt);

  % Uniform floor r^2 / 10^8 across (0, 20] (solid deep blue)
  \draw[hubblue,line width=1.45pt] (1.10,1.0940) -- (7.5535,4.8390);
  \fill[hubblue] (7.5535,4.8390) circle (1.85pt);

  % Panel label (a)
  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (1.22,5.64) {(a)};

  % Frameless inline legend in upper-left open white space
  \draw[hubblue,line width=1.45pt] (1.28,5.12) -- (1.70,5.12);
  \node[anchor=west,font=\fontsize{5.9pt}{6.8pt}\selectfont] at (1.76,5.12) {Uniform floor \(r^2 / 10^8\)};

  \draw[hubpurple,densely dashed,line width=1.15pt] (1.28,4.76) -- (1.70,4.76);
  \node[anchor=west,font=\fontsize{5.9pt}{6.8pt}\selectfont] at (1.76,4.76) {Kernel cubature floor};

  \draw[huborange,line width=1.2pt] (1.28,4.40) -- (1.70,4.40);
  \node[anchor=west,font=\fontsize{5.9pt}{6.8pt}\selectfont] at (1.76,4.40) {Analytic regime floor};

  % Clean regime labels well clear of curves
  \node[anchor=center,font=\fontsize{5.7pt}{6.6pt}\selectfont,text=hubblue,align=center]
    at (3.98,1.50) {Singular split + cubature\\[-1pt]\(r \in [10^{-2}, 2]\)};
  \node[anchor=center,font=\fontsize{5.5pt}{6.3pt}\selectfont,text=hubpurple,rotate=90]
    at (6.15,2.55) {Direct \([2, 4]\)};
  \node[anchor=center,font=\fontsize{5.5pt}{6.3pt}\selectfont,text=huborange,rotate=90]
    at (6.98,2.55) {Wide \([4, 20]\)};
  \node[anchor=north,font=\fontsize{5.5pt}{6.3pt}\selectfont,text=huborange]
    at (6.98,5.66) {\(1/32000\)};
\end{scope}

% 4-sided 0.7pt black frame + inward ticks for Panel (a)
\draw[black,line width=0.7pt] (1.10,0.95) rectangle (7.80,5.75);
\foreach \lx/\lbl in {-2/10^{-2}, -1/10^{-1}, 0/10^0, 1/10^1} {
  \pgfmathsetmacro{\xx}{1.10+1.6543*(\lx+2.6)}
  \draw[black,line width=0.55pt] (\xx,0.95) -- (\xx,1.07);
  \draw[black,line width=0.55pt] (\xx,5.75) -- (\xx,5.63);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\lbl\)};
}
\foreach \lx in {-2.301, -1.5, -0.5, 0.301, 0.602, 1.301} {
  \pgfmathsetmacro{\xx}{1.10+1.6543*(\lx+2.6)}
  \draw[black,line width=0.4pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.4pt] (\xx,5.75) -- (\xx,5.68);
}
\node[font=\footnotesize] at (4.45,0.28) {Dimensionless continuum transfer \(r\)};

\foreach \ly/\lbl in {-12/10^{-12}, -10/10^{-10}, -8/10^{-8}, -6/10^{-6}, -4/10^{-4}} {
  \pgfmathsetmacro{\yy}{0.95+0.48*(\ly+13.5)}
  \draw[black,line width=0.55pt] (1.10,\yy) -- (1.22,\yy);
  \draw[black,line width=0.55pt] (7.80,\yy) -- (7.68,\yy);
  \node[left=2pt,font=\scriptsize] at (1.10,\yy) {\(\lbl\)};
}
\foreach \ly in {-13, -11, -9, -7, -5} {
  \pgfmathsetmacro{\yy}{0.95+0.48*(\ly+13.5)}
  \draw[black,line width=0.4pt] (1.10,\yy) -- (1.17,\yy);
  \draw[black,line width=0.4pt] (7.80,\yy) -- (7.73,\yy);
}
\node[rotate=90,font=\footnotesize] at (-0.02,3.35) {Certified lower bound on \(\mathcal{I}_d(r, \delta)\)};

% =========================================================================
% PANEL (b): Frameless geometric diagram of intersecting Fermi shells
% in cylindrical half-plane (s >= 0, z >= 0) at r = 1.0
% Origin at (10.10, 0.95), scale 2.15 cm per unit in (s, z)
% Shell x = 1: centered at (s = +0.5, z = 0), R = 1 -> (1.075, 0), R = 2.15
% Shell y = 1: centered at (s = -0.5, z = 0), R = 1 -> (-1.075, 0), R = 2.15
% Intersection on s = 0: z = sqrt(1 - 0.25) = 0.866 -> (0, 1.862)
% =========================================================================
\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.70,5.70) {(b)};

\begin{scope}[shift={(10.10,0.95)}]
  % Clip to first quadrant s in [0, 5.40], z in [0, 4.45]
  \begin{scope}
    \clip (0,0) rectangle (5.40,4.45);

    % Crossing strip x <= 1 <= y: pale purple fill inside circle x=1, outside y=1
    \fill[hubpurplefill] (1.075,0) circle (2.15);

    % Double interior y <= 1 (D <= 0): pale blue fill inside circle y=1
    \fill[hubbluefill] (-1.075,0) circle (2.15);

    % Adaptive dyadic subdivision grid sample near the seam x = 1 and singular point (0, 1.862)
    \draw[midgray!50,line width=0.35pt] (0,0) rectangle (5.20,4.20);
    \draw[midgray!50,line width=0.35pt] (2.60,0) -- (2.60,4.20);
    \draw[midgray!50,line width=0.35pt] (0,2.10) -- (5.20,2.10);
    \draw[midgray!60,line width=0.35pt] (0,1.05) -- (2.60,1.05);
    \draw[midgray!60,line width=0.35pt] (1.30,0) -- (1.30,2.10);
    \draw[midgray!60,line width=0.35pt] (0,1.575) -- (1.30,1.575);
    \draw[midgray!60,line width=0.35pt] (0.65,1.05) -- (0.65,2.10);
    \draw[midgray!60,line width=0.35pt] (0.325,1.575) -- (0.325,2.10);
    \draw[midgray!60,line width=0.35pt] (0,1.8375) -- (0.65,1.8375);
    \draw[midgray!60,line width=0.35pt] (2.60,1.05) -- (3.90,1.05);
    \draw[midgray!60,line width=0.35pt] (3.90,0) -- (3.90,2.10);

    % Shell curves: x = 1 (solid purple) and y = 1 (dashed blue)
    \draw[hubpurple,line width=1.25pt] (1.075,0) circle (2.15);
    \draw[hubblue,densely dashed,line width=1.15pt] (-1.075,0) circle (2.15);

    % Intersection singularity point at (s=0, z=sqrt(1-r^2/4)) = (0, 1.862)
    \fill[huborange] (0,1.862) circle (2.2pt);
  \end{scope}

  % Open L-shaped axes (frameless)
  \draw[black,line width=0.7pt,->] (0,0) -- (5.55,0) node[right,font=\scriptsize] {\(s\)};
  \draw[black,line width=0.7pt,->] (0,0) -- (0,4.55) node[above,font=\scriptsize] {\(z\)};

  % Axis ticks (well separated from Panel (a) right border at x=7.80 -> local -2.30)
  \draw[black,line width=0.5pt] (1.075,0) -- (1.075,0.10);
  \node[below=2pt,font=\fontsize{6.0pt}{6.8pt}\selectfont] at (1.075,0) {\(r/2\)};
  \draw[black,line width=0.5pt] (3.225,0) -- (3.225,0.10);
  \node[below=2pt,font=\fontsize{6.0pt}{6.8pt}\selectfont] at (3.225,0) {\(1{+}r/2\)};
  \draw[black,line width=0.5pt] (0,1.862) -- (0.10,1.862);
  \node[left=2pt,font=\fontsize{5.8pt}{6.5pt}\selectfont,text=huborange] at (0,1.862) {\(\sqrt{1{-}r^2/4}\)};

  % Concise region labels with zero line collisions
  \node[anchor=center,font=\fontsize{5.8pt}{6.6pt}\selectfont,text=hubblue,align=center]
    at (0.48,0.48) {\(y \le 1\)\\[-1pt]\(D_d \le 0\)};
  \node[anchor=center,font=\fontsize{5.9pt}{6.7pt}\selectfont,text=hubpurple,align=center]
    at (2.02,0.68) {\(x \le 1 \le y\)\\[-1pt]crossing};
  \node[anchor=center,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray,align=center]
    at (3.92,3.22) {\(1 \le x\)\\[-1pt]exterior (dyadic cells)};

  % Direct curve pointers in open space
  \node[anchor=west,font=\fontsize{5.9pt}{6.6pt}\selectfont,text=huborange]
    at (0.85,2.78) {Seam \(x = y = 1\)};
  \draw[huborange,->,line width=0.55pt] (0.82,2.70) -- (0.08,1.94);

  \node[anchor=west,font=\fontsize{5.9pt}{6.6pt}\selectfont,text=hubpurple]
    at (3.42,1.65) {\(x = 1\)};
  \draw[hubpurple,->,line width=0.5pt] (3.38,1.62) -- (2.94,1.10);

  \node[anchor=west,font=\fontsize{5.9pt}{6.6pt}\selectfont,text=hubblue]
    at (1.36,1.55) {\(y = 1\)};
  \draw[hubblue,->,line width=0.5pt] (1.32,1.52) -- (0.64,1.35);
\end{scope}
\end{tikzpicture}
\caption{Continuum comparison integral lower bound (Proposition~\ref{prop:continuum-lower}) and cylindrical shell geometry. (a)~Log-log plot of the certified normalized lower bounds on \(\mathcal{I}_d(r, \delta)\) displayed over \(r \in [10^{-2.6}, 20]\): analytic regimes on \((0, 10^{-2}]\) (continuing as \(r^2 / 10^6\) down to \(r \downarrow 0\)) and \([4, 20]\) (solid orange, white background), kernel-certified cubature bands on \([10^{-2}, 2]\) (pale blue, dashed purple floor \(r^2 / (32 \cdot 10^5)\)) and \([2, 4]\) (pale purple, dashed purple floor \(1 / (32 \cdot 10^4)\)), all lying uniformly above the quadratic floor \(r^2 / 10^8\) (solid deep blue). Beyond \(r = 20\) (vertical dashed orange line), a direct lattice bound in \(r(q) = \sqrt{w(q)}/a\) takes over. (b)~Cylindrical \((s, z)\) half-plane for \(0 < r < 2\) (drawn at \(r = 1.0\)), showing the two shifted Fermi spheres \(x = (s - r/2)^2 + z^2 = 1\) (solid purple) and \(y = (s + r/2)^2 + z^2 = 1\) (dashed blue) meeting at the singular seam \((0, \sqrt{1 - r^2/4})\) (orange dot), together with the double interior \(y \le 1\) (\(D_d \le 0\), pale blue), the crossing strip \(x \le 1 \le y\) (pale purple), and illustrative dyadic rectangular subdivisions in the exterior.}
\label{fig:continuum}
\end{figure}

\section{Proof of the Main Theorems}\label{sec:closure}

This section assembles the grand-canonical pressure contradiction that excludes every lower-spin grand-canonical minimizer uniformly for \(0 < a \le a_0\) and \(a^2 L \ge 2\), and then deduces Theorems~\ref{thm:grand-minimum}, \ref{thm:saturation}, and~\ref{thm:finite-spin-gap}.

\subsection{Grand-canonical pressure contradiction}\label{subsec:pressure-order}

Fix a dimension \(d \in \{2, 3\}\). For any finite box \(\Lambda_{d,L}\), positive scale \(a > 0\), integer \(R \ge 1\), and state \(f \in \cF_{d,L}\), define the two normalized singlet scales
\begin{equation}\label{eq:pressure-scales}
  B_R := \frac{a^d D_R(f)}{R^{d+2}}, \qquad
  T_R := a^{2d} D_R(f), \qquad
  a^2 T_R = (a R)^{d+2} B_R.
\end{equation}
Whenever \(1 \le a R \le 2\) and \(D_R(f) > 0\), both scales are strictly positive and mutually comparable:
\begin{equation}\label{eq:pressure-compare-scales}
  0 < B_R \le a^2 T_R \le 2^{d+2} B_R.
\end{equation}

Let \(\Pi = \Pi(a, \mu_{\mathrm{f}}, F, G; f)\) denote the renormalized grand-canonical pressure functional evaluated with a localized smoothing kernel \(\mu_{\mathrm{f}}\) (determined by an inner radius \(r\) and cutoff \(b \ge 8\)) and smooth radial test profiles \((F, G)\) (parameterized by shell-transition widths \(\varepsilon, \eta > 0\)). Crucially, the uniform exclusion of lower-spin grand-canonical minimizers fixes the positive lower-bound constant \(c > 0\) \emph{before} choosing the upper-bound parameters \((S, b)\), and constructs the full selected comparison data directly on an arbitrary fixed minimizer rather than invoking an existential obstruction:
\begin{enumerate}
  \item \emph{Structural constants.} Dimension \(d \in \{2, 3\}\) alone fixes positive constants \((D, M, C')\) governing the regional doubling, contact, missing-mode, and quadratic growth bounds.
  \item \emph{Uniform lower-bound margin.} Given \((D, M, C')\), the lower-bound construction fixes transition widths \(\varepsilon, \eta > 0\), a radius ratio \(Z \ge 12000\), and a strictly positive constant \(c > 0\) such that for every \(S \ge 1\) and \(b \ge 8\), there exists \(\delta(S, b) > 0\) guaranteeing
  \begin{equation}\label{eq:pressure-lower}
    c\, T_R \le \Pi
  \end{equation}
  whenever \(a \le \delta(S, b)\) and a minimizer \((h' + 1, m, a, f)\) carries full selected comparison data (an auxiliary kernel \(\kappa\), regional structural estimates with constants \((D, M, C')\), a missing-mode bound, and an inner radius \(r\) satisfying \(16 \le r\), \(16r \le L\), \(Z r \le R \le S r\), \(r \le R\), \(a b \le 8\), \(384(8 \cdot 3^d) \le L\), and \(R = \lceil 1/a \rceil\) with \(1 \le a R \le 2\)).
  \item \emph{Upper-bound selection.} With \(\varepsilon, \eta, Z\) and tolerance \(\tau = c/2 > 0\) now fixed, an upper-bound scale-selection theorem produces fixed parameters \(S \ge 1\), \(b \ge 8\), and \(u > 0\) such that for every lower-spin grand-canonical minimizer \((h' + 1, m, a, f)\) with \(384(8 \cdot 3^d) \le L\), \(0 < a \le u\), \(\lceil 1/a \rceil \le a L\), \(a^2 L \ge 2\), \(1 \le a R \le 2\), and \(2 R \le L\), there exist an auxiliary kernel \(\kappa\) and an inner radius \(r\) satisfying \(16 \le r\), \(16r \le L\), \(Z r \le R \le S r\), and \(r \le R\), together with the regional structural estimates with constants \((D, M, C')\), the missing-mode bound, and the pressure upper bound
  \begin{equation}\label{eq:pressure-upper}
    a^2 \Pi \le \frac{c}{2}\, B_R.
  \end{equation}
  \item \emph{Common threshold and direct contradiction.} Set
  \[
    a_1 := \min\bigl(\delta(S, b),\, u,\, a_{\mathrm{safe}}(d),\, 8/b,\, (384 \cdot 8 \cdot 3^d)^{-1}\bigr) > 0,
  \]
  where \(a_{\mathrm{safe}}(d) \le 1/8\) is the dimension-dependent safe scale for short-range singlet doubling. Now suppose an arbitrary even \(L \ge 1\), \(a \in (0, a_1]\) with \(a^2 L \ge 2\), and an arbitrary lower-spin grand-canonical minimizer \((h, m, a, f)\) are given. Setting \(R := \lceil 1/a \rceil\), the bounds \(a \le a_{\mathrm{safe}}(d) \le 1/8\) and \(a^2 L \ge 2\) immediately force \(1 \le a R \le 2\), \(R \le a L\), \(2 R \le L\), and \(384(8 \cdot 3^d) \le R \le L\) (hence \(L \ge 4\)). Moreover, \(h\) must be strictly positive (if \(h = 0\), then \(K_0(f) \ge 0\) contradicts the strict negativity of the grand-canonical minimum at \(a > 0\)), so \(h = h' + 1\). Applying Step~3 yields \((\kappa, r)\) satisfying~\eqref{eq:pressure-upper}; combining these outputs with the even parity of \(L\), \(a \le a_{\mathrm{safe}}(d)\), \(a b \le 8\), \(R = \lceil 1/a \rceil\), and \(384(8 \cdot 3^d) \le L\) assembles the full selected comparison data required by Step~2. On those very same selected data, iterating the short-range singlet doubling inequality from \(R\) up to \(2^L R \ge L\) against the strictly positive full-torus singlet mass (forced by \(m > 0\) and \(S^+ f = 0\)) yields \(D_R(f) > 0\) directly, hence \(B_R > 0\). Applying Step~2 to those same data gives~\eqref{eq:pressure-lower}, and combining~\eqref{eq:pressure-compare-scales}, \eqref{eq:pressure-lower}, and~\eqref{eq:pressure-upper} produces
  \begin{equation}\label{eq:pressure-contradiction}
    c\, B_R \le c\, a^2 T_R \le a^2 \Pi \le \frac{c}{2}\, B_R,
  \end{equation}
  contradicting \(c B_R > 0\).
\end{enumerate}

This excludes every lower-spin grand-canonical minimizer uniformly across all charges \(h\), down-spin weights \(m > 0\), and even tori \(\Lambda_{d,L}\) with \(0 < a \le a_1\) and \(a^2 L \ge 2\).

\subsection{Five-term pressure accounting}\label{subsec:five-terms}

To prove~\eqref{eq:pressure-lower}, we split the pressure functional \(\Pi\) into a margin term (collecting the Fermi-shell boundary correction, the spin-flip energy saving, and the subtracted linear term) plus a screened row-integral remainder weighted by the square of a smooth momentum screen \(w_{\mathrm{scr}}\). Define the dimension-dependent reward unit
\begin{equation}\label{eq:reward-unit}
  u_* := \frac{c_0\,\gamma_d^2}{2}, \qquad \gamma_d := \frac{1}{2 \cdot 524288 \cdot 16^d},
\end{equation}
where \(c_0 > 0\) is fixed prior to choosing the shell widths. For any real momentum-space profile \(v : \Lambda_{d,L} \to \R\), define its momentum-space autocorrelation deficit
\begin{equation}\label{eq:autocorr-deficit}
  \mathcal{A}_v(q) := \sum_{i \in \Lambda_{d,L}} v(i)^2 - \sum_{i \in \Lambda_{d,L}} v(i) v(i + q)
  = \frac{1}{2} \sum_{i \in \Lambda_{d,L}} \bigl(v(i) - v(i + q)\bigr)^2,
\end{equation}
and form the nonnegative linear combination \(\mathrm{Ref}(q) := c_0\,\mathcal{A}_{\mathrm{core}}(q) + e\,\mathcal{A}_g(q)\) (\(e \ge 0\)), where the first profile is fixed at the Fermi core scale and the second wide profile \(g\) matches the far constant. The final lower-bound constant in~\eqref{eq:pressure-lower} is \(c = u_*\), obtained by summing five separate lower bounds measured in units of \(u_* T_R\) (Table~\ref{tab:pressure-budget}):
\begin{enumerate}
  \item \emph{Reference spin gain (\(+6 u_* T_R\)).} Pairing \(\mathrm{Ref}(q)\) with the spin structure factor yields a nonnegative contribution from \(e\,\mathcal{A}_g\) and at least \(6 u_* T_R\) from the core term \(c_0\,\mathcal{A}_{\mathrm{core}}\).
  \item \emph{Remaining spin term (\(-1 u_* T_R\)).} The difference between the full spin saving, the shell-cost budget, and \(\mathrm{Ref}\) is expressed as a sum of three nonnegative momentum-space squares weighted by the signed spin structure factor; converting the Fourier-side prices through the moving-exchange estimate underlying Theorem~\ref{thm:moving-exchange} and dedicated noise bounds controls this sum below by \(-u_* T_R\).
  \item \emph{Shell-crossing boundary correction (\(-1 u_* T_R\)).} The discrepancy between the shell weight and \(w_{\mathrm{scr}}^2\) is supported on the thin transition shell across the Fermi surface and bounded below by \(-u_* T_R\) via the multiscale dyadic relay of Section~\ref{subsec:boundary-relay}.
  \item \emph{Shell-cost spin minus linear term (\(-2 u_* T_R\)).} Comparing the subtracted linear pressure term against the shell-cost spin budget pays at most \(u_* T_R\) inside the momentum window and at most \(u_* T_R\) outside the window, contributing at least \(-2 u_* T_R\).
  \item \emph{Screened row-integral remainder (\(-1 u_* T_R\)).} After the preceding four terms leave a net margin of at least \((6 - 1 - 1 - 2) u_* T_R = 2 u_* T_R\), applying the moving-exchange lower bound once more bounds the screened row integral below by \(-u_* T_R\), leaving a strictly positive total \(\Pi \ge u_* T_R\).
\end{enumerate}

\begin{table}[htbp]
\centering\footnotesize
\caption{Lower-bound accounting for the renormalized grand-canonical pressure \(\Pi\) in units of \(u_* T_R\) (with \(u_* = c_0 \gamma_d^2 / 2 > 0\)), yielding the net margin \(\Pi \ge u_* T_R\) that contradicts \(a^2 \Pi \le (u_*/2) B_R\).}
\label{tab:pressure-budget}
\begin{tabularx}{\linewidth}{@{}l>{\raggedleft\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Pressure component & Bound (\(u_* T_R\)) & Analytical mechanism \\
\midrule
Reference spin term & \(+6\) & Nonnegative combination \(c_0\mathcal{A}_{\mathrm{core}} + e\mathcal{A}_g\) (\(e \ge 0\)) \\
Remaining spin term & \(-1\) & Three squares weighted by signed spin structure factor + moving-exchange floor \\
Shell-crossing boundary term & \(-1\) & Multiscale dyadic relay + local down-spin sector projection \\
Shell-cost spin minus linear term & \(-2\) & Inside-window payment (\(-1\)) + outside-window remainder (\(-1\)) \\
Screened row-integral remainder & \(-1\) & Moving-exchange lower bound on decayed kernels (Thm.~\ref{thm:moving-exchange}) \\
\midrule
\textbf{Total pressure \(\Pi\)} & \(\mathbf{+1}\) & Contradicts \(a^2 \Pi \le \frac{1}{2} u_* B_R\) via \(B_R \le a^2 T_R\) \\
\bottomrule
\end{tabularx}
\end{table}

To ensure the positive spin gain holds uniformly over all nonzero momentum transfers \(q \in \Lambda_{d,L}\), the Brillouin zone is partitioned into three dimensionless regimes in the lattice transfer \(r(q) := \sqrt{w(q)}/a\):
\begin{itemize}
  \item \emph{Low momentum transfer (\(r(q) \le s\)).} Below a small dimension-dependent threshold \(s > 0\), an explicit overlap joins the transverse-correction region near \(q = 0\) with the region where the test profile alone yields positive gain proportional to \((a L)^d \min(w(q)/a^2, 1)\).
  \item \emph{Intermediate momentum transfer (\(s \le r(q) \le 20\)).} Excising the thin intersection of the two lattice Fermi shells, approximating the finite lattice sum by the continuum integral \(\mathcal{I}_d(r, \delta)\), and invoking Proposition~\ref{prop:continuum-lower} guarantees a uniform gain of at least \(c (a L)^d\).
  \item \emph{High momentum transfer (\(r(q) \ge 20\)).} For large transfers well above the Fermi diameter, a direct lattice estimate supplies at least \(10^{-8} (a L)^d\) without passing to the continuum integral.
\end{itemize}
Across all three regimes simultaneously, the shell-cost budget stays uniformly small relative to the spin gain, so choosing the transverse amplitude near \(q = 0\) and matching the wide autocorrelation coefficient \(e \ge 0\) at large transfers satisfies all requirements of the five-term accounting simultaneously.

\subsection{Multiscale boundary relay}\label{subsec:boundary-relay}

Controlling the shell-crossing boundary term down to \(-\tau T_R\) (for \(\tau = u_*\)) requires bridging all length scales from the microscopic inter-hole spacing \(R\) up to the torus side \(L\). Define the dyadic growth factors \(d_j := 2^j\), scale multipliers \(X_j := d_j^{16} = 2^{16 j}\), and level sizes \(s_j := R \cdot 2^{65535 j}\), and run the relay only over active levels \(j \ge k_0\) satisfying the terminal-level condition \(R \cdot 2^{65536 j} \le L\). We first choose a sufficiently large initial level \(k_0 \ge 8\) satisfying \(6 A / 2^{k_0} \le \tau\) together with the local height threshold \(H \le 2^{k_0}\) (fixing the smooth screen cutoff width \(\beta = 1 / (4 \cdot 2^{65535 k_0})\)), and then shrink the scale threshold \(a_1\) so that the initial level \(j = k_0\) fits inside the box \(L\). Chaining adjacent dyadic panels \(F_j\) and \(F_{j+1}\) across active levels \(j \ge k_0\), at each step \(j\) the far remainder and the local tile expense satisfy one-sided lower bounds \(\ge -A T_R / 2^j\), while the near remainder satisfies the one-sided upper bound \(\le A T_R / 2^j\). Backwards induction along the finite active range collapses the telescoping sum into a net lower bound of at least \(-6 A T_R / 2^{k_0} \ge -\tau T_R\).

The relay splits into two regimes determined by the product \(a X_j^{4 \times 10^6}\):
\begin{itemize}
  \item \emph{Small-scale steps (\(a X_j^{4 \times 10^6} \le 1\)).} Here the actual ground state \(f\) itself serves as the panel \(F_j\), and direct real-space localization bounds close the step at level \(j\).
  \item \emph{Large-scale steps (\(a X_j^{4 \times 10^6} > 1\)).} Beyond the crossover scale (including both the first switch from the actual state \(f\) and the terminal box-scale tile when \(R \cdot 2^{65536(j+1)} > L\)), the panel \(F_{j+1}\) is formed by spatial averaging over a multiscale tiling of the torus. A relay reduction reduces the entire large-scale step to bounding the local tile expense of the new panel.
\end{itemize}
To control this local tile expense uniformly across all active levels \(j \ge k_0 \ge 8\), each tile \(U = B_r(z)\) is projected onto its locally excited component (orthogonal to local spin-saturated configurations), and then decomposed into local highest-weight peaks of strictly positive local down-spin weight \(j_{\mathrm{loc}} > 0\) obeying a clean local vacancy cap. The screening loss of the projection and an explicit bad-screen penalty for non-clean local configurations are charged directly to the excited component of \(f\), while clean peaks with positive local down-spin weight obey a uniform local energy-cost inequality with difference order \(4 \times 10^9 \ge 8 \times 10^8\). Summing the local bill, duty, and bad-screen penalty over all tile centers \(z \in \Lambda_{d,L}\) yields the volume-scaled bound
\begin{equation}\label{eq:tile-sum-bound}
  \sum_{z \in \Lambda_{d,L}} \mathrm{cost}_z
  \le \abs{B_{k_j}(0)}\,\frac{D M B_R}{2^j},
  \qquad k_j := 2^{j - 4}\, s_j = R \cdot 2^{65536 j - 4},
\end{equation}
whose volume factor \(\abs{B_{k_j}(0)}\) cancels upon spatial averaging over tile translates; converting the resulting \(O(B_R / 2^j)\) bound into the \(T_R\) expense bound via \(B_R \le a^2 T_R\) closes the boundary estimate for both \(d \in \{2, 3\}\).

\subsection{Deduction of the main theorems}\label{subsec:deductions}

With uniform exclusion of lower-spin grand-canonical minimizers established, all three main theorems follow in short order.

\begin{proof}[Proof of Theorem~\ref{thm:grand-minimum}]
Let \(a_1 > 0\) be the uniform exclusion threshold from Section~\ref{subsec:pressure-order}, and set \(a_0 := \min(a_1, 1/2) > 0\). Fix an even \(L \ge 1\) and \(a \in (0, a_0]\) with \(a^2 L \ge 2\), and write \(\mu = a^2\). Since \(2 \le a^2 L \le L/4\), we automatically have \(L \ge 8 \ge 4\).

Part~(1) is immediate from \(a \le a_1\). Now suppose \(h \in \{0, \dots, L^d\}\) minimizes \(j \mapsto G_L(j, \mu)\) over \(\{0, \dots, L^d\}\) (such a minimizer \(h_1\) exists by finiteness). If \((d, L, h)\) failed to be globally spin-saturated, the whole-eigenspace highest-weight reduction of Section~\ref{subsec:attainment} would supply a normalized highest-weight ground eigenstate \(g \in \cU_{d,L,h}\) with weight \(m > 0\), violating Part~(1). Thus every minimizing charge \(h\) is globally spin-saturated, proving Part~(4).

Choose a minimizing charge \(h_1 \in \{0, \dots, L^d\}\), which is globally spin-saturated by Part~(4). Taking a ground state in \(\cS_{d,L,h_1}(\Smax)\) gives \(E_{\mathrm{gs}}(d, L, h_1) = E_F(d, L, h_1)\), and applying the free-fermion lower bound in the polarized sector yields \(G_L(h_1, \mu) \ge G_F(d, L, \mu)\). Since \(h_1\) minimizes \(G_L(\cdot, \mu)\), every \(0 \le h \le L^d\) satisfies \(G_L(h, \mu) \ge G_F(d, L, \mu)\). Conversely, taking \(S_0 := \{k \in \Lambda_{d,L} : w(k) \le \mu\}\), Proposition~\ref{prop:polarized-energy}(2) gives \(G_L(\abs{S_0}, \mu) \le G_F(d, L, \mu)\), so the minimum grand potential equals \(G_F(d, L, \mu)\), proving Part~(2) and the equivalence \((a) \iff (b)\) in Part~(3).

For \((a) \iff (c)\), if \(S \subset \Lambda_{d,L}\) of size \(h\) fills the Fermi sea at \(\mu\), Proposition~\ref{prop:polarized-energy}(2) gives \(G_L(h, \mu) \le G_F(d, L, \mu)\), hence \(h\) minimizes \(G_L(\cdot, \mu)\). Conversely, if \(h\) minimizes \(G_L(\cdot, \mu)\), then \(h\) is spin-saturated by Part~(4), so \(E_{\mathrm{gs}}(d, L, h) = E_F(d, L, h)\). Choosing any \(S\) of size \(h\) filling the Fermi sea at some level \(\nu \ge 0\) (Proposition~\ref{prop:polarized-energy}(1)), we have \(\sum_{k \in S} (w(k) - \mu) = E_F(d, L, h) + (2d - \mu) h = G_L(h, \mu) = G_F(d, L, \mu) = \sum_k \min(w(k) - \mu, 0)\), which forces \(w(k) \le \mu\) for all \(k \in S\) and \(w(k) \ge \mu\) for all \(k \notin S\); hence \(S\) fills the Fermi sea at \(\mu\). Finally, \((c) \iff (d)\) is elementary combinatorics: keeping the strict sublevel set \(L_\mu := \{k : w(k) < \mu\}\) and adjoining an arbitrary subset of the boundary shell \(\{k : w(k) = \mu\}\) realizes every integer cardinality between \(\abs{L_\mu}\) and \(\abs{\{k : w(k) \le \mu\}}\), and no others.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:saturation}]
Let \(a_0 > 0\) be given by Theorem~\ref{thm:grand-minimum}, and apply Lemma~\ref{lem:window-select} to obtain \(\delta_0 \in (0, 1)\). For any even \(L \ge 1\) and any integer \(h\) satisfying \(C_d\sqrt{L^d} \le h \le \delta_0 L^d\) with \(C_d = 4^d + 1\), Lemma~\ref{lem:window-select} supplies a subset \(S \subset \Lambda_{d,L}\) of size \(h\) and a scale \(a \in (0, a_0]\) with \(a^2 L \ge 2\) such that \(S\) fills the Fermi sea at \(\mu = a^2\). By Theorem~\ref{thm:grand-minimum}(3) and~(4), \(h\) minimizes \(G_L(\cdot, a^2)\) and is therefore globally spin-saturated, proving Part~(1).

For Part~(2), fix \(\delta \in (0, \delta_0)\) and any sequence of even \(L_n \to \infty\) with \(h_n / L_n^d \to \delta\). Since \(L_n^d \to \infty\), eventually \(L_n^d \ge (2 C_d / \delta)^2\) and \(\delta/2 \le h_n / L_n^d \le \delta_0\), which implies \(C_d \sqrt{L_n^d} \le (\delta/2) L_n^d \le h_n \le \delta_0 L_n^d\). Part~(1) then yields global spin saturation for all sufficiently large \(n\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite-spin-gap}]
Take \(\delta_0' := \min(\delta_0, 1/2) \in (0, 1/2]\), where \(\delta_0\) is from Theorem~\ref{thm:saturation}. Let \(L \ge 1\) be even and let \(C_d \sqrt{L^d} \le h \le \delta_0' L^d\). Then \((d, L, h)\) is globally spin-saturated by Theorem~\ref{thm:saturation}(1). Moreover, \(h \le L^d/2 \le L^d\); if \(L \le 3\), then \(L^d < 4^d < (4^d + 1)\sqrt{L^d} \le h\), impossible, so \(L \ge 4\) and hence \(L^d \ge 4\), giving \(L^d - h \ge L^d/2 \ge 2\) and \(\Smax = (L^d - h)/2 \ge 1\).

Since \((d, L, h)\) is saturated, every ground state lies in \(\cS_{d,L,h}(\Smax)\), whence \(E_{\mathrm{gs}}(d, L, h) = E_F(d, L, h)\). If \(f \in \cU_{d,L,h}\) obeys \(\ip{H_{d,L,h} f}{f}_{\R} \le E_F(d, L, h) = E_{\mathrm{gs}}(d, L, h)\), then \(f\) is a ground state of \(H_{d,L,h}(1)\), so saturation yields \(\mathbf{S}_h^2 f = \Smax(\Smax + 1) f\), and Theorem~\ref{thm:bare-variance}(2) gives \(T_{d,L} f = H_{d,L,h} f = E_F(d, L, h) f\), establishing Parts~(1) and~(2).

For Part~(3), fix any real \(S \in [0, \Smax)\). If \(\cS_{d,L,h}(S)\) is nonempty, Proposition~\ref{prop:finite-ground}(3) yields a sector eigenstate \(f \in \cS_{d,L,h}(S)\) and Proposition~\ref{prop:highest-weight} shows \(S = \Smax - k\) for some integer \(k \ge 1\). Conversely, if \(S = \Smax - k \ge 0\) for an integer \(k \ge 0\), then \(2k + h \le L^d\); choosing any set \(W\) of \(h\) hole sites leaves at least \(2k\) occupied sites in \(\Lambda_{d,L} \setminus W\), and iteratively pairing \(k\) disjoint pairs of occupied sites into two-site singlets while polarizing the remaining occupied sites all-\(\uparrow\) constructs an explicit nonzero highest-weight state in \(\cS_{d,L,h}(\Smax - k)\). Finally, for every nonempty sector with \(0 \le S < \Smax\), we must have the strict inequality \(E_F(d, L, h) < E(d, L, h; S)\): otherwise Proposition~\ref{prop:finite-ground}(3) would produce a ground eigenstate \(f \in \cS_{d,L,h}(S)\), contradicting saturation since \(S < \Smax\). Because there are only finitely many integers \(k \in \{1, \dots, L^d\}\) with \(0 \le \Smax - k < \Smax\), taking \(\Delta > 0\) to be the minimum of \(E(d, L, h; \Smax - k) - E_F(d, L, h)\) over these finitely many nonempty lower sectors completes the proof.
\end{proof}

The three concrete corollaries stated in Section~\ref{subsec:main-results} now follow directly from Theorems~\ref{thm:saturation}--\ref{thm:grand-minimum}.

\begin{proof}[Proof of the lower-edge and floor-sequence consequences]
For the lower-edge sequence \(h_n := \lceil C_d \sqrt{L_n^d} \rceil\) along positive even side lengths \(L_n \to \infty\), one has \(0 \le h_n / L_n^d \le C_d / \sqrt{L_n^d} + 1/L_n^d \to 0\). Given \(\delta_0 \in (0, 1)\) from Theorem~\ref{thm:saturation}(1), eventually \(h_n \le \delta_0 L_n^d\), while \(C_d \sqrt{L_n^d} \le h_n\) holds for every \(n\); hence Theorem~\ref{thm:saturation}(1) implies global spin saturation for all sufficiently large \(n\).

For the canonical floor sequence, let \(\delta := \min(\delta_1, \delta_2) \in (0, 1)\) where \(\delta_1, \delta_2\) are the thresholds of Theorems~\ref{thm:saturation} and~\ref{thm:finite-spin-gap}. Given \(\rho \in (0, \delta)\) and positive even \(L_n \to \infty\), setting \(h_n := \lfloor \rho L_n^d \rfloor\) gives \(\rho - L_n^{-d} \le h_n / L_n^d \le \rho\), so \(h_n / L_n^d \to \rho\). Hence \((L_n, h_n)\) eventually satisfies \(C_d \sqrt{L_n^d} \le h_n \le \delta L_n^d\), where Theorems~\ref{thm:saturation}(1) and~\ref{thm:finite-spin-gap} yield global spin saturation, \(\Smax \ge 1\), \(E_{\mathrm{gs}}(d, L_n, h_n) = E_F(d, L_n, h_n)\), nonemptiness of \(\cS_{d, L_n, h_n}(\Smax - 1)\) (taking \(k = 1\)), and \(E_F(d, L_n, h_n) < E_F(d, L_n, h_n) + \Delta \le E(d, L_n, h_n; \Smax - 1)\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:open-shell}]
Let \(a_0 > 0\) be the threshold of Theorem~\ref{thm:grand-minimum}. Since \(\mu_M \to 0\) as \(M \to \infty\) in~\eqref{eq:open-shell-mu}, every sufficiently large even integer \(M\) satisfies both \(M > 2d\) and \(\mu_M \le \min(\varepsilon, a_0^2)\); moreover \(M > 2d\) implies \(0 < \pi i / M < \pi\) for all \(1 \le i \le d\), so \(\mu_M > 0\).

Fix such an even \(M\), and let \(n \ge 1\) satisfy \(n \ge 2/\mu_M\). Then \(L := M n\) is positive and even, and \(\mu_M L = M(\mu_M n) \ge 2\). To bound the shell degeneracy at level \(\mu_M\), assign to each signed coordinate permutation \((b, \sigma) \in \{0, 1\}^d \times S_d\) the momentum \(k^{(b,\sigma)} \in \Lambda_{d,L}\) with entries
\[
  k^{(b,\sigma)}_r := \mathrm{code}_M(\sigma(r), b_r)\, n \bmod L,
  \qquad
  \mathrm{code}_M(i, b) :=
  \begin{cases}
    i, & b = 1,\\
    M - i, & b = 0.
  \end{cases}
\]
Because \(M > 2d\), the \(2d\) integers \(\{1, \dots, d, M - d, \dots, M - 1\}\) are pairwise distinct and strictly less than \(M\), so the map \((b, \sigma) \mapsto k^{(b,\sigma)}\) is injective on \(\{0, 1\}^d \times S_d\) (of cardinality \(2^d d!\)). Furthermore, \(\sin(\pi\,\mathrm{code}_M(i, b)\,n / (M n)) = \sin(\pi i / M)\) for both \(b \in \{0, 1\}\) (using \(\sin(\pi - \theta) = \sin\theta\)), so permuting coordinates leaves the sum invariant and gives \(w(k^{(b,\sigma)}) = \mu_M\) for all \((b, \sigma)\). Thus \(\abs{\{k \in \Lambda_{d,L} : w(k) = \mu_M\}} \ge 2^d d!\), establishing Part~(1).

Finally, setting \(h_* := \abs{\{k \in \Lambda_{d,L} : w(k) < \mu_M\}}\), disjointness of \(\{w < \mu_M\}\) and \(\{w = \mu_M\}\) implies
\[
  h_* + j \le h_* + 2^d d! \le \abs{\{k \in \Lambda_{d,L} : w(k) \le \mu_M\}} \le L^d
\]
for every integer \(0 \le j \le 2^d d!\). Applying Theorem~\ref{thm:grand-minimum}(3) and~(4) at \(a := \sqrt{\mu_M} \in (0, a_0]\) (with \(a^2 L = \mu_M L \ge 2\)) shows that every such charge \(h_* + j\) minimizes \(i \mapsto G_L(i, \mu_M)\) over \(0 \le i \le L^d\) with value \(G_F(d, L, \mu_M)\) and is globally spin-saturated.
\end{proof}

\section{Physical Discussion}\label{sec:discussion}

\subsection{From two-hole spin collapse to positive-density saturation}\label{subsec:physics}

Taken together with the classic single-hole Nagaoka--Thouless--Tasaki theorem~\cite{Nagaoka1966,Thouless1965,Tasaki1989} and the recent two-hole macroscopic spin-reduction theorems~\cite{MisakiInfiniteU2026,MisakiFiniteU2026}, Theorems~\ref{thm:saturation}--\ref{thm:grand-minimum} reveal a striking non-monotonic dependence of ground-state magnetism on the hole count \(h\) in finite even tori of the infinite-\(U\) Hubbard model.

At \(h = 1\), the single hole moves on a connected configuration graph within each fixed-magnetization sector with nonpositive off-diagonal matrix elements in the hole basis (under our positive-hopping convention), so Perron--Frobenius positivity locks all \(V - 1\) spins into a unique maximal-spin multiplet \(S = \Smax\). Adding a second hole introduces fermionic exchange signs along paths inducing an odd permutation of the holes, breaking Perron--Frobenius positivity. In the fully polarized two-hole reference sector on an even square torus with \(L \ge 4\), one hole occupies \(k = (0, 0)\) and the other occupies one of the four modes \((\pm 1, 0), (0, \pm 1)\) in the first excited shell, giving \(E_F = -8 + w_L\) with \(w_L = 4\sin^2(\pi/L)\). At \(U = \infty\), a planar spin-spiral trial state (which itself has expectation value \(E_F\)) followed by a single orthogonal descent step lowers the energy by \(\Theta(L^{-2})\), and combining this gain with a sharp finite-volume Pauli exclusion bound proves a macroscopic spin deficit \(\Smax - S \ge 10^{-120} L^2\) for \(L \ge 10^{50}\)~\cite{MisakiInfiniteU2026}; incorporating a reciprocal-weight finite-\(U\) lower bound and a two-strip dimer trial state extends the strict deficit \(\Smax - S > 10^{-120} L^2\) to every even \(L \ge 4\) and every \(0 \le U/t \le \infty\)~\cite{MisakiFiniteU2026}.

Theorems~\ref{thm:saturation} and~\ref{thm:grand-minimum} show that this two-hole collapse is a few-hole phenomenon rather than the demise of Nagaoka ferromagnetism in the bulk. Inside the sufficient window \((4^d + 1)\sqrt{V} \le h \le \delta_0 V\), the discrete Fermi scale satisfies both \(a \le a_0\) and \(a \ge \sqrt{2/L}\) (equivalently \(a^2 L \ge 2\)). Intuitively, once the Fermi wavevector resolves the Brillouin zone cleanly at low doping, any hypothetical lower-spin grand-canonical minimizer would face a positive pressure penalty proportional to \(a^{2d} D_R(f)\) that cannot be offset by spin-singlet exchange correlations, forcing every minimizing charge to saturate globally. Even when the free Fermi shell \(\{k : w(k) = \mu\}\) is heavily degenerate and only partially filled (an open shell), every single ground vector in the resulting degenerate eigenspace must have exact global spin \(S = \Smax\) and must simultaneously annihilate the projection leakage \((T_{d,L} - H_{d,L,h}) f = 0\).

These theorems rigorously confirm the central physical conclusion suggested by earlier square-lattice numerical studies at low doping~\cite{Liang1995,Becca2001,Carleo2011,Liu2012} and extend it to the simple cubic lattice: itinerant kinetic ferromagnetism at \(U = \infty\) is neither a fragile single-hole artifact nor restricted to short-range polarons, but forms a genuine globally spin-saturated bulk ground-state phase over a positive interval of hole densities \(\delta \in (0, \delta_0)\). Alongside experimental observations of Nagaoka correlations in a four-dot plaquette~\cite{Dehollain2020} and around dopants in a triangular optical lattice~\cite{Lebrat2024}, Theorem~\ref{thm:saturation} anchors the exact \(U = \infty, T = 0\) endpoint of itinerant ferromagnetism on hypercubic lattices from first principles.

\subsection{Scope of the present theorems}\label{subsec:scope}

Theorems~\ref{thm:saturation}--\ref{thm:grand-minimum} apply strictly to the projected infinite-\(U\) Hamiltonian (\(\hat{D} = 0\)) at zero temperature (\(T = 0\)) on even periodic square (\(d = 2\)) and simple cubic (\(d = 3\)) tori: Theorems~\ref{thm:saturation} and~\ref{thm:finite-spin-gap} establish saturation and finite-volume spin separation throughout the sufficient window \(C_d\sqrt{V} \le h \le \delta_0 V\), while Theorem~\ref{thm:grand-minimum} independently characterizes all grand-canonical minimizers for \(0 < a \le a_0\) and \(a^2 L \ge 2\). Accordingly, finite repulsion \(U < \infty\), positive temperature \(T > 0\), odd side lengths and non-bipartite lattices, the full intermediate few-hole regime \(3 \le h < C_d\sqrt{V}\), numerical bounds on the upper threshold \(\delta_0\) (which is established existentially), and the large-\(L\) scaling of the finite-volume spin gap \(\Delta(d, L, h) > 0\) are not settled by the present results.

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All 39 formal comparison targets corresponding to the mathematical results in this paper are formalized in Lean~4~\cite{Lean4} (toolchain \path{leanprover/lean4:v4.36.0}) using Mathlib~\cite{Mathlib} (version \code{v4.36.0}, commit \code{fc4f59e577feb1a4}) under the Apache-2.0 license in the standalone companion repository \url{https://github.com/takkyu2/nagaoka-pos-density-lean} (commit \code{9d58958a849dc1c2880503b7799b4cb1d3002b14}, archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25958865}). The electronic model and parts of the verification infrastructure were adapted from the author's earlier two-hole formalization~\cite{MisakiFiniteU2026} and generalized to arbitrary dimension and hole number in the projected infinite-\(U\) model. The formalization permits exclusively Lean's three standard logical axioms (\code{propext}, \code{Classical.choice}, and \code{Quot.sound}) in \code{comparator.json}, with zero \code{sorry} in the entire proof library, zero \code{admit}, zero custom \code{axiom}, zero \code{unsafe} or \code{partial} declarations, and zero \code{native_decide}. No external theorem from the mathematical-physics literature and no floating-point or external numerical solver output enters any proof; all 1,705 enumerated finite numerical certificates in the library are verified via \code{decide +kernel}, comprising 1,699 continuum cubature checks (1,521 block checks and 178 slab checks totaling 455,655 leaves across the four cubature certificate families in Section~\ref{sec:continuum}) and 6 punctured-box stiffness checks (4 in \path{Nagaoka/Stencil.lean} and 2 in \path{Nagaoka/WiderSquare.lean}), while the remaining analytic and numerical inequalities are proved by ordinary kernel-checked Lean tactics.

\subsection{Declaration concordance}\label{subsec:concordance}

Inspection of the formalization source tree shows 3,005 Lean source files totaling 229,666 physical lines, every one carrying an explicit \code{module} header (longest file: \code{Solution.lean}, 696 physical lines, 40,724 bytes):
\begin{itemize}
  \item \code{Challenge.lean} (613 lines, 32,646 bytes): an independent specification importing only three targeted Mathlib files (\path{Mathlib.Analysis.Complex.Basic}, \path{Mathlib.Analysis.SpecialFunctions.Trigonometric.Basic}, and \path{Mathlib.Data.ZMod.Basic}), defining the electronic Fock space, projected Hubbard Hamiltonian, spin operators, grand-canonical quantities, and singlet correlation sums in the \code{Nagaoka} namespace, and placing one intentional \code{sorry} placeholder at each of the 39 comparison targets listed in \code{comparator.json}.
  \item \code{Solution.lean} (696 lines, 40,724 bytes): the proof entry point, importing no part of \code{Challenge.lean} and proving all 39 targets from the \code{Nagaoka} library.
  \item \path{Nagaoka/**/*.lean} (3,001 modules): the complete proof library, with zero unreachable modules from \code{Solution.lean} in the source import graph. It comprises 2,043 top-level modules under \path{Nagaoka/} together with seven subdirectories: \path{Closure/} (312 modules), \path{TrialRemainder/} (248 modules), \path{DecayTwo/} (203 modules), \path{DecayOne/} (164 modules), \path{MoveMean/} (20 modules), \path{LocalCost/} (7 modules), and \path{WeightedShell/} (4 modules).
  \item \code{Axioms.lean} and \path{scripts/Interface.lean}: standalone audit drivers printing the axiom dependencies of all 39 targets and checking full local declaration and model-definition alignment between \code{Challenge} and \code{Solution}.
\end{itemize}

Tables~\ref{tab:concordance-a} and~\ref{tab:concordance-b} map all 39 comparator targets in \code{Challenge.lean} and \code{Solution.lean} (in exact \code{comparator.json} order) to the results in Sections~\ref{sec:intro}--\ref{sec:closure}. Table~\ref{tab:module-map} summarizes the section-by-section correspondence between the main mathematical exposition and the underlying Lean module families.

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~1: targets 1--20 of 39) in \code{Challenge.lean} and \code{Solution.lean} (namespace \code{Nagaoka}, in exact \code{comparator.json} order).}
\label{tab:concordance-a}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Nagaoka.*}) & Paper result & Verified mathematical content \\
\midrule
1 & \code{canonical_electrons} & Prop.~\ref{prop:car} & Fermionic adjunction and CAR on \(\cF_{d,L}\) \\
2 & \code{projected_model} & Prop.~\ref{prop:projected-model} & Volume, shifts, \(\hat{N}/\hat{D}\) constraints, \(S^z\), \(SU(2)\) symmetry \\
3 & \code{finite_ground} & Prop.~\ref{prop:finite-ground} & Ground-energy attainment, variational equivalence, nonempty-sector attainment \\
4 & \code{highest_weight} & Prop.~\ref{prop:highest-weight} & Magnetic projection and climbed highest-weight eigenstate \\
5 & \code{polarized_energy} & Prop.~\ref{prop:polarized-energy} & Exact polarized grand potential \(E_F + (2d-\mu)h = G_F\) for a Fermi filling of size \(h\) \\
6 & \code{charge_exclusion} & Prop.~\ref{prop:charge-exclusion} & Nonnegativity of \(K_h\) and finite-volume charge exclusion \\
7 & \code{contact_bound} & Thm.~\ref{thm:contact-bound} & Conditioned hole-singlet contact bound \(\mathcal{C}_r \le C a^d D_r\) (admissible counterexamples, \(L \ge 4, a r \ge 1\)) \\
8 & \code{defect_obstruction} & Thm.~\ref{thm:defect-obstruction} & All-radius doubling, quadratic growth, defect witnesses conditional on window failure \\
9 & \code{sequence_consequence} & Thm.~\ref{thm:saturation}(2) & General implication from existential window to fixed positive density \\
10 & \code{spin_line_rigidity} & Thm.~\ref{thm:spin-line-rigidity} & Rigidity of normalized physical states with energy \(\le E_F\) and rank-one sitewise spins in the dilute window \\
11 & \code{punctured_box} & Thm.~\ref{thm:punctured-box}(1) & Exact \(5^d\) punctured-box stiffness \(\sigma_2^{(5)} = 13/31, \sigma_3^{(5)} = 10855/17107\) \\
12 & \code{band_rigidity} & Thm.~\ref{thm:band-rigidity} & Uniform one-body band rigidity for commuting involution \(G N = N G\) \\
13 & \code{exchange_identity} & Thm.~\ref{thm:exchange-identity} & Exact finite-volume exchange decomposition extracting \(c a^d D_r / r^d\) from excess energy/\(a^2\) \\
14 & \code{kinetic_remainder} & Thm.~\ref{thm:kinetic-remainder} & Double-projection kinetic coercivity with \((k+1)^2\) error (admissible counterexamples, \(a \le W\)) \\
15 & \code{fixed_contact} & Thm.~\ref{thm:fixed-contact} & Fixed-displacement three-point contact bound (\(L \ge 384, a r \ge 1, 2r \le L\)) \\
16 & \code{frame_rigidity} & Thm.~\ref{thm:frame}(1) & Spin saturation of dilute physical states with zero occupation on a cardinality-\(h\) Fermi filling \\
17 & \code{unweighted_obstruction} & Thm.~\ref{thm:frame}(2) & Charge-corrected unweighted occupation obstruction for arbitrary Fermi fillings \\
18 & \code{bare_spectrum} & Thm.~\ref{thm:bare-variance}(1) & Bare hopping eigenstate bound \(e \ge E_F\) and equality saturation \\
19 & \code{variance_criterion} & Thm.~\ref{thm:bare-variance}(2) & Global saturation \(\iff\) zero bare variance for all ground states; per-state \(S = \Smax \iff H_h f = T f\) \\
20 & \code{removal_moments} & Thm.~\ref{thm:responses}(1) & Single-removal moments and strict bare variance \(> 0\) for counterexamples (even \(L \ge 4, a^2 < 4d\)) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~2: targets 21--39 of 39) in \code{Challenge.lean} and \code{Solution.lean} (namespace \code{Nagaoka}, in exact \code{comparator.json} order).}
\label{tab:concordance-b}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Nagaoka.*}) & Paper result & Verified mathematical content \\
\midrule
21 & \code{wider_box} & Thm.~\ref{thm:punctured-box}(2) & Exact \(11^2\) punctured-square stiffness \(\sigma_2^{(11)} = 955522687/2089884957\) \\
22 & \code{pair_constraints} & Thm.~\ref{thm:responses}(2) & Two-electron singlet wedge inner product and symmetric \(G\) \\
23 & \code{projected_responses} & Thm.~\ref{thm:responses}(3) & PSD responses \(P, Q\), \(\Tr Q = -2 G_L\), and \(P - Q\) identity \\
24 & \code{polar_slices} & Thm.~\ref{thm:polar-pauli}(1) & Down-spin slicing \(F_R\), norm and exchange-energy sum \\
25 & \code{polar_lift} & Thm.~\ref{thm:polar-pauli}(2) & Unique constrained extension with vanishing high component on \(R\) when \(\abs{R}\abs{S}/V < 1\) \\
26 & \code{projected_pauli} & Thm.~\ref{thm:polar-pauli}(3) & Forbidden-site projected Pauli bound at arbitrary spin weight \\
27 & \code{two_spin_gap} & Thm.~\ref{thm:two-spin}(1) & Simultaneous two-component split and high-frequency kinetic gap \\
28 & \code{row_interpolation} & Thm.~\ref{thm:two-spin}(2) & Interpolation error bound for matched low-frequency fields \\
29 & \code{spin_matrix_equation} & Thm.~\ref{thm:spin-matrix}(1) & Exact spin-resolved eigenvalue and partial-trace matrix equations \\
30 & \code{copying_equation} & Thm.~\ref{thm:spin-matrix}(2) & Multivariate spin polynomial \(G(z)\) and neighbor-copying law \\
31 & \code{forbidden_sites} & Thm.~\ref{thm:spin-matrix}(3) & Slice occupancy cap \((1 - \abs{R}/V)\norm{F_R}^2\) and energy floor \\
32 & \code{moving_exchange} & Thm.~\ref{thm:moving-exchange} & Uniform moving-exchange lower bound for \(n^{-1212}\)-decaying kernels \\
33 & \code{saturation} & Thm.~\ref{thm:saturation} & Existential finite-volume window (\code{P105}) and fixed-density theorem \\
34 & \code{grand_minimum} & Thm.~\ref{thm:grand-minimum} & Uniform exclusion, \(\min_{0 \le h \le V} G_L = G_F\), Fermi-sea minimizing fillings and saturation \\
35 & \code{saturation_window} & Thm.~\ref{thm:saturation}(1) & Explicit-constant window \(C_d\sqrt{V} \le h \le \delta_0 V\) (\(C_2 = 17, C_3 = 65\)) \\
36 & \code{finite_spin_gap} & Thm.~\ref{thm:finite-spin-gap} & \(\Smax \ge 1\), \(E_{\mathrm{gs}} = E_F\), bare eigenstates, and finite-volume gap \(\Delta > 0\) \\
37 & \code{open_shell} & Cor.~\ref{cor:open-shell} & Fixed \(\mu_M \le \varepsilon\) with \(\ge 2^d d! + 1\) consecutive saturated minimizing charges (\(9\) / \(49\)) \\
38 & \code{density_floor} & \S\ref{subsec:main-results} (after Thm.~\ref{thm:finite-spin-gap}) & Floor sequence \(h_n = \lfloor \rho L_n^d \rfloor\) saturation and strict \(E_F < E(\cdot; \Smax - 1)\) \\
39 & \code{lower_edge} & \S\ref{subsec:main-results} (after Thm.~\ref{thm:saturation}) & Vanishing-density lower-edge sequence \(h_n = \lceil C_d \sqrt{L_n^d} \rceil\) saturation \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section mapping between the main exposition (Sections~\ref{sec:model}--\ref{sec:closure}) and the primary Lean module families under \code{Nagaoka/}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Primary Lean modules \\
\midrule
\S\ref{sec:model} & Fock space, CAR, projected \(H\), \(SU(2)\), polarized energy, \(C_d = 4^d+1\) window, charge exclusion & \code{Challenge.lean}, \path{Nagaoka/Model.lean}, \code{Deflation.lean}, \code{Filling.lean}, \code{Slater.lean}, \code{SmallModes.lean}, \code{InnerCube.lean}, \code{Window.lean}, \code{Contrary.lean}, \code{Density.lean} \\
\S\ref{sec:contacts} & Discrete Gaussian contact iteration, fixed-displacement contact, quadratic growth, defect obstruction & \path{Nagaoka/Heat.lean}, \code{ProfileBound.lean}, \code{Telescoping.lean}, \code{SharpContact.lean}, \code{TripleCell.lean}, \code{TripleTrace.lean}, \code{Sheets.lean}, \code{Quadratic.lean}, \code{Obstruction.lean} \\
\S\ref{sec:exchange} & One-body rigidity, punctured boxes, exchange identity, double-projection coercivity, moving exchange & \path{Nagaoka/LineMode.lean}, \code{BandUniform.lean}, \code{Stencil.lean}, \code{Stiffness.lean}, \code{WiderSquare.lean}, \code{SlotGram.lean}, \code{JumpDecomp.lean}, \code{Coercivity.lean}, \path{MoveMean/*.lean}, \path{Closure/Moves.lean} \\
\S\ref{sec:structural} & Bare hopping variance, momentum frame, removal moments, responses, polar slices, spin-matrix equations & \path{Nagaoka/BareGround.lean}, \code{Corner.lean}, \code{Leakage.lean}, \code{FrameBound.lean}, \code{RemovalLaw.lean}, \code{WedgeExchange.lean}, \code{SpectralDifference.lean}, \code{Paint.lean}, \code{SliceEnergy.lean}, \code{JointLow.lean}, \code{Interpolation.lean}, \code{SpinDensityMatrix.lean}, \code{CopyLaw.lean} \\
\S\ref{sec:continuum} & Continuum comparison integral, four-regime bounds, fixed-point interval cubature & \path{Nagaoka/Closure/ContinuumMain.lean}, \code{ContinuumMargin.lean}, \code{CubatureModel.lean}, \code{CubatureCross.lean}, \code{CubatureLow.lean}, \code{CubatureMiddle.lean}, \code{FixedGrid.lean}, \code{FixedTree.lean}, \code{ResidualPlane*.lean}, \code{ResidualSpace*.lean}, \code{DirectPlane*.lean}, \code{DirectSpace*.lean}, \path{DecayOne/Continuum*.lean}, \path{DecayTwo/SmallRadius.lean}, \code{WideRadius.lean} \\
\S\ref{sec:closure} & Pressure contradiction, five-term accounting, multiscale relay, local sector projection, final theorems & \path{Nagaoka/PlumCompare.lean}, \code{Detection.lean}, \code{LocalGround.lean}, \path{Closure/Selected.lean}, \code{Witness.lean}, \code{Criterion.lean}, \code{SpinReference.lean}, \code{SpinGoal.lean}, \code{SpinBlend.lean}, \code{SpinAssemble.lean}, \code{SpinTransfer.lean}, \code{EdgeControl.lean}, \code{EdgeAssembly.lean}, \code{CabinSector.lean}, \code{CabinTotal.lean}, \path{TrialRemainder/*.lean}, \path{Closure/GrandExclusion.lean}, \code{GrandMinimum.lean}, \code{GrandInterval.lean}, \code{FixedWindow.lean}, \code{Saturation.lean}, \code{SpinPairs.lean}, \code{SpinOccupations.lean}, \code{SpinSeparation.lean}, \code{SpinSpectrum.lean}, \code{FermiOrbit.lean}, \code{Solution.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\subsection{Verification record and archival integrity}\label{subsec:verif-status}

All 39 comparison targets passed x86-64 Linux verification (2027-01-04 UTC, \code{PASS}) via the deterministic single-pass harness \code{verify.sh} (\code{VERIFY_JOBS=3}), executing Stage~1 (\code{inputs}, \code{registry}, \code{build}) and Stage~2 (\code{axioms}, \code{interface}, \code{comparator}) against pinned Lean~4.36.0 and Mathlib~v4.36.0 with byte-for-byte \code{cmp} baseline checks:
\begin{itemize}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item \textbf{Dual-kernel comparison (\code{comparator.log}):} Under Linux \code{bubblewrap}, \code{Challenge} and \code{Solution} exported identical 72-declaration interfaces (39 \code{Nagaoka.*} targets, 3 standard axioms, 30 core Lean declarations). Palomar's pinned \code{con-ron --jobs=2 --verified} (\code{v4.37.0-rc2}, Table~\ref{tab:digests}) accepted \textbf{80,844 declarations}, and Lean~4.36.0's default kernel independently accepted the solution (\code{Your solution is okay!}). The committed \code{comparator.json} omits \code{external_kernels}, matching Palomar's contract.
  \item \textbf{Interface and axiom audits (\code{interface.log}, \code{axioms.log}):} All 3,002 solution modules and \textbf{33,386} local kernel declarations (29,132 theorems, 3,893 definitions) were audited; all 73 model declarations matched body-for-body, and all 39 targets depended solely on \code{propext}, \code{Classical.choice}, and \code{Quot.sound}. Transitive (local) declaration counts for the seven top-level theorems: \code{saturation} 80,511 (24,774), \code{grand_minimum} 80,497 (24,763), \code{saturation_window} 80,502 (24,767), \code{finite_spin_gap} 80,736 (24,998), \code{open_shell} 80,554 (24,791), \code{density_floor} 80,771 (25,009), and \code{lower_edge} 80,529 (24,770).
  \item \textbf{Runtime and memory:} Total \code{verify.sh} wall time was \textbf{2,786.84\,s} (\code{comparator}: 2,781.59\,s, 1.44\,GiB RSS; \code{interface}: 160.97\,s, 4.93\,GiB; \code{axioms}: 1.67\,s; cached \code{build}: 4.75\,s, preceded by incremental compilation of \code{Challenge.lean} in 2.6\,s, \code{FermiOrbit.lean} in 1.6\,s, and \code{Solution.lean} in 4.7\,s). Under an 18\,GiB Linux cgroup cap (\code{scope.log}, 0 swap, 3 CPUs), peak memory was \textbf{5.07\,GiB} (5,442,125,824\,B) with 0 OOM kills. Separately, a raw GNU \code{time} record of a clean build of the 3,001-module pre-corollary core (\code{clean-build.time.log}) logged 2,240.06\,s and 1.74\,GiB peak RSS.
  \item \textbf{Standalone archive and offline checksums:} \url{https://github.com/takkyu2/nagaoka-pos-density-lean} (commit \code{9d58958}, archived on Zenodo at Concept DOI \url{https://doi.org/10.5281/zenodo.25958865}, v1.0.0 \url{https://doi.org/10.5281/zenodo.25958866}) has 3,049 files totaling 10,904,635 bytes (10.40\,MiB, vs.\ Palomar's 500\,MiB cap) with official Apache-2.0 \code{LICENSE} (Table~\ref{tab:digests}). Running \path{scripts/check.py} \code{--manifest} confirms offline that all 3,005 Lean files and 13 pinned config/script files match the archived 3,027-entry historical PASS manifest (\path{docs/verification/historical-inputs.out}) byte-for-byte.
\end{itemize}

\begin{table}[htbp]
\centering\footnotesize
\renewcommand{\arraystretch}{0.95}
\caption{Exact archival fingerprints of the standalone Lean~4.36.0 companion repository.}
\label{tab:digests}
\begin{tabularx}{\linewidth}{@{}l>{\ttfamily\scriptsize\raggedright\arraybackslash}X@{}}
\toprule
Artifact & Full Git commit SHA or SHA-256 digest \\
\midrule
Repository commit & 9d58958a849dc1c2880503b7799b4cb1d3002b14 \\
\code{LICENSE} (Apache-2.0, 11,358\,B) & cfc7749b96f63bd31c3c42b5c471bf756814053e847c10f3eb003417bc523d30 \\
Lean source fingerprint (3,005 files) & 4cda53d974d7adab0ed32ff582be9d49e7c65141ab17068aa91220d72551f85e \\
Verification inputs manifest (3,022 files) & 9ad6891bfa0abaab137b9a793ef8bd75a01b6ee8721bab288b873e377357398f \\
Historical PASS manifest (3,027 files) & 610888e3d99ce0a3c786fbfd98eae9fae7b155864b285a4e023199efc8e340c4 \\
Pinned \code{con-ron} binary (\code{v4.37.0-rc2}) & ef7244959fe53aa85dfab5ce08ae0d53c3830f24258871620c8c10957287d5de \\
\bottomrule
\end{tabularx}
\end{table}

All archived verification records constitute local self-assessment rather than hosted CI execution, registry acceptance, or independent peer review, and the prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}